\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[british]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,mathtools,bm}
\usepackage[a4paper,textwidth=155mm,textheight=243mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor,booktabs,tabularx,array,enumitem,needspace,etoolbox}
\usepackage[noautomatic]{imakeidx}
\usepackage{amsrefs}
\definecolor{ink}{HTML}{153858}
\definecolor{sea}{HTML}{005F5D}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,
   bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\indexsetup{othercode={\fontsize{9.5}{11}\selectfont\renewcommand{\indexspace}{\par\vspace{.36\baselineskip}}}}
\makeindex[title=Subject index]
\makeindex[name=\jobname-symbols,title=Index of notation,columns=2]
\newcommand{\notation}[3]{\index[\jobname-symbols]{#1@\ensuremath{#2}\enspace #3}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\n}{\mathfrak n}

\newcommand{\ad}{\operatorname{ad}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\sym}{\operatorname{Sym}}

\newcommand{\ang}[1]{\langle #1\rangle}

\setlist{leftmargin=1.8em,topsep=.3em,itemsep=.25em,parsep=.1em}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}

\allowdisplaybreaks[2]
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\route}[1]{%
  \par\Needspace{10\baselineskip}\bigskip
  \phantomsection\addcontentsline{toc}{part}{#1}%
  \noindent\textsc{#1}\par\nobreak\smallskip}
\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}

\title[Global bilipschitz rigidity]{Global bilipschitz rigidity of Carnot groups}
\author[Roman Sauer]{Roman Sauer\textsuperscript{*}}
\address{Institute of Algebra and Geometry, Karlsruhe Institute of Technology,\newline
  \indent Englerstr.~2, 76131~Karlsruhe, Germany}
\email{\href{mailto:roman.sauer@kit.edu}{roman.sauer@kit.edu}}
\thanks{\textsuperscript{*}Understood as a provider of experimental data,
not as an author in the traditional sense. See Section~\ref{intro:ai-statement}.}
\date{29 December 2026}
\hypersetup{pdftitle={Global bilipschitz rigidity of Carnot groups},
  pdfauthor={Roman Sauer},pdfsubject={Research draft}}
\begin{document}
\begin{abstract}
We prove that every global bilipschitz self-map of a Carnot group
is affine, provided that no nonzero horizontal vector commutes with
the entire second layer of its Lie algebra. Under this hypothesis,
the result for \(C^2\) maps follows from work of Ottazzi and Warhurst
and of Cowling and Ottazzi. The main difficulty is to establish
affinity in the absence of classical differentiability. For real
upper unitriangular groups of size at least four, Kleiner, M\"uller
and Xie have established global affinity even for quasiconformal
maps. We present two proofs to exhibit complementary algebraic
mechanisms of rigidity. Both rely on a common energy estimate.
The first exploits the homology of the Lie algebra, while the
second uses its defining relations.
\end{abstract}
\maketitle
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{aff:overview}

How much can the differential of a bilipschitz map vary from point
to point? Even on the real line one may prescribe the derivative
almost everywhere by any measurable function with values in $[1,2]$.
In a Carnot group the differential must respect an entire system of
commutator relations at almost every point. We describe a condition under which
we expect these relations to make the differential constant. We give
two arguments, with a common beginning and different ways of using
the relations.

\subsection{The geometric assertions}

Let $N$ be a simply connected Lie group with graded Lie algebra
\[
             \n=V_1\oplus\cdots\oplus V_c,\qquad
             [V_1,V_j]=V_{j+1},\qquad V_{c+1}=0 .
\]
Thus $V=V_1$ generates $\n$. Equip $N$ with the length distance
for paths tangent to the left translates of $V$, using a fixed
norm there. Changing this norm preserves the class of bilipschitz
maps. We write $p:N\to V$ for the quotient by the commutator
subgroup. By an affine map we mean a left translation followed
by a graded automorphism, equivalently a map $g\mapsto a\varphi(g)$
with $\varphi$ a graded automorphism.
\index{Carnot group}\index{affine map}
\notation{V}{V=V_1}{horizontal layer}
\notation{p}{p}{first projection}

\begin{mainresult}[Global affinity]\label{aff:main}
Suppose $c\geq3$ and
\[
                 \{v\in V:[v,V_2]=0\}=0 .
\]
Then every global bilipschitz self-map of $N$ is affine.
\end{mainresult}

This is the principal assertion of the paper. Both proofs are
submitted for scrutiny. They use the full group of graded
automorphisms, including its disconnected components, and share
a local estimate from Lie algebra homology. We give the implication
from the individual steps below so that a reader can check either
argument without first accepting the other.

Here are two small examples. The free nilpotent group of step three on
horizontal generators $X,Y$ satisfies the hypothesis. Indeed,
putting $W=[X,Y]$, we have linearly independent brackets $[X,W]$
and $[Y,W]$. In the Engel quotient obtained by killing $[Y,W]$
the vector $Y$ commutes with the whole second layer. The test
has ceased to apply. Indeed the shears of Xie
\cite{Xie}*{Theorem 1.1 and \S3.4} give non-affine bilipschitz maps of
the Engel group. In the other direction the hypothesis is
compatible with many horizontal relations. A direct product of
two copies of the free example satisfies it, although every
horizontal vector in one factor commutes with every vector in
the other.
\index{Engel algebra}\index{free nilpotent Lie algebra}

The theorem concerns a map defined on the \emph{whole} group.
One reason is visible even on parallel lines. The points
$g\exp(tX)$ and $h\exp(tX)$ have distance $o(|t|)$ as
$|t|\to\infty$. To see this, conjugate $g^{-1}h$ by $\exp(-tX)$
and dilate by $1/|t|$. Its limit is the identity. Thus the
leading horizontal displacements of the two image lines are
the same, although the original lines need not stay a bounded
distance apart. This simple observation is used several times.

\subsection{Two kernels of the triple bracket}

Write
\[
 T(u,v,w)=[u,[v,w]],\qquad
 S=\ker T(\cdot,V,V),\qquad C=\ker T(V,V,\cdot).
\]
\index{triple bracket}\index{kernel!first slot}\index{kernel!common}
\notation{T}{T}{triple bracket}
\notation{S}{S}{first kernel}
\notation{C}{C}{common kernel}
Jacobi gives $C\subset S$. In the Engel example $C=0$ and
$S=\mathbb RY$. This distinction is essential in the application
to quasi-isometries, where one may be able to remove the common
kernel and still be left with vectors in the first kernel.

Let $E\subset V$ be a subspace and $H_E$ the connected subgroup
it generates, with its own horizontal metric. Put
\[
    D_E=\{x\in E:T(x,E,E)=0\},\qquad
    K(E)=\{v\in V:T(v,V,E)=0\}.
\]
\begin{mainresult}[Translation comparison]\label{intro:translation}
Suppose $C=0$. Let $F:N\to N$ be a global bilipschitz self-map
fixing the identity. Suppose its horizontal differential preserves
$E$ almost everywhere. Assume either
\begin{enumerate}
\item $T(E,E,E)=0$, or
\item $T(E,V,D_E)=0$ and every global bilipschitz self-map of
$H_E$ has first coordinate modulo $D_E$ affine in the horizontal
input.
\end{enumerate}
For the horizontal block $A$ of the Pansu differential of $F$
at any point of differentiability one has
\[
                     pF(g)-A p(g)\in K(E)\qquad(g\in N).
\]
\end{mainresult}

In particular the map to $V/K(E)$ is completely determined by one
differential. The statement needs no assumption of smoothness on
the family of cosets of $H_E$. In Lemma~\ref{red:shift} we obtain
more, namely identities for left and right translations. Their
difference detects the bracket in $K(E)$.

These two theorems are the entire geometric input to the companion
paper \emph{Quasi-isometric rigidity of nilpotent groups}.
There, $E$ in the second assertion is invariant under
all graded automorphisms, hence under almost every differential.
Neither proof in this paper uses the lifting assertion of the
companion.

\subsection{What regularity would give}

The hypothesis $S=0$ implies rigidity in the smooth contact sense.
Indeed it remains true after complexification. A non-zero complex
horizontal vector $v$ has $[v,V_2^{\mathbb C}]\ne0$ and also
$[v,V^{\mathbb C}]\ne0$ by Jacobi. The two images occur in different
degrees, so $\ad v$ on $\n_{\mathbb C}$ has rank at least two.
Apply the criterion of Ottazzi and Warhurst \cite{OW}*{Theorem 1.1}.
\index{contact rigidity}

If we knew the map to be $C^2$, Theorem~\ref{aff:main} would now
follow from Cowling and Ottazzi \cite{CO}*{Corollary 5.2}.
It would even suffice to know that the map is a $C^1$ contact
diffeomorphism, since Lelmi \cite{Lelmi}*{Theorem 1.1} then gives
smoothness.
The difficulty is precisely the passage from metric regularity to
a conclusion in ordinary coordinates. Pansu's theorem \cite{Pansu}*{Theorem 2}
gives a graded isomorphism at almost every point. It gives no
continuity of that isomorphism as the point varies.

Kleiner, M\"uller and Xie prove that global quasiconformal
self-homeomorphisms of the real upper unitriangular group are
affine in matrix size $n\ge4$ \cite{KMXflag}*{Theorem 1.3}.
The case $n=4$ is covered by their theorem and has
$E_{23}\in S$, where $E_{ij}$ denotes a matrix unit. For $n\ge5$
the horizontal centraliser of the second layer is zero,
so these sizes belong to both results.

For Ottazzi--Warhurst nonrigid groups other than Euclidean spaces
and real and complex Heisenberg groups, the same authors show that
quasisymmetric homeomorphisms between open subsets of the group
locally preserve the cosets of a fixed horizontally generated
subgroup, after postcomposition with one of finitely many graded
automorphisms \cite{KMXnr}*{Theorem 1.2}. Its generating subspace
commutes with every higher layer. That foliation theorem concerns
a class of groups disjoint from the hypothesis $S=0$.

The target divergence identity in \S\ref{red:pullbacks} uses the
weights of the Pansu pullback theorem \cite{KMX}*{Theorem 4.2}.
The source divergence of the signed cofactor also follows from
the differential ideal result \cite{KMXrumin}*{Theorem 1.2}.
It applies even where the Pansu differential is singular. The
signed flux argument in \S\ref{flux:section} uses projections that
are separately shown to have invertible differential almost
everywhere.

\subsection{Four principles of rigidity}\label{aff:mechanisms}

Fix a step bound and suppose that Theorem~\ref{aff:main} fails.
Take a counterexample of least horizontal dimension among groups
up to that step. This order of choice lets us work on a subgroup
of smaller horizontal dimension even when it has the same step.
Let $\mathcal A$ be the group on $V$ induced by all graded
automorphisms. A proper invariant subspace would supply a family
of cosets and Theorem~\ref{intro:translation} could be applied.
The precise minimality argument is Proposition~\ref{red:minimal}.
It proves irreducibility of $\mathcal A$.
\index{minimal counterexample}
\notation{A}{\mathcal A}{horizontal automorphisms}

Here we encounter a familiar trap. An irreducible group of
matrices can have a reducible identity component. For instance,
permutations can make a group preserving a direct sum decomposition
irreducible. One cannot simply restrict attention to a connected
group. Sections~\ref{red:orbits} and \ref{red:permuted} retain the
permutations and use their action on homology.

\lead{Finite type.}
Write $A(g)=D_H(pF)(g)$ for the horizontal block of the Pansu
differential. Suppose that $A(g)$ belongs almost everywhere to a
linear subspace $B$ of $\operatorname{End}(V)$. This is a linear
system for $pF$. A rank-one matrix $v\otimes\xi$ in $B$ would
allow arbitrary profiles $g\mapsto\varphi(\xi(p(g)))v$ as solutions
of the system. If even the complexification of $B$ contains no
rank-one matrix, the system has finite type. Its solutions are
polynomials, and the linear growth of $pF$ then forces affinity
(Proposition~\ref{prin:liouville}). Our difficulty is that
$\mathcal A$ itself is a group. Where do linear constraints come from?

\lead{Homology and energy.}
Write $\widehat A$ for the graded
extension of $A\in\mathcal A$. If a closed left invariant form
$\omega$ and a Lie algebra cycle $c'$ have the same degree and
weight, the function
\[
                A\longmapsto\omega((\Lambda^\bullet\widehat A)c')
\]
depends only on the two classes. This gives a counterpart of
the minors of a Jacobian in the theory of null Lagrangians.
Indeed, vary a smooth map in a one-parameter family. The variation
of the pullback of a closed form is exact. Evaluating it on $c'$
kills the bracket terms, since $\partial c'=0$. The remaining
terms differentiate coefficients and can be integrated by parts.
In \S\ref{red:pullbacks} we vary the smoothing scale of $F$.
Equality of weights recovers the displayed coefficient in the limit.
\index{null Lagrangian}
Consider the following useful case of Theorem~\ref{red:energy}.

\begin{mainresult}[Energy test]\label{intro:energy}
Assume $S=0$. Suppose that for each sufficiently large $M$ a
real linear combination $P$ of these functions satisfies $P(I)=0$
and, for some $c_M>0$,
\[
   P(A)\geq c_M\|A-I\|^2
   \quad\text{if}\quad
   A\in\mathcal A,\quad \det\widehat A>0,\quad\|A\|,\|A^{-1}\|\leq M .
\]
Then every global bilipschitz self-map is affine.
\end{mainresult}

For example, suppose $S=0$, $c\ge3$ and every $A\in\mathcal A$
is a similarity $sk$ with $s>0$ and $k$ orthogonal. Write
$n=\dim V$ and $Q=\sum j\dim V_j$. For $\det\widehat A>0$ we
have $\det\widehat A=s^Q$, since the graded extensions of the
orthogonal elements form a compact group. The fundamental class
gives the determinant and degree one gives the entries of $A$.
With the Hilbert--Schmidt norm we obtain
\[
 \det\widehat A-1-\tfrac Qn(\operatorname{tr}A-n)
 =s^Q-1-Q(s-1)+\tfrac{Qs}{2n}\|k-I\|^2 .
\]
On the prescribed compact interval of scales the first three
terms dominate a positive multiple of $(s-1)^2$ by convexity.
The last term controls the orthogonal factor. Together these bounds
control $\|sk-I\|^2$ since $sk-I=(s-1)I+s(k-I)$.

The version used in the proof even allows a space of directions
on which the lower bound degenerates, provided its complexification
contains no rank-one matrix. The gain is that one can now disprove
the existence of the minimal example by producing a suitable
homology class. No explicit formula for a candidate map is needed.

\lead{The Gauss map of a leaf.}
Choose an inner product making $\mathcal A$ stable under transpose
(Lemma~\ref{mult:metric}). In the derived Lie algebra take a maximal
abelian subspace of symmetric elements. A generic element singles
out the eigenspace $E$ of its largest eigenvalue. From here on
$E$ denotes this \emph{highest space}. The common reductions give
a non-trivial symmetric direction and show that the translates
of $E$ by the identity component span $V$. Both arguments next
prove that $E$ is a real line.
\index{highest space}\notation{E}{E}{highest horizontal space}

Let $H_E$ be the subgroup generated by $E$. On almost every
left coset $aH_E$ the horizontal tangent planes of its image
are given almost everywhere by $z\mapsto A(az)E$. This is the
Gauss map of the leaf. Its values in the open cell are graphs
of linear maps on $E$. Their slopes can be studied even when
the projection of the image leaf has several sheets. Once the
tangent plane is constant along each good leaf, a comparison
at infinity identifies the planes on parallel leaves. Repeating
this for a dense family of translates of $E$ gives the linear
constraints sought above (\S\ref{prin:gausssection}).
\index{Gauss map}

\lead{Highest weights and defining relations.}
Once $E$ is a line, lowering a single vector generates $V$.
The same ordering of weights now serves two purposes. In the first
proof it singles out a homology class whose coefficient is
non-negative and grows along a one-parameter subgroup. The sign
requires control of the compact elements stabilising the chamber
(Corollary~\ref{prin:highest}). In the second proof it limits the
relations needed to present the algebra. This time we seek a
representation in which those relations hold and the image fails
to be nilpotent.

\subsection{Why two arguments?}

Project a translate of the leaf generated by $E$ back to that
leaf after applying the map and a suitable graded automorphism.
Locally, different sheets of the projection can have opposite
orientations. Degree one permits, for instance, two positive
preimages and a negative one. A vanishing signed count on part
of the fibre does not imply that this part is empty. We can
either separate sheets before counting, or vary the weights
with which we count them.

\lead{The first proof.}
On pieces where the projection is bilipschitz we can speak of
the remaining coordinates as functions of the projected point.
Signed sums obey differential equations. The first proof recovers
polynomial branches from these equations and uses commuting planes
to decide which pieces can be treated separately. The passage back
from counts on the target to a divergence equation on the source
is Lemma~\ref{flux:div}. It requires a projection with invertible
differential almost everywhere. For a highest space of dimension
two a separate orientation argument is needed.

\lead{The second proof.}
First conjugate a translation. This gives a putative counterexample
whose displacement in the first two layers is bounded.
A suitable projection is now proper, with degree of absolute value
one. Instead of separating pieces at the outset, keep all moments
of the points in a fibre. For example, two opposite signs over the
same horizontal value may cancel. If their second coordinates are
$b$ and $b'$, the first moment in that coordinate has contribution
$b-b'$. If the points still agree, use the next coordinates.

For any finite fibre the procedure has a simple algebraic explanation.
A polynomial on a finite set of distinct points can be prescribed
arbitrarily. Thus all polynomial moments determine a signed atomic
measure. What makes this useful is that, on a commuting plane,
one and the same order of finite differences annihilates these
moments as functions of the \emph{base} point, however high the
horizontal powers. Only the upper powers enter the bound. This
explains the order of induction in \S\ref{short:highest}.
We can now interpolate on the finite union of fibres entering a
single difference. A tuple of non-zero aggregate mass
must therefore recur at arbitrarily small steps.
\index{moment!signed}\index{interpolation}

\lead{After the highest line.}
There is a second difference between the proofs. Once the first
layer is severely restricted, which higher layers are possible?
The first argument determines enough of them to exhibit a homology
class. The second asks instead which relations could generate the
defining ideal. It uses a differential on Lie algebra cohomology.
Here is the form of its conclusion that suggests why the second
approach can be shorter.

Let $V_{\mathbb C}$ be irreducible under the complexified semisimple
derived algebra, with highest weight $\mu$, as it is after
Theorem~\ref{short:line}. Choose a complex Cartan containing
the complexification of a maximal split torus of the real
derived algebra. Declare a root with non-zero restriction
positive if its restriction is positive in the chosen chamber.
Complete this choice with a positive system for the roots of
zero restriction. Let $\mathfrak f$ be the free graded Lie
algebra on $V_{\mathbb C}$ and $I$ the ideal defining $\n_{\mathbb C}$.
The space of generating relations is $I/[\mathfrak f,I]$. Call
$d\mu-\lambda$ the \emph{loss} of any weight $\lambda$ in
degree $d$. It is a non-negative integral combination of simple
roots. Order losses coefficientwise.
\index{loss!defining relation}

\begin{mainresult}[First relations]\label{intro:relations}
In the minimal counterexample, take a non-trivial highest weight
$\lambda$ in degree $d$ of the generating relations. If no weight in
a strictly higher degree has loss at most $d\mu-\lambda$, this loss
is a single simple root whose coroot pairs positively with $\mu$.
\end{mainresult}

The assertion is conditional on the existence of the minimal
counterexample. See Theorem~\ref{short:relation} and the duality
argument following it. If the requisite simple-loss brackets
already vanish in degree two, the assertion leaves only trivial
modules as possible additional generators. An equivariant map into
a Lie algebra with no invariant vectors kills all such modules.
One need only find a target where the quadratic relations hold but
the image generates a non-nilpotent algebra. This replaces a
calculation in arbitrarily high degrees by the construction of
a few matrices.

\subsection{Reading guide}

To compare the two proofs, read the diagram across at each level.
The first row after the fork asks how to recover a tangent plane
from a signed projection. The next asks what the resulting
restrictions on the brackets allow.
\[
\begin{array}{ccc}
 \multicolumn{3}{c}{\text{Minimality, energy and the highest space
 \quad \S\S\ref{red:horizontal}--\ref{mult:faces}}}\\
 \swarrow &&\searrow\\
 \text{Polynomial branches} &&\text{Signed moments}\\
 \text{\S\S\ref{red:leaves}--\ref{mult:structure}}&&
 \text{\S\S\ref{short:leaves}--\ref{short:highest}}\\
 \downarrow&&\downarrow\\
 \text{Faces and homology}&&\text{Faces and generating relations}\\
 \text{\S\S\ref{wall:projection}--\ref{split:higher}}&&
 \text{\S\S\ref{short:walls}--\ref{short:double}}\\
 \searrow&&\swarrow\\
 \multicolumn{3}{c}{\text{No minimal counterexample}}
\end{array}
\]

For the application alone read Theorems~\ref{aff:main}
and \ref{intro:translation}, followed by Lemma~\ref{red:shift}.
For either full proof begin with
\S\S\ref{red:horizontal}--\ref{mult:faces}. The final two lemmas
of \S\ref{mult:faces} can wait until the first use of a path in
the root diagram, in \S\ref{wall:projection} or \S\ref{short:path}.
The representation
theory used below is that of finite dimensional semisimple Lie
algebras, for which see Etingof \cite{Etingof}*{\S\S19--26 and 30--32}.

\emph{First route.} Theorem~\ref{red:reduction} gives irreducibility
of the identity component. Theorem~\ref{mult:multiple} gives the
highest line. Theorem~\ref{mult:simple} leaves a reduced rank-one
case or a split algebra. Theorem~\ref{split:final} excludes both.

\emph{Second route.} Begin again at Lemma~\ref{short:translations}.
Theorem~\ref{short:line} gives the highest line. In higher rank
Theorem~\ref{short:face} and Proposition~\ref{short:splitform}
lead to the argument by relations of
\S\S\ref{sym:extra}--\ref{short:split}. For rank one read
\S\S\ref{short:rankone}--\ref{short:double}, including the
three-chain from Lemma~\ref{split:chain}. The latter calculation
is common to the two routes.

Each route rules out a minimal example for every fixed step bound.
This proves Theorem~\ref{aff:main} subject to the indicated
reductions. Theorem~\ref{intro:translation} is proved before either
route begins.

\subsection{AI statement}\label{intro:ai-statement}
This paper is a companion to \emph{Quasi-isometric rigidity of nilpotent groups}.
The entire project was carried out
with the assistance of GPT-6.2 Astra and, subsequently, GPT-6.3 Astra,
as well as through numerous conversations with GPT-6 Pro. All proofs
were found by the AI.

My only intellectual contribution to the project was to share with
the AI some ideas that Arthur Bartels and I had developed twenty years
ago concerning an approach based on rational homotopy theory, together
with a few notes of my own accumulated over two decades of intermittent
work on the problem. It is difficult to assess how much this material
contributed to the eventual solution.

I suspect that my more significant contribution was simply persistence.
Whereas GPT-6.3 Astra had solved several other problems and conjectures
I had posed within thirty minutes to three hours, this project required
a sustained effort. In the course of the project, I observed some
intriguing plateaus. ChatGPT would wander through the space of
nilpotent groups, establishing rigidity in an increasing number of
special cases by ad hoc arguments, without any discernible general
pattern emerging. Progress resumed when I presented the AI with
potential counterexamples at the very limits of the methods it had
developed up to that point.

The Lean formalization of the entire project is hosted on GitHub at\newline
\url{https://github.com/hydeparksa/geometry_nilpotent_groups-formalization}.

I do not consider myself an author of this paper in the traditional
sense, and I do not yet fully understand the proofs. I see myself as
a provider of experimental data. For me, the real intellectual work
begins now, with the task of understanding the proofs, absorbing the
ideas behind them, and developing them further. I look forward to
this work and invite others to join me in it.
% Global Carnot affinity. Reduction and common estimates.
\section{Horizontal equations and the minimal example}\label{red:horizontal}
\index{Pansu differential}\index{horizontal derivative}
\notation{W}{W=V_2}{second layer}
\notation{Wc}{W_c}{central part of W}
\notation{DH}{D_H}{horizontal derivative}
\notation{Ahat}{\protect\widehat{A}}{graded extension}

We first explain how a differential constraint can force polynomiality. We
then use the geometry of cosets to compare translations and reduce the
problem to a minimal counterexample with an irreducible horizontal action.

Let \(N\) be a Carnot group with graded Lie algebra
\(\mathfrak n=\bigoplus_{j=1}^c V_j\), generated by
\(V=V_1\). Write \(W=V_2,\ Z=V_3\) and
\[
  T(x,y,z)=[x,[y,z]],\qquad S=\{x\in V:[x,W]=0\},
  \qquad W_c=\{b\in W:[V,b]=0\}.
\]
Here \(p:N\to V\) denotes abelianisation and \(W_c\) denotes the central part of
\(W\), regardless of the step. We use \(\delta_r\) for the graded
dilations, \(D_X\) for the left invariant field with value \(X\) at
the identity, and \(D_H\) for the horizontal differential in this
frame. The full group of first blocks of graded automorphisms is
\(\mathcal A\), and \(\widehat A\) is the extension of \(A\in\mathcal A\).
Generation makes the extension unique. Write \(A(g)=D_H(pF)(g)\)
for the first block of a bilipschitz map \(F\) where defined.

We use Pansu's differentiation theorem \cite{Pansu}*{Theorem 2} for Lipschitz maps of Carnot
groups. At almost every \(g\) the rescaled maps
\[
 x\longmapsto\delta_{1/r}\big(F(g)^{-1}F(g\delta_r x)\big)
\]
converge locally uniformly as \(r\downarrow0\) to a graded
homomorphism. For bilipschitz self-maps this is a graded
automorphism by the lower bound and equality of dimensions.
Bilipschitz maps preserve Haar-null sets in both directions since
Haar measure is proportional to Hausdorff measure in the homogeneous
dimension. Thus the chain rule, which follows directly by composition
of the rescalings, applies almost everywhere also to the inverse.
We use that Lipschitz curves for the Carnot distance are horizontal
and determined by their initial point and first projection. Indeed
the left increments in degree \(j\) are \(O(|\Delta t|^j)\) by
homogeneity. In local exponential coordinates the curve is Lipschitz
and its ordinary left velocity therefore lies in \(V\) almost
everywhere. The equation for a prescribed horizontal velocity
integrates successively in the layers. In particular two continuous
Lipschitz maps with the same first coordinate and the same base value
agree, by joining points with horizontal paths.

\subsection{Polynomial solutions and a gradient estimate}

We record an algebraic criterion used several times. A word means
a product of horizontal derivatives. A system of homogeneous
left invariant linear equations on finitely many unknowns may
assign different integer degrees to the unknowns, with derivatives
adding their Carnot degree. Its character equations are obtained
by replacing horizontal generators by the values of a complex
linear functional on \(V\) and brackets by zero.

\begin{lem}[Finite type]\label{red:module}
\index{character equations}\index{finite type}\index{universal enveloping algebra}
If the character equations have only the zero solution at each
non-zero complex functional, all sufficiently long words on the
unknowns are left consequences of the equations. On a connected
open set every distributional solution is polynomial in exponential
coordinates. This also holds with polynomial right hand sides, with
a degree bound depending only on the system and the degrees of
those polynomials.
\end{lem}
\begin{proof}
Over the complex enveloping algebra form the graded left module
on the unknowns modulo the rows of the system. Modulo the action
of the derived ideal the module is presented over a polynomial
ring. The maximal minors annihilate it by the adjugate formula.
Their common zero set is contained in the origin, so their ideal
contains a power of each coordinate by the Nullstellensatz.
The quotient is finite dimensional. Lifting a homogeneous basis
and descending in degree shows that the original module is finite
over the enveloping algebra of the derived ideal.

For any bounded-below graded module with this finiteness property,
induct on the step to prove finite dimension. Step one is immediate.
In higher step, dividing out the action of the central last layer
\(V_c\) gives a finite-dimensional quotient by induction. Lifting
again shows finiteness over the central polynomial algebra
\(\operatorname{Sym}(V_c)\). Every fibre at a non-zero parameter is
zero. Indeed it is a finite-dimensional Lie algebra representation
on which some element of \(V_c\) acts by a non-zero scalar, impossible
by taking the trace of a sum of commutators. Applying the same
maximal-minor argument to a finite presentation over this polynomial
algebra gives finite dimension.

Consequently all words of sufficiently high degree are zero in the
formal module. Their expressions as left consequences can be taken
homogeneous. On polynomial right hand sides the resulting derivatives
vanish for sufficiently high degree, since a horizontal derivative
lowers weighted degree by one. Smooth by small left translations on
interior sets. These word identities persist and Taylor expansion
along \(x\exp(tY)\) terminates uniformly in \(Y\in\mathfrak n\),
as every field is a sum of words of positive length. At fixed \(x\)
this gives polynomials on a small exponential box of uniformly bounded
degree. Such a space is distributionally closed. The polynomial
coordinate changes under translation and uniqueness on open overlaps
give one polynomial on the whole connected set.
\end{proof}

\begin{lem}[Projected gradient]\label{red:gradient}
\index{rank-one matrix}\index{gradient estimate}
Let \(U\) be a finite-dimensional real vector space, and
\(B\subset\operatorname{Hom}(V,U)\) a linear subspace containing
no rank-one matrix even after complexification. Let
\(\mathcal L u=\operatorname{pr}_{B^\perp}D_Hu\) for fixed Euclidean
metrics. Then \(\mathcal L u=0\) has only polynomial solutions.
For compactly supported smooth \(u:N\to U\),
\begin{equation}\label{red:1212}
                    \|D_Hu\|_2\le C\|\mathcal L u\|_2 .
\end{equation}
The estimate extends to compactly supported functions with weak
horizontal first derivatives and values in \(L^2\).
\end{lem}
\begin{proof}
At a complex character \(\xi\ne0\) the equation for \(v\in U_\mathbb C\)
is \(v\otimes\xi\in B_\mathbb C\). By Lemma~\ref{red:module} every
word of some fixed length \(m\ge2\) on \(u\) is a constant linear
combination of words of length \(m-1\) on \(\mathcal L u\).

Here are details converting this identity into an estimate.
Write \(T(K)u(g)=\int K(y)u(gy)\,dy\) and \(K_r\) for the
mass-preserving dilation of a kernel to scale \(r\). A compactly
supported smooth kernel annihilating all polynomials through
a sufficiently high degree is a sum of words of length \(m\) in
left invariant fields from \(V\) applied to compactly supported
smooth kernels.
To see this, first decompose a compact mean-zero kernel into Euclidean
derivatives. Subtract the marginal in the first variable times a
fixed mass-one bump in that variable and take the primitive of the
difference. Continue on the marginal in the remaining variables.
If the input has vanishing ordinary moments through degree \(M\),
each difference has the same cancellations and the primitives retain
them through \(M-1\) by integration by parts. Haar measure in these
coordinates is Lebesgue measure up to a constant. Rewrite this
divergence in the left invariant frame, whose matrix and inverse are
polynomial by the triangular group law. Its fields are divergence
free. Expand higher fields as commutators, leave the first horizontal
field outside, and absorb the other derivatives into the kernels.
Each operation loses only a fixed number of moments by transposition
on polynomials. Iteration proves the assertion.

Take a smooth compact kernel \(\chi\) of mass one annihilating
nonconstant monomials through a sufficiently high degree, obtainable
by duality on a finite polynomial space. For a horizontal \(X\),
\[
 D_X T(\chi_r-\chi_{2r})u=r^{-1}T(K_r)u,\qquad
                 K=-D_X^{\mathrm{right}}(\chi-\chi_2),
\]
where the field on the kernel is right invariant. This kernel has
the cancellations just required. Move the \(m\) derivatives in its
decomposition onto \(u(gy)\), replace the resulting words by the
identities above and integrate the \(m-1\) derivatives back. The
scale factor is \(r^{-1}r^m r^{-(m-1)}=1\). Thus the left side is
a sum of \(T(L_r)\mathcal L u\) for fixed compact smooth matrix
kernels of integral zero, since \(m-1\ge1\).

For each such kernel, \(T_j=T(L_{2^j})\) satisfies
\[
      \|T_j^* T_k\|_{2\to2}+\|T_j T_k^*\|_{2\to2}
                          \le C2^{-|j-k|}.
\]
Subtract the untranslated larger kernel against the smaller one,
use the \(L^1\) translation bound by distance along horizontal paths
on either side, and apply Young's inequality. The same proof works
for the adjoint kernel \(L(y^{-1})^*\).
For the Cotlar--Stein estimate put \(S=\sum_{j\in J}T_j\)
on a finite interval. Expand \((S^*S)^n\). Bound each
word by the geometric mean of the estimates from pairing
adjacent factors starting at the first and at the second
factor, bounding the two unpaired ends by \(\sqrt C\).
Summing the first index and then all consecutive differences gives
\[
  \|S\|^{2n}\le |J| C^n
                    \left(\sum_{k\in\mathbb Z}2^{-|k|/2}\right)^{2n-1}.
\]
Take roots and send \(n\) to infinity for a bound independent
of \(J\). The left sides telescope
to \(D_X u\) distributionally from scale zero to infinity by the
approximate identity and the decay of the large-scale averages of
compactly supported functions. This proves \eqref{red:1212}.
Smoothing by left translations gives the last assertion.
\end{proof}

\begin{prop}[Liouville principle]\label{prin:liouville}
\index{Liouville principle}\index{rank-one matrix}\index{finite type}
Let \(\mathcal B\subset\operatorname{End}(V)\) be a linear subspace
whose complexification contains no rank-one matrix. Let \(F\) be a
global bilipschitz self-map of \(N\) with \(A(g)\in\mathcal B\) for
almost every \(g\). Then \(F\) is affine.
\end{prop}
\begin{proof}
The first coordinate \(u=pF\) is Lipschitz, and
\(\operatorname{pr}_{\mathcal B^\perp}D_Hu=0\) almost everywhere,
hence distributionally. By Lemma~\ref{red:gradient} it is a
polynomial in exponential coordinates. For fixed \(g\) the function
\(r\mapsto u(\delta_rg)\) is then a polynomial in \(r\), and it is
\(O(r)\) as \(r\to\infty\) by the Lipschitz bound. Thus \(u\) has no
monomial of weighted degree greater than one, that is
\(u(g)=u(1)+A_0\,p(g)\) for a constant matrix \(A_0\). This matrix is
the first block at every Pansu point, so it belongs to \(\mathcal A\).
The map \(g\mapsto\widehat A_0^{-1}\big(F(1)^{-1}F(g)\big)\) is
Lipschitz, fixes the identity and has first coordinate \(p\). It is
the identity map, since a Lipschitz map is determined by its first
coordinate and one value.
\end{proof}

\subsection{The normal closure and horizontal displacements}

For \(E\subset V\), let \(H_E\) be the homogeneous subgroup it
generates and \(I_E\) its connected normal closure. The intrinsic
Carnot metric of \(H_E\) and the restriction of the ambient metric
are bilipschitz equivalent by homogeneity and compactness of the
unit sphere.

\begin{lem}\label{red:normal}
\index{normal closure}\index{invariant cosets}
\notation{HE}{H_E}{subgroup generated by E}
\notation{IE}{I_E}{normal closure}
A globally Lipschitz real function constant on every line
\(g\exp(\mathbb R X)\), \(X\in E\), is constant on left cosets of
\(I_E\). If a global bilipschitz self-map has \(A(g)E=E\) almost
everywhere, it maps the cosets of \(H_E\) and those of \(I_E\) onto
cosets of the respective groups.
\end{lem}
\begin{proof}
For the function set \(d_f(h)=\sup_g|f(gh)-f(g)|\). It is continuous,
symmetric under inversion and subadditive under multiplication.
Call a homogeneous vector trivial if its exponential line belongs
to the zero subgroup. Such vectors form a linear subspace in each
degree. By descending induction on the sum of degrees, \([a,b]\)
is trivial whenever \(a\) is trivial and \(b\) homogeneous. Indeed
the trivial spaces in strictly higher degrees already form an ideal.
Modulo that ideal
\[
          \exp(Ra)\exp(tb/R)\exp(-Ra)
                  =\exp(tb/R+t[a,b]).
\]
All further brackets with \(a\) are trivial by the induction
hypothesis. The value of \(d_f\) on the left tends to zero as
\(R\to\infty\), proving the claim. This gives the first assertion.

Fix a generator in \(E\) and let \(c\) be the image of a typical
parallel line. Almost everywhere in \(t\), the point \(c(t+h)\)
lies within \(o(|h|)\) of \(c(t)H_E\). To integrate this assertion,
start at \(H_E\) and take successive normalisers. These are closed
subgroups and reach the whole group by nilpotence.

Descend this tower. Suppose all increments of \(c\) lie in the
normaliser of a term \(J\). Fix \(s\) and put \(u(t)=c(s)^{-1}c(t)\).
Distance to \(J\) is constant on \(u(t)J=Ju(t)\) by left invariance.
Thus \(d(u(t),J)\) is Lipschitz with derivative zero almost everywhere.
It vanishes at \(s\), hence everywhere. Descending to \(H_E\) and using
continuity, we obtain the assertion for every parallel line.
Generation gives preservation of \(H_E\)-cosets.
Apply the first assertion to distances from
points in the quotient by \(I_E\) after projection of the map.
Apply the same reasoning to its inverse to obtain equality. The
induced map of the normal quotient is bilipschitz by the quotient
distance.
\end{proof}

In left coordinates write a Lipschitz map locally as
\(F(g)=g\exp k(g)\), \(k=\sum_j k_j\), and \(u=k_1,\ v=k_2,\ z=k_3\).
Along almost every parallel horizontal line the contact equation is
\begin{align}
 D_X k&=[k,X]+\psi(\operatorname{ad} k)D_X u,
           &\psi(t)&=\frac{t}{1-\exp(-t)},\label{red:contact}\\
 D_Xv&=-[X,u]+\tfrac12[u,D_Xu],\nonumber\\
 D_Xz&=-[X,v]+\tfrac12[v,D_Xu]
                   +\tfrac1{12}[u,[u,D_Xu]].\nonumber
\end{align}
Indeed the left velocity \(X+D_Xu\) equals
\(e^{-\operatorname{ad}k}X+\psi(\operatorname{ad}k)^{-1}D_Xk\).
The series terminate by nilpotence. All equations hold also weakly.

\begin{lem}[Translation comparison]\label{red:shift}
\index{translation comparison}
\notation{DE}{D_E}{first kernel in E}
\notation{KE}{K(E)}{comparison kernel}
Let \(F\) be a global bilipschitz self-map, \(F(1)=1\). Suppose
\[
  C(T)=\ker T(V,V,\cdot)=\{v:[V,v]\subset W_c\}=0
\]
without assuming \(S=0\), and suppose \(A(g)E=E\)
almost everywhere. Set
\[
 D_E=\{x\in E:T(x,E,E)=0\},\qquad
 K(E)=\{v\in V:T(v,V,E)=0\}.
\]
Assume either \(T(E,E,E)=0\), or both \([E,[V,D_E]]=0\) and
the following leaf property. Every global bilipschitz self-map of
\(H_E\) has first coordinate modulo \(D_E\) affine in
the horizontal input. For any horizontal Pansu block \(A\) at a differentiation
point, \(pF(g)-A p(g)\in K(E)\) for every \(g\in N\). More precisely,
with \(q\) the projection modulo \(W_c+\bigoplus_{j\ge4}V_j\),
for homogeneous \(b\in\operatorname{Lie} I_E\) of degree \(j\ge2\)
one has
\begin{equation}\label{red:shifts}
 \begin{split}
 qF(g\exp(tb))&=qF(g)\,q\exp(t\widehat A b),\\
 qF(\exp(tb)g)&=q\exp(t\widehat A b)\,qF(g).
 \end{split}
\end{equation}
In particular \([pF(g),\widehat A b]=\widehat A[p(g),b]\)
for \(b\in[V,E]\).
\end{lem}
\begin{proof}
Every such \(A\) preserves \(E\) by differentiating the coset
inclusion of Lemma~\ref{red:normal}. Postcompose by
\(\widehat A^{-1}\), which preserves \(K(E)\) and the kernel
of \(q\), so the chosen differential is now the identity.
We retain \(F(1)=1\), even if the differentiation point differs
from the identity. Prove \eqref{red:shifts} by descending induction.
Write \(\Psi_t=F L_{\exp(tb)}F^{-1}\), where \(L\) denotes left
translation. Use \(u,v,z\) for the three coordinates of
\(\log(g^{-1}\Psi_t(g))\), reading \(v\) modulo \(W_c\).
By Lemma~\ref{red:normal}, \(u\in E\).
The right translation in the input of \(F\) has displacement
\(O_b(|t|^{1/j})\) in the Carnot distance. Changing it to left
translation introduces only factors of \(I_E\) in degrees \(>j\)
since \(\operatorname{Ad}_{g^{-1}}b-b\) has those degrees.
By induction those factors transfer on the right, with only a
possible central third coordinate when \(j=2\). Thus uniformly in
the base we have
\[
 |u|\lesssim_b |t|^{1/j},\qquad |v|\lesssim_b |t|^{2/j},
 \qquad |z|\lesssim_b |t|^{3/j}\quad(j\ge3\text{ for the last bound}).
\]
Any fixed linear projection of \(u\) constant on cosets of \(I_E\)
vanishes. Indeed \(\Psi_t\) stays on each such coset, so the projected
value adds \(m\) times under iteration, with bound \(O_b(|mt|^{1/j})\).

If \(T(E,E,E)=0\), then \(D_Xv=-[X,u]\) modulo
\([E,E]+W_c\). The projected function is globally Lipschitz, by
the uniform bound on the derivative and horizontal integration.
It is constant on \(E\)-lines and thus on \(I_E\)-cosets.
All its left invariant derivatives are invariant there as well,
using left translations by the normal subgroup. The iteration
observation on each projected bracket gives
\([V,u]\subset [E,E]+W_c\). In the second case the restrictions of
\(\Psi_t\) between \(H_E\)-cosets, after left basing, are bilipschitz
self-maps of \(H_E\). The bounded horizontal displacement is affine
modulo \(D_E\) on each leaf and hence constant there modulo \(D_E\).
It is globally Lipschitz as a difference of first coordinates.
Lemma~\ref{red:normal} and iteration give \(u\in D_E\).

In either case the span \(L\) of all values of \(u\) for fixed \(t\)
satisfies \(L\subset E\) and \([E,[V,L]]=0\). Jacobi gives
\([L,L]\subset W_c\). Hence \(D_Xv=-[X,u]\) modulo \(W_c\), and
\(v-b_0\in[V,L]\bmod W_c\) for \(b_0=v(1)\). By
\eqref{red:contact},
\[
 D_X\big(z-\tfrac12[b_0,u]+[p(g),b_0]\big)=-[X,v-b_0].
\]
The right side is bounded and zero on \(E\). As above the corrected
coordinate is invariant under \(I_E\), then so are its derivatives.
These determine \(v\bmod W_c\). Differentiating once more gives
invariance of \([X,u]\bmod W_c\) for all \(X\). These brackets
determine \(u\), by the hypothesis \(C(T)=0\). Iteration proves \(u=0\).

Now \(q\Psi_t(g)=\exp(b_t+c_t)\,qg\) for fixed second and third
coordinates in the quotient, by horizontal path lifting. They are
continuous additive functions of \(t\), hence linear. For \(j>3\)
both are zero by growth at infinity. For \(j=3\) only the third
survives. For \(j=2\) the third value at the identity vanishes by
the right displacement bound \(O_b(|t|^{3/2})\) there at zero.
On returning to right translation at any fixed point, the relative
third component is linear in \(t\), since the only extra term comes
from the already transferred degree-three bracket. Thus it too is
zero by the same small-time bound. In each case the surviving
degree-\(j\) coefficient is \(qb\) by Pansu differentiation of the right
translation at the chosen point. This proves \eqref{red:shifts}.

For \(b\in[V,E]\), compare both identities using
\(g^{-1}\exp(tb)g=\exp(t b-t[p(g),b])\) through degree three.
The higher terms belong to \(I_E\) and have already been treated.
This gives \([pF(g),b]=[p(g),b]\) in the normalisation.
Undoing the postcomposition yields the bracket identity in the
statement. Since \(\widehat A[V,E]=[V,E]\), it gives the claimed
inclusion in \(K(E)\).
\end{proof}

The common kernel \(C(T)\) is intrinsic and satisfies
\([V,C(T)]\subset W_c\) and \(C(T)\subset S\) by Jacobi.
Its generated ideal is \(C(T)+[V,C(T)]\), since \(W_c\) is central.
Thus if \(C(T)\ne0\), every global bilipschitz self-map descends
to a bilipschitz map modulo this ideal by Lemma~\ref{red:normal}.
The quotient retains the full third layer and has zero common
kernel. At every Pansu point of the original map the induced graded
differential is the differential on the quotient, by lifting compact
sets in exponential coordinates and projecting the rescalings.
This observation requires no descent through the whole fourth
term of the lower central series.

\begin{prop}[Minimal horizontal rank]\label{red:minimal}
\index{minimal counterexample}\index{irreducibility}
Fix a finite upper bound on the step. Among all failures of global
affinity with \(S=0\) and step between three and this bound, choose
one of least \(\dim V\). Normalise by translating a Pansu point and
its image to the identity and postcomposing with the inverse of its
graded differential. Choose the point with first block in the
essential range. No non-zero proper real subspace is invariant under almost every
normalised first block.
In particular \(\mathcal A\) acts irreducibly.
\end{prop}
\begin{proof}
Almost every point admits the stated choice. For the normalised
map the identity matrix belongs to the essential range. Use the
group generated by that range, so any subspace preserved almost
everywhere is invariant under this group by closedness. Suppose
there is such a proper non-zero space and take a minimal one \(E\).
Then \(D_E\) is invariant and either \(E\) or zero. In the first
case the internal triple vanishes. In the second the leaf group
has step at least three, smaller horizontal dimension and faithful
third layer, meaning that its passive kernel is zero. Minimality
gives affinity there. Lemma~\ref{red:shift} yields
\(pF-p\in K=K(E)\). This is a proper invariant subspace since
\(K(E)=V\) would imply \(E\subset S\) by Jacobi.

While \([K,[V,D_K]]\ne0\), apply the same lemma to \(D_K\), which
has zero internal triple, and replace \(K\) by \(K\cap K(D_K)\).
This decreases dimension and retains the displacement. At a
non-zero stable space, \(D_K+[K,D_K]\) is exactly the ideal of
\(D_K\) in the algebra generated by \(K\), since
\([K,[K,D_K]]=0\). When \(D_K\ne K\) the quotient retains its
third layer, has zero passive kernel and lower horizontal rank.
Every graded automorphism of the leaf preserves \(D_K\) by its
intrinsic definition. By Lemma~\ref{red:normal} every bilipschitz
self-map of the leaf descends to that quotient. Minimality gives the
leaf property. If \(D_K=K\) use the internal-zero case directly.
Thus \(pF-p\in P=K\cap K(K)\), allowing also \(K=0\).

Since \(T(P,V,P)=0\), we have \([P,P]\subset W_c\). For the normalised
map \eqref{red:contact} and basing give \(v\in[V,P]+W_c\), and
\[
  D_Xv=-[X,u]\bmod W_c,\qquad D_Xz=-[X,v],\qquad
  D_{[X,Y]}z=T(u,X,Y).
\]
The last equation follows by commuting the preceding two. At any
non-zero complex character it gives \(u=0\) since \(S=0\), then
\(v\bmod W_c=z=0\) by the first two equations. Apply
Lemma~\ref{red:module} with degrees \(2,1,0\). For fixed \(g\)
the function \(r^{-1}u(\delta_r g)\) is polynomial in \(r\)
since \(u(1)=0\). It is bounded on the positive half-line by
the Lipschitz bound and tends to zero at zero by normalisation.
Thus \(pF=p\), so every first block at a Pansu point is the identity.
Apply Lemma~\ref{red:normal} to each horizontal line. Its first
projection is injective, whence \(F(g\exp X)=F(g)\exp X\).
Generation and \(F(1)=1\) give the contradiction.
\end{proof}

\section{Pullbacks and the energy criterion}\label{red:pullbacks}

Two pairings enter the argument. A cycle of degree \(l\) and
weight \(q\) pairs with a closed form of the same degree and
weight to give a scalar test. In the divergence identities the
closed form has degree \(l-1\) and weight \(q-1\). A horizontal
differential supplies the missing degree and weight.

We turn a coefficient of the action on homology into a function of the
differential of a map. Its integral controls the horizontal energy on a
smaller ball. A rescaling argument will then promote the local estimate to
a global rigidity statement.

The Chevalley--Eilenberg complex of left invariant forms is graded
by weight, with a covector on \(V_i\) of weight \(i\). Use the same
positive weights on multivectors. A cycle means a chain killed by
the boundary dual to this differential. Write \(Q=\sum j\dim V_j\)
for homogeneous dimension. For a closed form \(\omega\) and a cycle
\(C\), homogeneous of the same degree \(l\) and weight, call
\index{Chevalley--Eilenberg complex}\index{cycle!homogeneous}\index{homology!matrix coefficients}
\notation{Q}{Q}{homogeneous dimension}
\begin{equation}\label{red:ce}
                 A\longmapsto\omega((\Lambda^l\widehat A)C)
\end{equation}
a test. We allow real linear combinations of tests, including
constants and first-block entries. All matrix coefficients on
homogeneous Lie algebra homology are such combinations by duality.

\subsection{Smoothing and the two divergence identities}

We recall the equal-weight case of the approximation in
Kleiner, M\"uller and Xie \cite{KMX}*{\S5 and Theorem 6.1}. We need the
approximating maps themselves later, to compute a signed degree.

For a locally Lipschitz map \(f\) of Carnot groups take a non-negative
smooth compactly supported kernel \(\chi\) of mass one, even in
exponential coordinates. Define \(f_t\) by
\index{smoothing}\index{centre of mass}
\begin{equation}\label{red:mean}
     \int\chi_t(g^{-1}y)\log\big(f_t(g)^{-1} f(y)\big)\,dy=0 .
\end{equation}
The triangular BCH equations give a unique smooth solution on
interior sets for small \(t>0\). The operation commutes with left
translations and fixes graded homomorphisms. At a given \(g,t\)
centre at \(g,f(g)\) and scale by \(1/t\). At the resulting unit
scale the input map has bounded image on fixed balls. The mean
and all fixed jets there have bounds by differentiation on the
kernel. At a Pansu point the recentred maps converge uniformly on
these balls to the differential. Thus the unit-scale smoothed jets
converge to those of that homomorphism. In particular \(f_t\) moves
\(f\) by \(O(t)\) locally and an output form of weight \(b\)
evaluated after smoothed pullback on an input of weight \(a\)
is \(O(t^{b-a})\) for locally bounded coefficients. At \(a=b\)
and continuous coefficients it converges locally in \(L^1\) to the
Pansu evaluation.

The two identities differ only in where we put the test function.
Let \(C\) be an \(l\)-cycle of weight \(q\) in the source and
\(\omega\) a closed left invariant \((l-1)\)-form of weight
\(q-1\) in the target.
For smooth functions \(\varphi,\eta\) on the source and target,
respectively, with \(\varphi\) compactly supported, we have
\[
             \int d\big(\varphi f_t^*(\eta\omega)\big)(C)=0 .
\]
Indeed the bracket terms give the boundary of \(C\), and the
derivatives of the coefficients integrate to zero by right
invariance of Haar measure. A component of weight \(j\) of
\(d\varphi\) leaves weight \(q-j\) for the pullback of \(\omega\).
A component of weight \(j\) of \(d\eta\) raises the weight to be
pulled back to \(q-1+j\). In either case the estimate is
\(O(t^{j-1})\). Thus only the horizontal parts remain in the limit.
Writing \(L=D_P f\), we obtain
\begin{equation}\label{red:twotests}
 \int (\eta\circ f)\,(d_H\varphi\wedge L^*\omega)(C)
 +\int \varphi\,\big(L^*(d_H\eta\wedge\omega)\big)(C)=0 .
\end{equation}

\begin{lem}[Divergence in the target]\label{red:closed}
\index{divergence!in the target}\index{pullback}
For a homogeneous \(l\)-cycle \(C\) of weight \(q\) and a closed
left invariant \((l-1)\)-form \(\omega\) of weight \(q-1\),
define \(b(C,\omega)\in V\)
by
\(\xi(b(C,\omega))=(\xi\wedge\omega)(C)\) for \(\xi\in V^*\).
For a global bilipschitz self-map let \(F_*dg=w(h)\,dh\) for Haar
measure and \(B(h)=A(F^{-1}h)\). Then
\[
  \operatorname{div}_H\big(w\,b((\Lambda^l\widehat B)C,\omega)\big)=0 .
\]
Here \(w\) is positive and bounded above and away from zero.
\end{lem}
\begin{proof}
In \eqref{red:twotests} take \(f=F\) and \(\eta\) compactly
supported. By properness we can take \(\varphi=1\) near
\(F^{-1}(\operatorname{supp}\eta)\). The first integral vanishes.
Changing variables by $F$ now gives the asserted divergence. The
density bounds follow from the Hausdorff measure comparison.
\end{proof}

\begin{lem}[Signed cofactor on the source]\label{red:cofactor}
\index{cofactor!signed}\index{divergence!in the source}\index{pullback}
\notation{B}{B}{projected horizontal block}
\notation{J}{J}{signed Jacobian}
\notation{VY}{V_Y}{cofactor field}
Let \(h:H\to H\) be locally Lipschitz on a Carnot group with first
layer \(E\). At points of invertible Pansu differential put
\[
   B=D_H(p_H h),\qquad J=\det D_Ph,\qquad V_Y=JB^{-1}Y,\quad Y\in E,
\]
where \(p_H\) is abelianisation. Use the signed determinant on the
whole Lie algebra and define \(V_Y\) everywhere the differential
exists by the horizontal block of its full adjugate applied to \(Y\).
These vector fields are locally bounded and
\begin{equation}\label{red:div}
 \operatorname{div}_H V_Y=0,\qquad
 D_H(\eta\circ h)V_Y=J(D_Y\eta)\circ h
\end{equation}
for smooth \(\eta\), in distributions and almost everywhere,
respectively. The preimage of a Haar-null set meets the set of
points of invertible differentiation in a null set.
\end{lem}
\begin{proof}
The cofactor is a block of the full adjugate. For an oriented Haar
form \(\Omega\), the form \(\iota_Y\Omega\) is closed by unimodularity.
It has weight one less than the homogeneous dimension of \(H\).
In \eqref{red:twotests} take \(f=h\), \(\eta=1\),
\(\omega=\iota_Y\Omega\) and for \(C\) the volume element dual to
\(\Omega\), a cycle by unimodularity. At each Pansu point
\((D_Ph)^*(\iota_Y\Omega)=\iota_{V_Y}\Omega\) by the polynomial
adjugate identity, even when the differential is singular. Thus
\(\int d_H\varphi(V_Y)=0\), which is the first identity.
Equivalently, \(\iota_Y\Omega\) belongs to the ideal \(J^*(H)\)
in \cite{KMXrumin}*{Theorem 1.2}. It wedges to zero with every
one-form vanishing on \(E\), since \(Y\in E\), and with the
exterior derivatives of these forms by degree. That theorem
applies to a locally Lipschitz map between open subsets of the
same Carnot group and gives \(d(h_P^*(\iota_Y\Omega))=0\).
The second identity in \eqref{red:div} follows by the chain rule
and the identity of a matrix times its adjugate with its determinant
times \(I\).
At each point \(x\) of invertible Pansu differentiation,
\begin{equation}\label{red:center}
 d(h(x'),h(x))\ge c_x d(x',x)\qquad (d(x',x)<r_x)
\end{equation}
for positive \(c_x,r_x\), by approximation on the unit sphere.
Fix countably many common lower bounds for the constants and
subdivide to sets of smaller diameter. This covers the good points
by countably many sets with bilipschitz restriction. Hausdorff
measure on the pieces gives the last assertion.
\end{proof}

\begin{lem}[Orientation]\label{red:orientation}
\index{orientation}
At Pansu points of an orientation-preserving bilipschitz self-map
the determinant of the graded differential on the full algebra
is positive. The maps \(F L_h F^{-1}\) preserve orientation.
\end{lem}
\begin{proof}
The based rescalings converge uniformly on a sphere in exponential
coordinates to an invertible linear map. The straight homotopy on
the sphere avoids zero for sufficiently close approximations, so
the sign of the determinant is the local degree. Dilations and
translations preserve orientation. The conjugates are isotopic to
the identity via a path to \(h\).
\end{proof}

\subsection{A local estimate from cycles}

\begin{thm}[Energy criterion]\label{red:energy}
\index{energy criterion}\index{rank-one matrix}
Assume \(S=0\). Let \(B\subset\operatorname{End}(V)\) be a linear
space with no complex rank-one matrix after complexification,
allowing \(B=0\). Suppose for each sufficiently large \(M\) a
linear combination \(P\) of \eqref{red:ce} satisfies
\begin{equation}\label{red:538}
 \begin{split}
 P(I)&=0,\qquad P(A)\ge c_M\operatorname{dist}(A-I,B)^2,\quad c_M>0,\\
 & A\in\mathcal A,\quad \det\widehat A>0,\quad
                       \|A\|,\|A^{-1}\|\le M .
 \end{split}
\end{equation}
Then every global bilipschitz self-map of \(N\) is affine.
\end{thm}
\begin{proof}
First we prove for orientation-preserving maps with a fixed
bilipschitz bound, on concentric balls in the domain,
\index{Caccioppoli inequality}
\begin{equation}\label{red:caccioppoli}
   \int_{B_r}|D_H(pF)-I|^2
       \le \frac{C}{r^2}\inf_{b\in V}\int_{B_{2r}}|pF-p-b|^2 .
\end{equation}
The constants may depend on the bound and the group. Take \(M\)
large enough for the Pansu blocks and for a neighbourhood of the
identity in \(\mathcal A\).

\emph{Normalisation.}
Work initially at scale one with a fixed larger ball \(B_L\).
After target left translation impose mean zero on \(u=pF-p\).
Put \(D=\|u\|_{L^2(B_L)}\), \(e=\|D_Hu\|_{L^2(B_L)}\).
With \(k(g)=\log(g^{-1}F(g))\), further target left translations
in successive higher layers give
\begin{equation}\label{red:zero}
                  \|k\|_{L^2(B_4)}\le CD,\qquad
                  \|k\|_{L^\infty(B_4)}\le C .
\end{equation}
Indeed a translation in layer \(j\) shifts that component by a
constant and leaves earlier ones unchanged. Set its mean to zero
on a smaller intermediate ball at each step. By \eqref{red:contact}
the horizontal derivatives of \(k_j\), \(j\ge2\), are sums of
terms with at least one lower undifferentiated component and with
the only derivative \(D_Hu\) bounded. The local Poincaré inequality
with fixed enlargement therefore gives \eqref{red:zero} successively.
For that inequality integrate differences \(a(gh)-a(g)\) along a
fixed horizontal path to each relative point \(h\) of length at
most twice its distance from the identity. For fixed \(h\), right
invariance and integration in \(g\) bound the \(L^2\) difference
by path length times the horizontal gradient norm on an enlarged
ball. Averaging the two points in the smaller ball gives the claim.
The same paths give the uniform bounds from bounded derivatives
and the normalisation. All statements along paths are justified
for almost every initial point by Fubini, or by left smoothing.
Choose the finitely many intermediate radii and \(L\) accordingly.

\emph{First variation.}
For a smooth map \(f\) let \(\mathcal P(f)\) be the combination of
ordinary pullbacks \((f^*\omega)(C)\) corresponding to \(P\). Denote
its linearisation at the identity along \(g\exp(s k(g))\) by
\(\mathcal L_1(k)\). The left differential varies by
\(J(Y)=D_Yk+[Y,k]\) in a left invariant direction \(Y\).
Equality of input and output weights allows only its diagonal
blocks \(Y\mapsto D_Y k_j\), \(Y\in V_j\), at first order.
This formula defines a distribution for continuous \(k\). For any
fixed compactly supported smooth \(\zeta\) in \(B_2\) we claim
\begin{equation}\label{red:variation}
             |\langle\mathcal L_1(k),\zeta\rangle|\le C_\zeta De .
\end{equation}
By \eqref{red:538} the linear functional on diagonal blocks vanishes
on all graded derivations, which exponentiate in the identity
component. Thus it is a linear combination of the entries of their
defining bracket equations. We have identically
\[
 J([X,Y])=D_XJ(Y)-D_YJ(X)+[X,J(Y)]-[Y,J(X)] .
\]
For \(X\in V\) every component above the first in \(J(X)\) is by
\eqref{red:contact} a sum of products containing both \(D_Xu\)
and an undifferentiated component of \(k\). They cost \(O(De)\)
in \(L^1\) by \eqref{red:zero}. Induct on bracket length in the
displayed identity. Components of \(J(Y)\) above the degree of
\(Y\) are linear combinations of these errors and their fixed
derivatives, since differentiation preserves the output layer
and a bracket raises it by the degree of its other argument.
In degree \(\deg X+\deg Y\) the identity gives precisely the
diagonal bracket equations modulo such differentiated errors.
Integration by parts proves \eqref{red:variation}.

\emph{Change of scale.}
For the means \eqref{red:mean} write \(k_t=\log(g^{-1}F_t(g))\),
\(T_t\) for the left velocity in time \(\log t\) and \(J_t\)
for the full left differential. Uniformly for \(0<t\le1\) on
\(B_2\), reducing the support of \(\chi\) if necessary,
\begin{equation}\label{red:jets}
 \|k_t\|_2\le CD,\qquad
 \|\delta_{1/t}T_t\|_2+
       \|\delta_{1/t}J_t\delta_t-I\|_2\le Ce .
\end{equation}
The three fields \(k_t,\delta_{1/t}T_t,\delta_{1/t}J_t\delta_t\)
are uniformly bounded. Also
\(\|k_{t_0}\|_{C^1(B_2)}\le C_{t_0}D\) for fixed \(t_0>0\).
For \(k_t\) compare the mean equations of \(F\) and of the identity
on the bounded coordinate sets of \eqref{red:zero}, using the
polynomial dependence on finitely many moments. For the last
assertion differentiate the translated kernels at fixed width.
For the other estimates fix \(g,t\) and set
\(f(y)=\delta_{1/t}\big(F(g)^{-1}F(g\delta_t y)\big)\).
By the mean equation and a change of variables, exactly
\[
        f_s(x)=\delta_{1/t}\big(F(g)^{-1}F_{ts}(g\delta_t x)\big).
\]
Its left differentials in \(x,\log s\) at \(x=1,s=1\) are
\(\delta_{1/t}J_t(g)\delta_t,\delta_{1/t}T_t(g)\).
No derivative of the centre \(F(g)\) occurs.
Compare \(f\) with the identity on a fixed ball.
At fixed \(y\) the difference
in exponential coordinates has \(L^2(dg)\) norm at most \(Ce\).
Indeed take a horizontal path to \(y\) with uniformly bounded
length. On the two normalised paths the horizontal controls differ
by \(D_Hu\) at the translated point applied to the original control.
The ODEs in bounded coordinates with bounded controls give the
endpoint estimate by integration and Gronwall's inequality. Use
Fubini for the translated Pansu points and right invariance for
the norm. With the outer centring and dilation held fixed,
differentiate the normalised mean kernels in position and width
at unit width. The two comparison values for the identity are
\(I,0\). The uniform bounds in normalised coordinates and the
integrated difference estimate give \eqref{red:jets}.

Choose \(0\le\zeta\le1\) supported inside \(B_2\) and equal to one
on \(B_1\). Then
\begin{equation}\label{red:scale}
 \left|\frac{d}{d\log t}\int\zeta
            \big(\mathcal P(F_t)-\mathcal L_1(k_t)\big)\right|
                  \le C_\zeta t(e^2+De).
\end{equation}
Indeed the variation of a pullback of a closed form is the exterior
derivative of its contraction with the velocity along the map.
Use this also at the identity with velocity
\(\dot k_t=\partial_{\log t}k_t\). The cycle eliminates the bracket
terms in the derivative. After integration by parts the coefficient
at \(D_Y\zeta\), up to a common sign, is a sum of differences
\[
 \omega\big(T_t\wedge(\Lambda^{l-1}J_t)\iota_\xi C\big)
           -\omega\big(\dot k_t\wedge\iota_\xi C\big)
\]
for a homogeneous basis field \(Y\) with dual \(\xi\). First
replace \(J_t\) by \(I\) in the first term. In normalised coordinates
this change has the prefactor \(t^{\deg Y}\) by the weight removed
from \(C\). It contains a normalised velocity and at least one
normalised differential error, each bounded in \(L^2\) by \(Ce\).
All remaining factors are bounded. For the remaining difference
use the unscaled inequality
\(|T_t-\dot k_t|\le C|k_t||T_t|\) from the exponential differential
and \(\|T_t\|_2\le Cte\). This proves \eqref{red:scale}.

At fixed \(t_0\) the integrated remainder is \(O_{t_0}(D^2)\)
by Taylor expansion, \(P(I)=0\) and the fixed-width \(C^1\) bound.
Integrate \eqref{red:scale} with \(dt/t\) to zero. The equal-weight
pullbacks converge in local \(L^1\) and \(k_t\to k\) locally
uniformly suffices for the distributional linear term. By
\eqref{red:variation}, Lemma~\ref{red:orientation} and
\eqref{red:538}, choosing \(t_0\) small and then using Young's
inequality gives for every \(\varepsilon>0\)
\[
 \int_{B_1}|\operatorname{pr}_{B^\perp}D_Hu|^2
                  \le \varepsilon e^2+C_\varepsilon D^2 .
\]
Apply \eqref{red:1212} to a cutoff times \(u\) to obtain the same
estimate for the full gradient on \(B_{1/2}\), adjusting constants.
After dilation to an inner ball of radius \(r\) the last integral
has the factor \(r^{-2}\) and the larger ball has radius \(L'r\)
for a fixed \(L'\). For \(1\le s<t\le2\) cover \(B_s\) by balls
of radius \((t-s)/(2L')\) with bounded overlap at enlargement \(L'\)
by taking separated centres. Choose \(\varepsilon\) so the gradient
coefficient after summing is at most \(1/8\), and use a common
constant \(b\) on the right. With \(I(s)=\int_{B_s}|D_Hu|^2\)
this gives
\[
 I(s)\le\tfrac18 I(t)+C(t-s)^{-2}\int_{B_2}|pF-p-b|^2.
\]
Iterate at \(s=2-2^{-j},\ t=2-2^{-j-1}\), \(j\ge0\). The sum has
ratio \(4/8\), proving \eqref{red:caccioppoli} by rescaling.

\emph{Compactness near the identity.}
Let \(e(F,r)^2\) be the average of \(|D_H(pF)-I|^2\) on \(B_r\).
For orientation-preserving maps with a fixed bilipschitz bound and
\(0<e_i=e(F_i,1)\to0\) there is a uniform \(C_*\) such that at
each fixed sufficiently small \(\theta>0\),
\begin{equation}\label{red:decay}
              \limsup_i e(F_i,\theta)/e_i\le C_* .
\end{equation}
Take a subsequence realising the limsup. As above choose
translations and write \(F_i(g)=g\exp(e_i k^{(i)}(g))\) on a fixed
smaller ball. Poincaré first bounds the centred horizontal
displacement in \(L^2\) by \(Ce_i\), then \eqref{red:zero} and
\eqref{red:contact} give uniform \(L^2\) bounds for \(k^{(i)}\)
and its horizontal derivatives. On an interior ball these functions
are precompact in \(L^2\). Right-translation differences at distance
\(a\) cost \(O(a)\) by horizontal paths, and smooth averages at a
fixed width are precompact. In \eqref{red:contact} divided by \(e_i\)
each nonlinear term costs \(O(e_i)\) in \(L^1\) by the two \(L^2\)
bounds and uniform bounds on undivided factors. A limit \(k\) thus
satisfies
\[
                D_X k_j=-[X,k_{j-1}]\qquad (j\ge2).
\]
Its first three components have zero character kernel for non-zero
characters by the commutator calculation in
Proposition~\ref{red:minimal}, and higher components then vanish
successively at the character. Lemma~\ref{red:module} with degrees
\(c-j\) gives polynomials of bounded degree. Their coefficients are
uniformly bounded by norm equivalence. Hence
\(\sup_{B_{2\theta}}|k_1-k_1(1)|\le C_0\theta\) uniformly
on such balls in the interior. By \eqref{red:caccioppoli}
and the strong \(L^2\) convergence at fixed \(\theta\),
\[
 \limsup_i\frac{e(F_i,\theta)^2}{e_i^2}
 \le \frac{C}{\theta^2 |B_\theta|}
               \int_{B_{2\theta}} |k_1-k_1(1)|^2\le C_*^2 .
\]
The bound is independent of \(\theta\).

\emph{Global conclusion.}
For an orientation-preserving map \(\Psi\) with bounded
\(p\Psi-p\), write \(e(R)=e(\Psi,R)\). By \eqref{red:caccioppoli},
\(R e(R)\) is bounded. Unless the gradient error vanishes almost
everywhere, \(e(R)>0\) for all sufficiently large \(R\).
Choose \(R_i\ge i\) such that
\[
           R_i e(R_i)\ge\tfrac12\sup_{R\ge i} R e(R) .
\]
Fix a small \(\theta\) with \(1/(2\theta)>C_*\) and take
\(r_i=R_i/\theta\), \(F_i=\delta_{1/r_i}\Psi\delta_{r_i}\).
Then \(e(F_i,1)=e(r_i)\to0\), but
\[
          e(F_i,\theta)/e(F_i,1)=e(R_i)/e(r_i)\ge1/(2\theta),
\]
contradicting \eqref{red:decay}. Thus \(D_H(p\Psi)=I\) almost
everywhere. By horizontal generation and lifting, \(\Psi\) is
a left translation.

Base an arbitrary global bilipschitz self-map \(F\) at the identity.
Suppose \(pF\) is constant on cosets of \(\gamma_{j+1} N\), starting
with \(j=c\). For \(h\in\gamma_j N\), \(pF(hg)=pF(gh)\), so
\(F L_h F^{-1}\) has bounded horizontal displacement by right
translation in the source. It is orientation-preserving, hence a
left translation. For \(h=\exp(tY_j)\), \(Y_j\in V_j\), the first
coordinate of this translation is additive in \(t\) and bounded by
\(C|t|^{1/j}\). For \(j\ge2\) it vanishes. Thus \(pF\) is constant
on cosets of \(\gamma_j N\), giving the induction down to \(j=2\).
Now the bounded-displacement conclusion applies to every \(h\in N\).
Hence \(F L_h F^{-1}=L_{F(h)}\), so \(F\) is an automorphism,
graded because it maps horizontal one-parameter subgroups to
horizontal ones.
\end{proof}

\begin{cor}[A restriction on the allowed blocks]\label{red:normalenergy}
Assume \(S=0\) and take \(B\) as in Theorem~\ref{red:energy},
with no complex rank-one matrix after complexification.
Let \(\mathcal G\) be a closed normal subgroup of \(\mathcal A\)
containing \(\mathcal A^0\). For affinity of a specified \(F\) whose
first blocks lie almost everywhere in one coset of \(\mathcal G\),
it suffices that for every sufficiently large \(M\) a test
as in \eqref{red:538} work on the orientation-preserving
elements of \(\mathcal G\) with the indicated bounds.
\end{cor}
\begin{proof}
For each \(h\) the blocks of \(F L_h F^{-1}\) lie in \(\mathcal G\)
almost everywhere by the chain rule, normality and preservation
of null sets. The first variation only uses the identity component,
and the rescalings in \eqref{red:decay} preserve the constraint.
Thus every application of the estimate in the global conclusion
is valid with this restriction.
\end{proof}

\section{Compact orbits and homology tests}\label{red:orbits}
\index{compact subgroup}\index{transpose stability}
\notation{a}{\mathfrak{a}}{infinitesimal action}
\notation{l}{\mathfrak{l}}{derived algebra}
\notation{K}{K}{compact subgroup}

Our next task is to find functions satisfying the energy criterion. A
highest weight singles out a candidate, but it may acquire a sign or move
to a different summand under a disconnected automorphism. We keep all
compact representatives in the test.

Assume from now on that \(\mathcal A\) is irreducible on \(V\)
and \(c\ge3\), so \(S=0\) by invariance and \(V_3\ne0\).
Use the transpose-stable metric of Lemma~\ref{mult:metric}.
We may change the horizontal metric since this changes the
Carnot metric by bilipschitz equivalence. Put
\[
  \mathfrak a=\operatorname{Lie}\mathcal A,\quad
  \mathfrak l=[\mathfrak a,\mathfrak a],\quad
  K=\mathcal A\cap O(V),\quad K_0=K^0 .
\]
The action \(\rho\) on each homogeneous homology group admits a
metric with \(\rho(A^{\mathsf T})=\rho(A)^{\mathsf T}\).
Indeed form each layer as the image of the corresponding tensor
power under iterated brackets. The kernel is invariant under the
action and its transpose, so the orthogonal quotient has this
property. Repeat on exterior powers, cycles and the complement of
boundaries in cycles. We may also take direct sums of these spaces.

\subsection{Weights and compact representatives}

Choose a maximal commuting space \(\mathfrak t\) of symmetric
elements of \(\mathfrak a\). Its simultaneous eigenspaces on \(V\)
are denoted \(V_\lambda\), now with a weight subscript instead of
a layer index. A root is a non-zero weight on \(\mathfrak a\) for the
commutator action of \(\mathfrak t\). Take \(D\in\mathfrak t\)
generic, separating distinct weights and off all root hyperplanes.
We can include finitely many homology spaces in the separation.
Let \(\mathfrak c\) be its open root chamber, and
\(\mathfrak u_+,\mathfrak u_-\) the sums of positive and negative
root spaces. Write \(\mathfrak m\) for the skew centraliser
of \(\mathfrak t\) inside \(\mathfrak a\), and set
\[
 M_*=\{k\in K:k\mathfrak t k^{-1}=\mathfrak t,\
                              k\mathfrak c k^{-1}=\mathfrak c\}.
\]
The trace pairing on symmetric elements will also identify weights
with vectors, written \(\lambda^\sharp\).

\begin{lem}\label{red:roots}
The trace form \(\operatorname{tr}(XY)\) gives the orthogonal
decomposition \(\mathfrak a=\mathfrak z\oplus\mathfrak l\) into
the centre and the perfect derived algebra. Both summands are
transpose stable. We have
\[
 \mathfrak t=(\mathfrak z\cap\operatorname{Sym}(V))
                   \oplus\mathfrak t_{\mathfrak l},
 \qquad \mathfrak t_{\mathfrak l}=\mathfrak t\cap\mathfrak l,
 \qquad
 \mathfrak a=\mathfrak u_-\oplus\mathfrak t
                         \oplus\mathfrak m\oplus\mathfrak u_+ .
\]
Every component of \(K\) meets \(M_*\), and
\(\mathcal A=\mathcal A^0 M_*\).
For \(X\) lowering by a positive root \(\alpha\), and \(e\in V_\mu\)
killed by all raising operators,
\begin{equation}\label{red:norm}
 [X^{\mathsf T},X]=\|X\|_F^2\alpha^\sharp,\qquad
       |Xe|^2=\|X\|_F^2\langle\mu,\alpha\rangle |e|^2 ,
\end{equation}
where the norm is Frobenius.
\end{lem}
\begin{proof}
The trace form is nondegenerate on every transpose-stable subspace,
and invariance gives \(\mathfrak l^\perp=\mathfrak z\) inside
\(\mathfrak a\). This proves the first decomposition and
\([\mathfrak l,\mathfrak l]=\mathfrak l\). The symmetric centre
belongs to \(\mathfrak t\) by maximality, and the zero space of
the commutator action splits into symmetric and skew parts,
the former exactly \(\mathfrak t\). Transpose interchanges opposite
root spaces. Pairing the symmetric neutral commutator
\([X^{\mathsf T},X]\) with \(H\in\mathfrak t\) gives
\(\operatorname{tr}(X^{\mathsf T}[X,H])=\|X\|_F^2\alpha(H)\).
This proves \eqref{red:norm}.

In any component of \(K\) maximise
\(\operatorname{tr}(D kDk^{-1})\) and put \(D'=kDk^{-1}\).
Variation by the skew operator \([D,D']\) gives \([D,D']=0\).
The symmetric centraliser of \(D\) is precisely \(\mathfrak t\)
by regularity, so \(D'\in\mathfrak t\), and comparison of the
two symmetric centralisers gives normalisation of \(\mathfrak t\).
For a root vector \(R\) of root \(\alpha\), the second derivative
along left multiplication by \(\exp(s(R-R^{\mathsf T}))\) is
\begin{equation}\label{red:second}
             -2\alpha(D)\alpha(D')\|R\|_F^2
\end{equation}
by the skew adjointness of the commutator action and orthogonality
of opposite root spaces for the Frobenius metric. Hence \(D'\)
belongs to the same chamber. Polar decomposition inside
\(\mathcal A\) gives the claim about all components.
\end{proof}

\begin{lem}[Top orbits]\label{red:orbit}
\index{highest space}\index{orbit!highest space}
Let \(E=V_\mu\) be the highest horizontal space for \(D\).
Write \(E_i\) for the distinct \(kE,\ k\in M_*\), with \(E_1=E\),
and \(S_i=\operatorname{span}_{A\in\mathcal A^0}A E_i\).
Then \(V=\bigoplus^\perp_i S_i\), and the full group permutes
these summands transitively. Let \(\Pi_i\) project orthogonally to
\(E_i\). For \(A\in\mathcal A^0\),
\begin{equation}\label{red:compression}
 \Pi_i A|_{E_i}\in
 \operatorname{span}_{\mathbb R}
             \{\exp X|_{E_i}:X\in\mathfrak m\}.
\end{equation}
Every endomorphism \(J\) of \(E_i\) commuting with \(\mathfrak m\)
extends uniquely to one on \(S_i\) commuting with \(\mathcal A^0\).
The extension preserves products and transposes. Moreover
\begin{equation}\label{red:chart}
 \mathcal A^0 E_i=K_0 E_i,\qquad
 \{T'\in K_0 E_i:\Pi_i|_{T'}\text{ invertible}\}
                       =(\exp\mathfrak u_-)E_i.
\end{equation}
If \(\mathfrak l\cap\operatorname{Sym}(V)\ne0\), the weight of
every \(E_i\) is non-zero on \(\mathfrak t_{\mathfrak l}\).
\end{lem}
\begin{proof}
The \(E_i\) are full weight spaces killed by all raising operators,
since \(M_*\) preserves the positive roots. Near the identity factor
\[
       A=\exp X_-\,\exp(H+X_0)\,\exp X_+,
 \qquad X_\pm\in\mathfrak u_\pm,\ H\in\mathfrak t,\ X_0\in\mathfrak m
\]
by the inverse function theorem. In \(\Pi_i A|_{E_j}\) the right
factor acts trivially and the left drops out by transposition.
The middle factor gives \eqref{red:compression} and zero cross
compressions. Both statements are linear conditions on \(A\),
so hold throughout \(\mathcal A^0\) by analyticity. Applying this
to \(A^{\mathsf T}B\) proves orthogonality. Lemma~\ref{red:roots}
and irreducibility give transitivity and spanning. Define
\[
             \widetilde J\Big(\sum A_j v_j\Big)
                       =\sum A_j Jv_j,\qquad
                       A_j\in\mathcal A^0,\ v_j\in E_i .
\]
Pairing against \(Bw\), \(B\in\mathcal A^0,\ w\in E_i\), moves
\(J\) across as \(J^{\mathsf T}\) by \eqref{red:compression}
for \(B^{\mathsf T}A_j\). This proves well-definedness and the
transpose rule. Uniqueness and multiplication follow on generators.

The stabiliser of \(E_i\) contains the neutral and positive
infinitesimal spaces. Together with the skew algebra they span
\(\mathfrak a\), since a lowering operator differs from its
transpose by a skew one. The compact orbit is therefore open in
the connected homogeneous space and closed by compactness, giving
the first equality in \eqref{red:chart}. The lowering orbit also
contains a neighbourhood of \(E_i\). The product factorisation and
analytic continuation show that \(S_i\) is spanned by \(E_i\) and
its strictly lowered words. Thus \(\exp(tD)\) sends every transverse
graph in the orbit to \(E_i\) in the limit. It normalises the
lowering group and preserves \(E_i\), so the graph was in that
chart already. The converse follows by triangularity.

If \(\mu|_{\mathfrak t_{\mathfrak l}}=0\), then \eqref{red:norm}
makes all lowering operators zero on \(E\). Hence \(E\) is
\(\mathcal A^0\)-invariant and every symmetric derived element
annihilates it by the root decomposition. Conjugation by \(K\)
gives the same on every translate, a contradiction to spanning
when there is a non-zero such element. Transport gives the assertion
for every \(E_i\).
\end{proof}

\subsection{A positive homology coefficient}

In the following tests one can always take \(\mathcal G=\mathcal A\).
We allow any closed normal \(\mathcal G\supset\mathcal A^0\) and a
specified map whose horizontal blocks lie almost everywhere in one
coset of \(\mathcal G\). Write \(K_{\mathcal G}=K\cap\mathcal G\).
By polar decomposition \(\mathcal G\) is transpose stable and
\(\mathcal G=\mathcal A^0(M_*\cap\mathcal G)\).

\begin{lem}[Highest ray]\label{red:ray}
\index{highest ray}
In a homogeneous homology representation with the metric above,
let \(w\) be a unit weight vector killed by the raising operators
and by \(\mathfrak m\). If
\[
   \langle w,\rho(k)w\rangle\ge0\qquad (k\in M_*\cap\mathcal G),
\]
then this coefficient is non-negative on \(\mathcal G\).
\end{lem}
\begin{proof}
The stabiliser of the positive ray contains the exponentials of
all non-negative root spaces and the zero space. By the same compact
orbit argument as for \eqref{red:chart},
\(\rho(\mathcal A^0)w\subset\mathbb R_{>0}\rho(K_0)w\).
We claim \(-w\notin\rho(K_{\mathcal G})w\).
Otherwise maximise the trace in Lemma~\ref{red:roots} under the
closed constraint \(\rho(k)w=-w\). The first variation there is
still permissible since \(w\) is an eigenvector for the actions
of \(D,D'\), so their commutator kills it. After obtaining
commutation, a root with opposite signs on \(D,D'\) would have
both its operator and its transpose killing \(w\), using the
highest-weight property for \(D\) and its conjugate by \(k\).
The skew variation in \eqref{red:second} would be allowed and
strictly positive. Hence a maximiser lies in \(M_*\cap\mathcal G\),
contrary to the assumption.

In the span of \(\rho(\mathcal A^0)w\) the highest eigenspace
for \(D\) is the line of \(w\). Indeed the local factorisation
in Lemma~\ref{red:orbit} and analyticity give spanning by that line
and strictly lowered words. A negative coefficient on the identity
component would therefore yield \(-w\) in the compact orbit by
applying \(\exp(tD)\) and normalising as \(t\to\infty\).
For \(k\in M_*\cap\mathcal G\), \(\rho(k)w\) is orthogonal to each
strictly lowered word by transposition. Its projection to the cyclic
span is \(\langle w,\rho(k)w\rangle w\). The orthogonal complement
is invariant by transpose stability. Factoring each element as
\(Ak\) with \(A\in\mathcal A^0\) proves the result.
\end{proof}

\begin{prop}[One detected factor]\label{red:test}
\index{homology!detected factor}
Under the preceding assumptions, either of the following suffices
for affinity of the specified map.
\begin{enumerate}
\item Some \(K_{\mathcal G}\)-fixed homology vector is moved by
the infinitesimal action of \(\mathfrak l\).
\item A linear combination of \eqref{red:ce} is non-negative on
\(\mathcal G\) and unbounded along \(\exp(tH)\), \(t\ge0\), for
some symmetric \(H\in\mathfrak l\).
\end{enumerate}
\end{prop}
\begin{proof}
Write the second test as \(P(A)=\ell(\rho(A)w)\) in a
finite direct sum of homology spaces. With \(\Pi_\lambda\)
the spectral projections of the symmetric \(d\rho(H)\),
for \(k,k'\in K_{\mathcal G}\) we have
\[
   P(k\exp(tH)k')=\sum_\lambda e^{\lambda t}
                      \ell(\rho(k)\Pi_\lambda\rho(k')w).
\]
The largest exponent whose coefficient is not identically
zero on this compact product is positive by unboundedness.
Divide by its exponential and let \(t\to\infty\). The leading
coefficient is non-negative everywhere, hence has positive
double Haar average by continuity. In particular
\(\int_{K_{\mathcal G}}\rho(k')w\,dk'\) has a non-zero component
at this positive eigenvalue. It is fixed by \(K_{\mathcal G}\)
and moved by \(d\rho(H)\).
Take one homogeneous summand to get the first hypothesis.

Project the fixed vector orthogonally away from the subspace killed
by \(\mathfrak l\). That subspace and its complement are invariant
under the full group by conjugation and transposition. Denote the
remaining non-zero vector by \(u\). Choose a generic symmetric
direction and normalise its highest component occurring in \(u\)
to a unit vector \(v\). Every raising vector \(R\) has
\(d\rho(R)u=d\rho(R^{\mathsf T})u\) by compact invariance.
Comparing the component above the highest occurring value proves
\(d\rho(R)v=0\). The skew neutral operators also kill \(v\).
Consequently \(\rho(\mathcal G)v\subset\mathbb R_{>0}
\rho(K_{\mathcal G})v\) by the ray stabiliser argument.
Set \(\ell=\langle u,\cdot\rangle/\langle u,v\rangle\).
It equals one on \(\rho(K_{\mathcal G})v\).
Let \(\mathcal O=\rho(K)v\) and \(L=\operatorname{span}\mathcal O\).
Each connected \(K_0\)-orbit here spans an
\(\mathcal A^0\)-invariant space by the ray argument and
normality of \(\mathcal A^0\). Thus \(L\) is invariant under
the full group. For \(A\in\mathcal G\) write \(T=\rho_L(A)\).
For \(w=\rho(k)v,\ k\in K\), use the test
\[
  p_w(A)=\ell(\rho(k^{-1}Ak)v)-\langle w,Tw\rangle
         =|Tw|-\langle w,Tw\rangle
         \ \ge\ \frac{|\pr_{w^\perp}Tw|^2}{2|Tw|} .
\]
Indeed \(k^{-1}Ak\in\mathcal G\), so the ray identity gives
the stated norm. Conjugation keeps a linear combination of
homology coefficients. The use of the full \(K\) here is
important.

On \(\operatorname{End}(L)\) set
\[
    \mathcal E=\bigcap_{w\in\mathcal O}
         \ker\big(T\mapsto\pr_{w^\perp}Tw\big).
\]
Choose finitely many \(w_j\) giving this same intersection.
On the compact bounds of \eqref{red:538}, \(T,T^{-1}\)
are uniformly bounded. Thus
\[
            \operatorname{dist}(T,\mathcal E)^2
                      \le C_M\sum_j p_{w_j}(A).
\]
Every \(T_0\in\mathcal E\) acts by a scalar on the span
of each connected \(K_0\)-orbit, since the eigenvalue
varies continuously in a finite set. Hence \(T_0\) commutes
with \(d\rho_L(\mathfrak a)\).

Inside \(\mathfrak l\) let
\[
      \mathfrak i=\ker(d\rho_L|_{\mathfrak l}),\qquad
      \mathfrak b=\mathfrak l\cap\mathfrak i^\perp
\]
for the trace form on \(V\). They are transpose-stable commuting
ideals, complementary and invariant under full conjugation.
The second is non-zero by the initial projection away from fixed
vectors, and perfect since \(\mathfrak l\) is.
For each element \(X\) of a fixed basis of \(\mathfrak b\)
use injectivity of \(d\rho_L\) there to obtain
\[
   |AXA^{-1}-X|\le C |[T,d\rho_L(X)]T^{-1}|
          \le C_M\operatorname{dist}(T,\mathcal E).
\]
Multiply by \(A\) and use the simultaneous linear commutator
map on \(\operatorname{End}(V)\). Its kernel \(B\) is the
centraliser of \(\mathfrak b\), containing \(I\). It follows that
\[
 \operatorname{dist}(A-I,B)^2
        =\operatorname{dist}(A,B)^2\le C'_M\sum_j p_{w_j}(A) .
\]
The common kernel of \(\mathfrak b\) in \(V\) is zero by
irreducibility under the full group. This remains true over
\(\mathbb C\). A rank-one matrix in \(B_\mathbb C\) would give
an invariant image line, killed by the perfect algebra
\(\mathfrak b\), a contradiction. Thus \eqref{red:538} holds
and Corollary~\ref{red:normalenergy} finishes the proof.
\end{proof}

\begin{cor}[Highest vector test]\label{prin:highest}
\index{highest vector test}
In a homogeneous homology representation with the metric above, let
\(w\ne0\) be a weight vector for \(\mathfrak t\), of weight \(\nu\),
killed by the raising operators and by \(\mathfrak m\). Suppose that
\(\nu\) is non-zero on \(\mathfrak t_{\mathfrak l}\), and that every
\(k\in M_*\cap\mathcal G\) preserving \(\nu\) fixes \(w\). Then the
specified map is affine.
\end{cor}
\begin{proof}
Normalise \(|w|=1\). An element \(k\in M_*\cap\mathcal G\) normalises
\(\mathfrak t\), so \(\rho(k)w\) is a weight vector, of weight
\(\nu\circ\operatorname{Ad}_{k^{-1}}\). If this weight differs from
\(\nu\), then \(\rho(k)w\) is orthogonal to \(w\), since
\(\mathfrak t\) acts by symmetric operators. Otherwise
\(\rho(k)w=w\). Lemma~\ref{red:ray} makes the coefficient
\(P(A)=\langle w,\rho(A)w\rangle\) non-negative on \(\mathcal G\).
Choose \(H\in\mathfrak t_{\mathfrak l}\) with \(\nu(H)>0\). Then
\(P(\exp tH)=e^{t\nu(H)}\) is unbounded for \(t\ge0\). The second
test of Proposition~\ref{red:test} applies.
\end{proof}

\subsection{Fixed homology and exposed horizontal spaces}

\begin{lem}[Euler test]\label{red:euler}
\index{Euler test}
Let a compact group \(C\) act by graded automorphisms of a positively
graded real Lie algebra \(\mathfrak r\). With probability Haar measure,
\[
 \int_C\det(I-\widehat k|_{\mathfrak r})\,dk
         =\sum_l(-1)^l\dim H_l(\mathfrak r)^C .
\]
If the integral differs from one, there is a non-zero homogeneous
fixed homology class of positive degree. In particular this holds
if each element has a non-zero fixed vector on \(\mathfrak r\).
The latter condition holds if the first layer has dimension at least
two and every independent pair there has non-zero bracket.
\end{lem}
\begin{proof}
The determinant is the alternating trace on exterior powers.
Boundaries and their preimages cancel, giving the alternating
trace on homology. Averaging projects onto the fixed part and degree
zero contributes one. For the last assertion use an invariant metric.
An orthogonal element with no fixed vector either has a rotation
block or acts by \(-I\). It therefore preserves a real plane of
determinant one and fixes the non-zero bracket of its basis.
\end{proof}

The space of horizontal vectors maximising a symmetric derivation
\(D_0\), of maximum value \(a\), generates a graded retract.
Indeed the exponential of \(t(D_0-a I)\) on \(V\), extended by
the grading, converges as \(t\to\infty\) to a homomorphism projecting
onto that subalgebra. In layer \(j\) exactly the words in maximising
letters span the eigenspace of eigenvalue \(ja\). In particular
the inclusion is injective on homology.

\begin{cor}[Top test]\label{red:top}
Suppose the weight \(\mu\) of the generic highest space \(E\) is
non-zero on \(\mathfrak t_{\mathfrak l}\). If the homology of the
subalgebra generated by \(E\) has a non-zero positive-degree class
fixed by \(\{k\in K_{\mathcal G}:kE=E\}\), the specified map is affine.
\end{cor}
\begin{proof}
Take a homogeneous such class of weight \(q>0\). Its image in the
full homology has weight \(q\mu\) for \(\mathfrak t\), is highest
and is killed by \(\mathfrak m\). Elements of \(M_*\cap\mathcal G\)
preserving this weight preserve \(E\) and the vector, and the others
send it to an orthogonal space. Lemma~\ref{red:ray} supplies a
non-negative coefficient growing along a symmetric derived direction.
Apply Proposition~\ref{red:test}.
\end{proof}

\begin{prop}[Exposed face]\label{red:face}
\index{face!exposed}
Let \(P\) be a face of the convex hull of horizontal weights.
Suppose the sum \(E(P)\) of the weight spaces on the face has
dimension at least two, every independent pair in it has non-zero
bracket, and some \(H\in\mathfrak t_{\mathfrak l}\) is strictly
positive on every weight on the face. Then global affinity holds.
\end{prop}
\begin{proof}
Use \(\mathcal G=\mathcal A\). Shrink to a minimal subface with
associated dimension at least two and expose it by \(D_0\in\mathfrak t\).
By Lemma~\ref{red:euler} and the retraction there is a non-zero
homogeneous class \(u\) in the full homology from this subalgebra
fixed by the compact stabiliser of the subspace. Its weight \(q\)
is even and at least two since horizontal negation belongs to the
stabiliser. Choose a generic \(D_1\) close to \(D_0\), separating
the homology weights, and take a unit highest occurring projection
\(w\) of \(u\), of weight \(\nu\). Then \(\nu/q\) lies in the
relative interior of the chosen face. Indeed the inclusion of the
face algebra induces a \(\mathfrak t\)-equivariant injection
on homology, since the retraction is a left inverse.
All its weights in Carnot degree \(q\) occur on chains in this
subalgebra, hence are sums of \(q\) letter weights on the face.
If their average lay on a proper subface, each letter would have
to lie there. By minimality such a subface contains at most one
horizontal line, whose algebra has no chains of weight \(q\ge2\).

A positive root for \(D_1\) is non-negative on \(D_0\). At strict
positivity its operator kills the whole maximising space. At zero
the skew difference with its transpose fixes \(u\) infinitesimally
by preservation of the maximising space. Comparing the component
above the highest occurring value shows the raising operator kills
\(w\). Also \(\mathfrak m\) kills \(w\). Every compact chamber
representative for \(D_1\) preserving \(\nu\) fixes the minimal
face containing \(\nu/q\), hence preserves the maximising space and
fixes \(u,w\). The other representatives send \(w\) to orthogonal
weights. Lemma~\ref{red:ray} and \(\nu(H)>0\) now give the second
test in Proposition~\ref{red:test}.
\end{proof}

\section{Permuted summands}\label{red:permuted}
\index{permuted summands}

Irreducibility for the full group still allows a decomposition into
summands which the group permutes. We show that a differential cannot
choose its permutation freely. This gives the spanning assertion used by
both proofs.

We work again with the normalised smallest counterexample of
Proposition~\ref{red:minimal}. In particular a finite family of
subspaces permuted by every block cannot have an almost everywhere
constant assignment of a non-zero proper member. Indeed any such
assignment fixes that member since \(I\) belongs to the essential
range.

\subsection{Recognising a coset assignment}

Suppose the first blocks permute distinct horizontal subspaces
\(E_i\) in a single finite orbit of the full group. On the target
let \(B(h)=A(F^{-1}h)\). If for some fixed \(j\) each indicator
of \(B(h)E_i=E_j\) is invariant under the flows of \(E_j\), then
the inverse assignment for \(j\) is constant. Indeed invariance
holds on almost every left coset of \(H_{E_j}\), by generation
and Fubini in local product charts. One may first use countably
many generator flows at rational times, then use continuity of
translations on local \(L^1\) on the subgroup.
On each such good leaf \(F^{-1}\) takes horizontal derivatives
in \(E_j\) into the same \(E_i\) almost everywhere. Horizontal
line integration and continuity on the leaf give
\[
             F^{-1}(hH_{E_j})\subset F^{-1}(h)H_{E_i}.
\]
This inclusion is equality by invariance of domain and properness,
since the generated groups have equal dimensions. For each
candidate \(i\) the inclusion is a closed condition on the basepoint,
and at every such point equality follows by the same argument.
The finitely many closed sets cover by density and are disjoint by
equality of cosets. Connectedness proves the assertion even for
overlapping candidate subspaces.

\begin{lem}\label{red:retract}
\index{graded retraction}
If the \(E_i\) form a permuted direct sum, have dimension at least
two and admit graded coordinate retractions, the assignment is
constant.
\end{lem}
\begin{proof}
Use a volume vector of the generated algebra for \(E_i\) as cycle
in Lemma~\ref{red:closed}. It is a cycle by unimodularity.
For the form take the pullback by the retraction onto \(H_{E_j}\)
of the contraction of its invariant volume by \(Y\in E_j\).
This is closed by unimodularity, has degree and weight one less
than the cycle and has positive degree. The contraction in the
lemma vanishes on the other generated groups and is a non-zero
scalar times \(Y\) on the assignment event. Thus a scalar function
with precisely that non-zero set up to null sets has zero derivative
in the \(Y\)-direction. Its non-zero indicator is invariant by
integration on the flow lines. The preceding argument applies
separately on each orbit.
\end{proof}

The symmetric centre has joint eigenspaces transitively permuted
by \(K\), by polar decomposition and irreducibility. The distinct
weights have equal norm, so each space is exposed by its weight's
trace dual and admits the orthogonal coordinate retraction. Thus
if there is more than one such space all must be lines, by
Lemma~\ref{red:retract}.

\subsection{Two generators with independent scalings}

Suppose \(V\) has basis \(x,y\), all horizontal automorphisms are
monomial, all independent positive scalings are allowed and the lines
are exchanged by some automorphism. The algebra is bigraded by the
two letter counts, since the free relations are invariant under
the positive diagonal group. Thus all sign choices and the pure
swap \(\tau\) are also allowed. Both \([x,[x,y]]\) and
\([y,[y,x]]\) are non-zero since \(S=0\). Let \(d_{ij}\) be the
dimension in bidegree \((i,j)\) and put
\[
 P(X,Y)=\prod_{i,j}(1-X^iY^j)^{d_{ij}},\qquad
       p_0=\sum i\,d_{ij}=\sum j\,d_{ij}.
\]
Each non-zero coefficient witnesses non-zero homology in that
bidegree by the alternating sum on chains and homology.

\begin{lem}\label{red:parity}
\index{parity}
There is a non-zero coefficient at \((k,k)\), \(0<k<p_0\),
and one at \((u,v)\), \(u>v\), with \(u,v\) even or with
\(k=3,\ (u,v)=(3,1)\).
\end{lem}
\begin{proof}
If \(d_{22}=0\), multiplication through bidegree \((2,2)\) gives
coefficient one there. Otherwise the diagonal generating polynomial
in \(z=XY\) is divisible by \((1-z)(1-z^2)\), since these factors
can be taken out before diagonal extraction. Its constant and
highest terms \(1,\pm z^{p_0}\) alone cannot give a double root
at one. This proves the first assertion.

If any unequal even-even bidegree \((a,b)\) occurs in the Lie
algebra, the even-even part of \(P\) is divisible by \(1-X^aY^b\).
It has constant term one and cannot be a polynomial in \(XY\)
by substituting \(X=t^b,Y=t^{-a}\). Use symmetry to order
the exponents. Put \(y_i=(\operatorname{ad}x)^iy\),
\(m=\max\{i:y_i\ne0\}\ge2\). All words with two \(y\)'s are
spanned by \([y_i,y_j]\) by Jacobi. In the product before the
factor \(1-X\), the coefficient at \((l,2)\) is
\(\#\{0\le i<j\le m:i+j=l\}-d_{l,2}\).
At \(l=2m\) it is zero, at \(2m-1\) it is \(1-d_{2m-1,2}\).
Thus either the coefficient at \((2m,2)\) in \(P\) is \(-1\)
or
\[
      0\ne[y_{m-1},y_m]=[x,[y_{m-2},y_m]] .
\]
For \(m\ge3\) this supplies the required unequal even-even Lie
bidegree. It remains to consider \(m=2,\ d_{32}=d_{23}=1\).

Here \((\ad x)^3 y=(\ad y)^3 x=0\) by the swap.
We record a direct Jacobi calculation. Write
\[
  Z_1=[x,y],\qquad D=\tfrac12\ad Z_1,\qquad
  X_i=D^i x,\quad Y_i=(-D)^i y,\quad Z_{i+1}=[X_i,y].
\]
For \(i,j\ge0\) on \(X,Y\), and positive indices on \(Z\), we have
\begin{align*}
 [X_i,X_j]&=[Y_i,Y_j]=[Z_i,Z_j]=0,\qquad
 [X_i,Y_j]=Z_{i+j+1},\\
 [Z_i,X_j]&=2X_{i+j},\qquad [Z_i,Y_j]=-2Y_{i+j}.
\end{align*}
Induct on total degree with \(X_i,Y_i\) of degree \(2i+1\)
and \(Z_i\) of degree \(2i\). At odd degree \(2n+1\), write
\(Z_i=[x,Y_{i-1}]\). Jacobi gives
\([Z_i,X_j]=[Z_n,x]\) for \(i+j=n\). Taking \(i=1\)
gives the stated value. Use the same calculation with
\(x,y\) exchanged for the other bracket, since the swap
sends \(Z_i\) to \(-Z_i\) by the earlier identities.

At degree \(2n+2\) put \(A_{ij}=[X_i,Y_j]\), \(i+j=n\).
The case \(n=0\) is immediate. For \(n\ge1\) application of
\(D\) to the preceding mixed identities gives
\(A_{ij}=A_{0n}+iDZ_n\), whereas
\[
       -2DZ_n=[Z_n,[x,y]]=2(A_{n0}-A_{0n})=2nDZ_n.
\]
Thus all \(A_{ij}=Z_{n+1}\) and the \(Z\) commutators vanish
by expanding one \(Z\) as a mixed bracket. Likewise
\(B_{ij}=[X_i,X_j]=(-1)^i B_{0n}\) by \(D\). Even \(n\)
gives zero by skew symmetry, and \(n=1\) by the cubic adjoint
relation. For odd \(n\ge3\), applying \(\ad Z_2\) to
\(B_{0,n-2}=0\) gives \(0=2B_{2,n-2}+2B_{0n}=4B_{0n}\).
The \(Y\) calculation is identical. This proves the identities
and the span assertion. At even length only the diagonal line
is possible, and at odd length only the two exchanged lines.
Generation prevents an intervening zero layer,
and the swap forces both lines to survive at odd lengths.
Since \(d_{32}=1\), the actual list with multiplicities one is
\[
 (i+1,i),(i,i+1)\quad(0\le i\le d),\qquad
       (j,j)\quad(1\le j\le r),\qquad d\ge2,\quad r=d\text{ or }d+1 .
\]
Write \(P\) in powers of \(X\) and \(z=XY\), and set
\(D(z)=\prod_{j=1}^r(1-z^j)\). Up to sign the coefficient of
\(X^{d+1}\) is \(z^{d(d+1)/2}D(z)\). For odd \(d\) one of the
first two terms has even exponent of \(z\). For even \(d\)
consider \(X^d\), omitting one positive-difference term or
including one opposite term. Both choices have the same sign,
and up to that sign the coefficient is
\[
 z^{d(d+1)/2}D(z)\sum_{j=0}^d(z^{-j}+z^{j+1})
       =z^{d(d-1)/2}(1-z^{2d+2})\prod_{j=2}^r(1-z^j).
\]
Use the initial exponent if even, or the term three higher if
\(r\ge3\) and the initial exponent is odd. At \(d=r=2\) direct
multiplication gives \(p_0=12\) and coefficients one at \((3,3)\)
and \((3,1)\).
\end{proof}

\begin{lem}\label{red:two}
In this two-generator case global affinity holds.
\end{lem}
\begin{proof}
Use the exponents just obtained. On \(A=D\) or \(\tau D\),
\(D=\operatorname{diag}(a,b)\), with positive full determinant,
the volume test is \(\Delta=|ab|^{p_0}\).
Take a unit homology vector in bidegree \((k,k)\), for a
bigrading-orthogonal metric invariant under the swap. Its diagonal
matrix coefficient is \(f=(ab)^k\) on \(D\) and
\(f=\eta(ab)^k\) on \(\tau D\), \(|\eta|\le1\).
The test \(P_0=1+(k/p_0)(\Delta-1)-f\) controls
\(s^2=\log^2|ab|\) on fixed compact bounds by strict concavity of
\(x^{k/p_0}\). For a unit vector of bidegree \((u,v)\) and its
swap, the two diagonal coefficients \(g_0,g_1\) and the transition
coefficient \(h\) have values
\[
\begin{array}{c|ccc}
 &g_0&g_1&h\\ \hline
 D&a^u b^v&a^v b^u&0\\
 \tau D&0&0&a^u b^v .
\end{array}
\]
Set
\[
 P_1=g_0+g_1-2-\tfrac{u+v}{p_0}(\Delta-1),\qquad
 P_2=2-\operatorname{tr}A+\tfrac1{p_0}(\Delta-1).
\]
On the diagonal with \(a^u b^v>0\), put \(s=\log|ab|\),
\(t=\log|a/b|\). Then \(g_0+g_1=2e^{(u+v)s/2}
\cosh((u-v)t/2)\), giving \(P_1\ge c t^2-C s^2\).
A negative sign requires all three exponents odd and then \(P_0\)
is bounded below away from zero. Thus \(P_1+C'P_0\) controls
\(s^2+t^2\) for large \(C'\) and is strictly positive in the
negative case. At the sign matrices \(P_2>0\) except at \(I\),
where value and first variation vanish. By Taylor expansion and
compactness adding a small positive multiple of \(P_2\) gives
control of \(\|A-I\|^2\) on the admissible diagonal.
On the swapped component \(h\) has a positive lower bound if
\(u,v\) are even. Add a large multiple of it. In the odd case
\(\eta h>0\) at every swapped zero of \(P_0\), since then
\(|ab|=1\) and \(\eta\operatorname{sgn}(ab)=1\).
Add a large positive multiple of \(\eta h\) using this bound
on a neighbourhood of that compact zero set, then increase the
coefficient of \(P_0\) to handle its complement. If there are no
zeros just increase that coefficient. This gives
\eqref{red:538} with \(B=0\) on the full required range.
\end{proof}

\subsection{Excluding a compact derived action}

\begin{prop}\label{red:compact}
\index{compact subgroup}
The minimal example has \(\mathfrak l\cap\operatorname{Sym}(V)\ne0\).
\end{prop}
\begin{proof}
Otherwise every symmetric element of \(\mathfrak a\) is central.
If there is just one joint eigenspace, polar decomposition gives
\(A=sk\), \(s>0,\ k\in K\). For positive determinant on the full
algebra \(\Delta=\det\widehat A=s^Q\). With \(n=\dim V\), the test
\[
 \Delta-1-\tfrac Qn(\operatorname{tr}A-n)
     =s^Q-1-Q(s-1)+\tfrac{Qs}{2n}\|k-I\|_F^2
\]
gives \eqref{red:538} with \(B=0\) by strict convexity and
compactness. In the remaining case the joint spaces are lines by
Lemma~\ref{red:retract}. Write their distinct equal-length weights
as \(\lambda_i\) with unit generators \(x_i\). All blocks are
monomial by polar decomposition.

Among pairs with \([x_i,x_j]\ne0\) choose a sum
\(\beta=\lambda_i+\lambda_j\) of maximal norm. Then
\[
           D_0=\beta^\sharp-\tfrac12\|\beta\|^2 I
\]
has nonpositive values on layer two, zero exactly at weight
\(\beta\), by Cauchy--Schwarz. The endpoints of all non-zero pairs
with this sum are neutral horizontally by equal lengths.
Those pairs are disjoint since one weight determines the other,
and no other pair of neutral lines has non-zero bracket. Distinct
pairs therefore generate commuting subalgebras. Let \(B_a\) be
the bracket of pair \(a\).

If every \(B_a\) is in the span of the others, take \(E\) the
span of all endpoints. Even the two endpoints of \(a\) commute
with \(B_a\) by the dependence, so \(T(E,E,E)=0\).
Take \(\mathfrak p\) to consist of all positive spaces, the horizontal
\(E\) and all neutral spaces of degree at least two.
Take \(\mathfrak q\) to consist of the negative spaces and unused
neutral horizontal lines.

Otherwise choose \(B_a\) independent of the others and take \(E\)
its two endpoint lines. Refine the ordering by a second symmetric
central \(D_1\) zero on these lines and non-zero on every other
horizontal line. Indeed no other weight belongs to the span of
the two, since evaluation on \(I\) would make this an affine
dependence of three distinct points of the sphere. The second-layer
neutral space is unchanged in the lexicographic order since
\(\beta(D_1)=0\). Take all positive and neutral spaces for
\(\mathfrak p\), with the sole exception of retaining just
\(\mathbb R B_a\) at degree two. Take the negative spaces and the
span of the other \(B_b\) for \(\mathfrak q\).

In either case \(\mathfrak p\) and \(\mathfrak q+\mathbb R x_l\)
for each selected endpoint \(x_l\) are subalgebras. For the latter
in the second case the unused brackets commute with each other
and with the chosen endpoints, which also handles higher neutral
layers. Use a volume vector \(C\) of \(\mathfrak p\), a cycle by
unimodularity, and the form \(\omega_l\) dual to the volume of
its other slots on omitting \(x_l\), extended by zero on
\(\mathfrak q+\mathbb R x_l\). Normalise \(b(C,\omega_l)=x_l\).
This form is closed. With two complementary inputs use the
subalgebra property, with one use the zero trace of the projected
adjoint since it strictly raises Carnot degree, and with none use
dimension. Its degree and weight are one less than those of \(C\).

We claim for every block \(A\)
\[
 b((\Lambda^{\dim\mathfrak p}\widehat A)C,\omega_l)\ne0
 \quad\Longleftrightarrow\quad
       \widehat A\mathfrak p=\mathfrak p,\quad AE=E .
\]
Indeed every vertical slot must be matched, since the free slot
is horizontal. In the first case this forces preservation of
the second weight \(\beta\) and hence its whole family of pairs.
In the second case only the chosen pair has bracket with a non-zero
component on \(B_a\) in the given splitting. Thus \(E\) is preserved
in either case. The higher selected spaces are sums of whole central
weight spaces, which must match exactly by dimensions. Every
selected horizontal line except possibly \(x_l\) is required by
the form, and \(x_l\) is included by preservation of \(E\).
Conversely stabilisation gives the determinant multiplier times
\(x_l\).

The orbit of \((\mathfrak p,E)\) is finite by the permutations of
horizontal lines, bracket lines and weight spaces. For each source
pair in this orbit use its transported cycle against the fixed
\(\omega_l\). Lemma~\ref{red:closed} makes the non-zero indicator
invariant along \(x_l\). Union over the finitely many first
components of a source pair with fixed second component \(E'\)
gives the indicator of \(B(h)E'=E\). This works for every selected
endpoint. The coset argument at the start of this section fixes the
assignment for \(E\). Only \(H_E\) is used there, even if
\(\mathfrak p\) is not horizontally generated. Thus \(E=V\).
The first case is impossible by \(T\ne0\), and the second leaves
dimension two with independent weights, since distinct weights
both take value one on \(I\). The symmetric centre thus supplies
independent scalings. Lemma~\ref{red:two} gives the contradiction.
\end{proof}

\subsection{Internal relations and commuting planes}

For any direct sum \(V=\bigoplus_i S_i\) permuted by the
first blocks let \(\sigma_g\) be the permutation.
We will use the following elementary observation. If the assignment
of a non-zero subspace among these summands, or among sums of disjoint
classes of summands, is invariant under a non-zero horizontal flow
inside it, the assignment is constant. Indeed on almost every line
of this flow, \(F\) takes its values in a left coset of the subgroup
generated by a single target subspace. This containment of the
whole line is closed in the basepoint. Different choices are
disjoint since a curve lying in both cosets has zero horizontal
velocity almost everywhere and would be constant. A finite disjoint
closed cover of the connected group has only one non-empty member.
The derivative along the chosen direction then fixes the assignment
almost everywhere.

\begin{lem}[A relation and a scalar coefficient]\label{red:relation}
Let \(C=\sum X_j\wedge Y_j\in\Lambda^2 V_\C\) satisfy
\(\sum [X_j,Y_j]=0\). Suppose on the support of \(C\)
(the span of its contractions) one has
\(L A(g)=a(g)A(g)\) almost everywhere for a fixed complex
endomorphism \(L\) of \(V_\C\) and a bounded measurable scalar
\(a\). Then \(D_{\iota_\ell C}a=0\) weakly for every \(\ell\in V_\C^*\).
In particular, if some summand \(S_i\) admits a non-zero such
real relation in \(\Lambda^2 S_i\), its assignment is constant.
\end{lem}
\begin{proof}
Use a decomposition of \(C\) with all \(X_j,Y_j\) in its support.
For a horizontal one-form \(\alpha\) set
\[
 \partial_C\alpha=\sum_j(D_{X_j}\alpha(Y_j)-D_{Y_j}\alpha(X_j)).
\]
Then \(\partial_C d_H=0\) on functions. For locally Lipschitz
functions \(\partial_C(f\,d_H h)=(d_H f\wedge d_H h)(C)\)
distributionally by simultaneous smoothing by small left translations
and local \(L^2\) convergence of horizontal derivatives. Write
\(u=pF\). On the support of \(C\),
\(a\,d_Hu=d_H(Lu)\). For smooth \(b\) on the
target, let \(f_l\) be its horizontal derivatives composed with
\(F\). Then
\[
 \partial_C(a\,d_H(b\circ F))
     =\sum_l\partial_C(f_l\,d_H(Lu)_l)
     =a\sum_l(d_H f_l\wedge d_H u_l)(C)=0.
\]
The last sum before multiplication is the locally bounded density
representing \(\partial_C d_H(b\circ F)\).
Approximate \(\ell pF^{-1}\) on the target by smooth functions
using small left translations. Local uniform convergence with
locally bounded horizontal derivatives gives weak star convergence
of the pulled back horizontal derivatives to \(\ell\), by distributional
convergence and the uniform bound. Thus
\(D_{\iota_\ell C}a=0\), as claimed. For the last assertion take
\(L\) the projection to \(S_k\) and \(a=1_{\{\sigma_g(i)=k\}}\).
Some contraction is non-zero. Apply the preceding observation to
all target indices.
\end{proof}

\begin{lem}[Forms on commuting leaves]\label{mult:leaf}
\index{commuting plane}
Let $1\le d<n$.
\begin{enumerate}
\item If $h:\mathbb R^n\to L$ is Lipschitz into a Euclidean
space, of differential rank at most $d$ almost everywhere,
then for every bounded Borel function $\Phi$ on the Grassmannian
of $d$-planes and constant $d$-form $\omega$ on $L$,
\[
                 d\big(\Phi(\operatorname{im}dh)h^*\omega\big)=0
\]
weakly, with the weighted form zero at smaller rank.
\item Let $f:\mathbb R^n\to N$ be a bilipschitz embedding,
$u$ its horizontal projection. If $a$ is bounded measurable
and $d(a u^*\omega)=0$ for every constant $d$-form on $V$,
then $a$ is almost everywhere constant.
\end{enumerate}
\end{lem}
\begin{proof}
For the first part take boxes $Q$ in affine coordinate
$(d+1)$-planes. For almost every plane and box,
$\int_{\partial Q}h^*(b\omega)=0$ for smooth functions $b$,
by Stokes and the rank bound on the pullback of $db\wedge\omega$.
For this approximation, smooth $h$ in the whole space.
The derivatives converge in every finite local $L^p$ and
the side integrals converge in local $L^1$ of the box
parameters by Fubini. A subsequence for a countable dense
test family suffices, then use uniform approximation.

On all these sides together the image tangent $d$-plane
at full tangential rank is almost everywhere a Borel function
of the image point. Indeed split the full-rank set up to
null sets into countably many compact pieces on which the
map is bilipschitz and the tangential derivative continuous.
For the lower bound use at each differentiability point
the estimate $|h(y)-h(x)|\ge b_0|y-x|$ on the side for
$|y-x|<r_0$, take positive rational constants, subdivide,
and apply Lusin's theorem. For two pieces consider a density
point of the preimage in the first of the intersection of
their images. Secants through this intersection obtained
by approaching along each basis direction in the first
piece span its image tangent in the limit. They also lie
asymptotically in the other image tangent by the inverse
Lipschitz bound. Hence the planes agree, up to a null set
on each piece. Select the first image piece containing a
given point. The signed image measure on the oriented boundary
with weight $h^*\omega$ is zero by the smooth tests above.
We can therefore integrate against the Borel function of
the plane. The tangential image is the full image of $dh$
at rank $d$ on the side, for almost every choice of sides.
This gives the zero boundary integral of the weighted form.
Mollifying by translations of the boxes gives the same
identity for smooth approximants, first for almost all
boxes, then for all by continuity. Shrinking boxes gives
closedness, which passes to the limit.

For the second part take smooth target functions $b_i$.
By horizontality on almost every coordinate line,
\[
 \eta=d(b_1\circ f)\wedge\cdots\wedge d(b_d\circ f)
                 =\sum_I c_I u^*(dv_I)
\]
where $c_I$ are minors of horizontal derivatives composed
with $f$ and hence locally Lipschitz. Multiplying the stated
closed forms gives $d(a\eta)=a\sum_I dc_I\wedge u^*(dv_I)=0$.
Here the sum represents $d\eta=0$ by ordinary mollification
and the product rule follows by approximating the $c_I$.
Extend each source coordinate from the image by the inverse
and a real Lipschitz extension, then smooth by averaging left
translations. The pullbacks converge locally uniformly with
bounded derivatives. Their differential products converge
weak star by induction using
$d(b'_1\,db'_2\wedge\cdots\wedge db'_d)$ in the source.
Thus $d(a\,dt_I)=0$ for all source coordinate $d$-forms,
testing every derivative since $d<n$.
\end{proof}

\begin{lem}\label{red:graph}
Suppose the \(S_i\) are irreducible under \(\mathcal A^0\) and
permuted by \(\mathcal A\). Let a simple graph on the indices be
preserved by these permutations. For each ordered adjacent pair
\(i,j\) suppose two independent \(x_1,x_2\in S_i\) commute with
the same \(0\ne y\in S_j\). Then the assignment of the classes
of equal open neighbourhoods is constant.
\end{lem}
\begin{proof}
For \(x=x_1,x_2,x_1+x_2\) restrict the projection of \(pF\) to
\(S_k\), denoted by \(\pi_k pF\), to the commuting planes \(x,y\).
On almost every such leaf the derivative has rank at most one
a.e., since distinct summands have distinct images. For
\(T_\Phi(v)=\Phi(\mathbb R v)v\) with \(T_\Phi(0)=0\),
Part 1 of Lemma~\ref{mult:leaf} with \((n,d)=(2,1)\) and Fubini yield
\[
                D_y T_\Phi(\pi_k A x)=D_x T_\Phi(\pi_k A y).
\]
Indeed write \(\ell(t)\) for the exponential parametrisation of
the commuting plane, and let \(\chi\) be a compactly supported
smooth test. Test on the leaf through \(g\) with
\(\beta(t)\chi(g\ell(t))\), where \(\beta\) is a smooth bump
of integral one. Integrate in \(g\). Right invariance separates
the integrals, and the term differentiating \(\beta\) vanishes.

Subtract the first two equations from the third. The right side
vanishes, so the failure of additivity of \(T_\Phi\) on the two
projected vectors is invariant along \(y\). It vanishes off
\(\{\sigma_g(i)=k\}\), while on that event the three image lines
are distinct. A countable family of weights detects the event.
Indeed take the indicators of \(\lvert\xi v\rvert<\lvert\eta v\rvert\)
on lines \(\mathbb R v\), for a dense sequence of covector pairs.
On two independent vectors prescribe values \(0,2\) for \(\xi\)
and \(1,0\) for \(\eta\). The first vector lies in the cone and
both the second vector and the sum lie strictly outside. This
persists for a nearby pair in the sequence. Hence the event is
the union of the non-zero sets of these defects.
Transport the source triple by \(\mathcal A^0\). The translates
of \(y\) span \(S_j\), giving invariance of the assignment of \(i\)
along all of \(S_j\).

For each \(i\) the image of its open neighbourhood is thus invariant
along \(S_i\) by applying this assertion to every neighbour.
It is the neighbourhood of \(\sigma_g(i)\), so determines the image
class. The line observation preceding Lemma~\ref{red:relation}
applied to the class sums gives the claim.
\end{proof}

\subsection{The top space generates under the identity component}

\begin{prop}\label{red:span}
\index{highest space}\index{irreducibility}
In the minimal example, with \(E\) as in Lemma~\ref{red:orbit},
\(\operatorname{span}_{A\in\mathcal A^0} AE=V\).
\end{prop}
\begin{proof}
Suppose there are several \(S_i\) in that lemma. By
Lemma~\ref{red:relation} and minimality, each
\(\Lambda^2 S_i\to W\) is injective. For \(\dim E\ge2\) the
highest space satisfies the last condition of Lemma~\ref{red:euler}.
Its weight is non-zero on \(\mathfrak t_{\mathfrak l}\) by
Proposition~\ref{red:compact} and Lemma~\ref{red:orbit}, so
Corollary~\ref{red:top} gives affinity.

Suppose then \(\dim E=1\). Each \(S_i\) is irreducible under
\(\mathcal A^0\), since a commuting orthogonal projection must
preserve its generating weight line \(E_i\), and transpose stability
allows orthogonal invariant complements. Each \(S_i\) has dimension
at least two since the derived algebra acts trivially on a line
and the generating weight is non-zero on \(\mathfrak t_{\mathfrak l}\).
The symmetric centre acts by a scalar on each \(S_i\), as it does
on \(E_i\). Hence its joint spaces have dimension at least two,
and there is only one by Lemma~\ref{red:retract}.

Write \(\nu_i\) for the weights of the lines \(E_i\) restricted
to \(\mathfrak t_{\mathfrak l}\). They are distinct since the
central parts coincide, of equal positive length, and transitively
permuted by \(M_*\). Each \(E_i\) is the unique highest line in
its summand throughout the open chamber in
\(\mathfrak t_{\mathfrak l}\), by the strictly lowered spanning
description in Lemma~\ref{red:orbit}. The highest value is positive
there by trace zero of the derived action on each summand, and
non-negative on the closure. Each \(\nu_i\) is the unique winner
on some open subset by transitivity. For a positive root \(\alpha\)
call it active at \(i\) if
\(\langle\nu_i,\alpha\rangle>0\). By \eqref{red:norm} all pairings
are non-negative and activity is equivalent to each non-zero lowering
operator for that root acting non-trivially on \(E_i\). The numbers
of active roots are equal.

Suppose all active sets coincide. Choose a chamber facet whose
normal is an active positive root \(\alpha\). Such a facet exists
since the facet normals span the root span. Indeed the facet
inequalities define the closed chamber and their common kernel
is its lineality space, annihilated by every root. This space is
zero in \(\mathfrak t_{\mathfrak l}\) by centrality.
On the facet no two \(\nu_i\) have identical restrictions.
Otherwise their difference is a non-zero multiple of \(\alpha\)
orthogonal to their sum, impossible since both pair positively
with \(\alpha\). Thus at a generic relative interior point \(H\)
of this facet there is a unique winning summand. Its highest value
is positive since the other maxima are non-negative. The maximising
space contains a generating vector and a non-zero lowering by
\(\alpha\), independent by their different weights. It lies wholly
in one summand so has no independent commuting pair. The face exposed
by \(H\) now contradicts Proposition~\ref{red:face}.

If active sets differ, join two strict winning regions with
different active sets by a piecewise linear path inside the chamber
transverse to pair ties and avoiding triple ties. Three distinct
equal-length weights cannot be collinear, so each triple tie has
codimension two. At some crossing only two summands win, with
different active sets. Join all pairs with such a two-way maximal
tie somewhere in the open chamber and different active sets.
This gives a non-empty simple graph invariant under \(M_*\), hence
under the full permutation action. On each edge the exposed space
is exactly the two generating lines. Their bracket must vanish
by Proposition~\ref{red:face}. Lower one generating vector by a
root active only there. The result is independent of it and still
commutes with the other generating vector by the derivation equation.
Equal cardinalities give the reverse construction. Lemma~\ref{red:graph}
fixes the assignment of the sums for equal open neighbourhoods.
Adjacent vertices have different neighbourhoods, giving a proper
non-zero invariant sum after normalisation. This contradicts
Proposition~\ref{red:minimal}.
\end{proof}
\section{An adapted metric}\label{mult:metricsection}

The preceding orbit arguments require a metric for which taking transposes
preserves the automorphism group. Here we construct it by minimising a
norm attached to the defining relations. Only irreducibility of the full
group is needed.

\begin{lem}\label{mult:metric}
\index{adapted metric}\index{transpose stability}
If the full graded horizontal group $\mathcal A$ acts irreducibly
on $V$, some Euclidean metric on $V$ makes it transpose stable.
In that metric $(A^{\mathsf T}A)^t\in\mathcal A^0$ for all
$A\in\mathcal A$ and $t\in\mathbb R$.
\end{lem}

\begin{proof}
In each degree take a volume element of the kernel of the free
Lie layer projection defining the given algebra, using $1$ in
dimension zero. Form their tensor product $p$, with the free
layers realised in tensor powers by the free Lie embedding.
The Plücker lines determine the subspaces, so the line stabiliser
of $p$ is exactly $\mathcal A$. The ambient tensor representation
$\rho$ respects transposes in the induced metrics.

On positive definite forms $P$ of determinant one set
\[
 f(P)=\log\|\rho(P^{1/2})p\|,\qquad
 d(P,Q)=\|\log(P^{-1/2}QP^{-1/2})\|_{\rm Frob}.
\]
Along $P_t=P^{1/2}e^{tX}P^{1/2}$ with $X$ symmetric
traceless the function $f$ is convex. Indeed,
$e^{tX/2}P^{1/2}$ agrees with $P_t^{1/2}$ up to an orthogonal
left factor, so the squared norm inside the logarithm is a
positive sum of exponentials. Also $|f(P)-f(I)|\le C d(I,P)$
by the fixed tensor degree.

The length element $\|P^{-1/2}\dot P P^{-1/2}\|_{\rm Frob}$
is congruence invariant by cyclicity of trace. In logarithmic
coordinates $P=e^Y$ in a diagonal basis for $Y$, the
differential from $\dot Y$ to this normalised derivative
multiplies entry $ij$ by
$\sinh((y_i-y_j)/2)/((y_i-y_j)/2)$, with value one at zero.
This follows by differentiating the exponential series.
Thus length dominates Euclidean length in log coordinates,
and between $I$ and $Q$ equality holds for $e^{t\log Q}$.
By congruence $d$ is the induced distance. In particular
\[
 d(I,P_1)^2\ge\|X+\log P\|_{\rm Frob}^2
       = d(I,P)^2+2\langle \log P,X\rangle_{\rm Frob}+\|X\|_{\rm Frob}^2
\]
by sending $P$ to $I$, which sends the original $I$ to
$P^{-1}$. The middle term is exactly the derivative of
$d(I,P_t)^2$ at zero by differentiating the trace of the
squared logarithm.

For $\epsilon>0$ minimise $f_\epsilon=f+\epsilon d(I,-)^2$.
A minimum $P$ exists by coercivity in log coordinates.
Using convexity of $f$ and the derivative at this minimum
gives for all $Q$
\[
           \epsilon d(P,Q)^2\le f_\epsilon(Q)-f_\epsilon(P).
\]
Normalise each $A\in\mathcal A$ by a positive scalar to have
absolute determinant one. Congruence by $A$ changes $f$ by
a constant $c_A$ since $\rho(A)p$ is proportional to $p$.
Write $R=d(I,P)$ and $D_A=d(I,A^{\mathsf T}A)$. Comparison
with $Q=A^{\mathsf T}PA$ gives
\[
    \epsilon d(P,Q)^2\le c_A+\epsilon(2R D_A+D_A^2).
\]
If some $c_A\ne0$, invert that fixed matrix if needed to
obtain $c_A<0$. The inequality then forces $R\ge c/\epsilon$
for small $\epsilon$ and some $c>0$. It follows, both in this
case and when all constants vanish, that along any subsequence
with $\epsilon\downarrow0$ and $R\to\infty$ every fixed
$A$ has $d(P,A^{\mathsf T}PA)=o(R)$.

Pass on such a subsequence to convergent orthogonal eigenbases
and convergent ordered eigenvalues of $\log P/R$. Their
limits are not all equal by trace zero and norm one. The
subspace of the lowest limiting block is $\mathcal A$-invariant.
Indeed $A^{\mathsf T}PA\le e^{o(R)}P$ in quadratic forms,
so each entry of $A$ from this block to a strictly higher
block in the moving eigenbases is exponentially small. The
limiting frame is chosen independently of $A$. This contradicts
irreducibility. Thus a bounded subsequence exists and its
limit minimises $f$. Consequently all $c_A=0$.

Use the minimising form as the new initial metric. The
geodesic from $I$ to $A^{\mathsf T}A$ has constant $f$,
because both ends are minima. The positive sum of exponentials
above must have only exponent zero. Thus every real power
of $A^{\mathsf T}A$ preserves $p$ and belongs to $\mathcal A$.
This proves transposition stability and the required polar
factorisation, also after restoring the scalar.
\end{proof}
\section{Restricted roots and exposed subspaces}\label{mult:faces}

The orbits of commuting spaces give families of Euclidean
leaves. We will project their tangent planes to the top space
and one lower weight space, and more generally to a face and
its first adjacent weights. If the projection retains enough
information, weak differential identities distinguish the
planes and force affinity. The remaining cases will be
determined by the failure of these projections.

Use the Frobenius metric, also to identify the symmetric torus
with its dual. Denote the root spaces by $\mathfrak a_\alpha$.
Each root operator on the horizontal layer induces a derivation
of the graded Lie algebra. The
free-layer quotient metrics in higher degrees respect transposes,
since both an operator and its transpose preserve the relations.

\begin{lem}\label{mult:root}
\index{root!restricted}
\notation{Xu}{X_u}{lowering operator}
\notation{H}{H}{coroot}
For any positive restricted root $\alpha$, write
$H=2\alpha^\sharp/|\alpha|^2$ and identify its negative
root space with a Euclidean parameter space $U$ by
$u\mapsto X_u$, $\|X_u\|_{\rm Frob}^2=2|u|^2/|\alpha|^2$.
Then
\begin{align}
 [X_u^{\mathsf T},X_u]&=|u|^2 H,\qquad [H,X_u]=-2X_u,
 \label{mult:sl2}\\
 X_u^{\mathsf T}X_u^j a&=j(q-j+1)X_u^{j-1}a
 \quad\text{if } |u|=1,\quad X_u^{\mathsf T}a=0,\quad Ha=qa .
 \label{mult:string}
\end{align}
For $a\ne0$ in the second line $q$ is a non-negative integer
and $X_u^q/q!$ is isometric on the space of these highest
vectors. The orthogonal element
$W_u=\exp(\pi(X_u-X_u^{\mathsf T})/2)$ for $|u|=1$
realises the root reflection. Write
\[
 K_{uv}=[X_u^{\mathsf T},X_v]-\langle u,v\rangle H
                    \in\mathfrak m .
\]
When $2\alpha$ is absent,
\begin{equation}\label{mult:reduced}
 [K_{uv},X_w]=2\langle v,w\rangle X_u-2\langle u,w\rangle X_v .
\end{equation}
The negative simple spaces generate the whole negative
algebra. Here simple means positive and not a sum of two
positive roots.
\end{lem}

\begin{proof}
Pair the symmetric neutral bracket with the torus to get
\eqref{mult:sl2}, also as in Lemma~\ref{red:roots}. Polarisation
gives the assertion on $K_{uv}$. Commuting through powers gives
\eqref{mult:string} and the first vanishing power gives
integrality. Each string is the symmetric $q$-th power
of the usual two-dimensional string by these formulas.
Taking invariant orthogonal complements gives a decomposition
into strings. This applies in the commutator representation
as well. The double commutator of $X_u-X_u^{\mathsf T}$ with
$H$ is $-4H$ for unit $u$, while the wall is fixed, giving
the reflection. For a reduced direction $[X_v,X_w]=0$, so
$[[X_u^{\mathsf T},X_v],X_w]$ is symmetric in $v,w$.
Formula \eqref{mult:reduced} has this property after adding
the scalar $H$ term. The difference is skew in $u,v$ and
symmetric in $v,w$, hence zero by the two decompositions
of the transposition of the outer variables.

For operators $X,Y$ of unit Frobenius norm at negative
roots $-\alpha,-\gamma$, the adjoint rule for commutators gives
\begin{equation}\label{mult:norm}
 \|[X,Y]\|^2-\|[X^{\mathsf T},Y]\|^2=-(\alpha,\gamma).
\end{equation}
Distinct simple roots have no difference root, so have
nonpositive inner products. They are independent since
two positive combinations on disjoint supports cannot agree
by this sign and positivity in the chamber. They generate
all positive roots by non-negative integral sums by descent
in their values on a generic chamber point. Hence they
are the inward wall normals. If a negative space is not
generated, take one at minimum sum of coefficients and
choose $Y$ orthogonal to the generated part. For each
simple $X$ the bracket $[X^{\mathsf T},Y]$ vanishes by
pairing against the already generated lower-height space,
if present. This contradicts \eqref{mult:norm} for a simple
$\alpha$ pairing positively with $\gamma$.

The strings in the commutator representation give integral
Cartan numbers. In particular for proportional positive roots
$\alpha,b\alpha$, $b>1$, both $2b$ and $2/b$ are integers,
so $b=2$.
\end{proof}

Denote the simple roots by $\Delta$. Call $\alpha$ active if
$q_\alpha=\mu(H_\alpha)>0$. Set
$M_\alpha=\{k\in M_*:k\alpha=\alpha\}$.
All $q_\alpha$ are non-negative by
\eqref{mult:string}. For $J\subset\Delta$ the top space on
the relative interior of the corresponding face is
\index{face!exposed}\index{root!active}
\notation{RJ}{R_J}{face space}
\notation{Delta}{\Delta}{simple restricted roots}
\begin{equation}\label{mult:face}
 R_J=\bigoplus_{\xi\in\mathbb N J} V_{\mu-\xi}.
\end{equation}
It is generated from $E$ by the simple lowerings in $J$,
by ordering products with the lowerings on the left and
using Proposition~\ref{red:span}. Indeed the neutral algebra
preserves $E$ and all raisings kill it. Thus the lowering words
span the whole connected orbit linearly, and a word of loss in
$\mathbb N J$ can only use lowerings from $J$. Write $R_\alpha$ for $J=\{\alpha\}$.
On $R_\alpha$ the bottom space is $W_u E$, with the
same dimension as $E$. Each connected component of the
simple root graph (edges for negative inner product) has
an active node. Otherwise its simple lowerings would kill
$E$ and commute with the other lowerings by \eqref{mult:norm},
hence vanish on $V$. In particular some node is active.
The algebra generated by a top space has a graded retraction.
Subtract the maximal horizontal eigenvalue times the degree
derivation from an exposing derivation, exponentiate and
let time go to $+\infty$.

The orbit of $R_J$ under $\mathcal A^0$ is already its
$K_0$-orbit. Its stabiliser contains the non-negative root
part including the neutral algebra. Together with the compact
Lie algebra this spans all infinitesimal directions. The compact
orbit is therefore open and closed in the connected orbit.
The same reasoning applies to $E$. A neighbourhood in the orbit
is obtained by exponentiating the negative spaces outside
$\mathbb N J$ on $R_J$, by the local product theorem. A rank
bound there extends to the whole orbit by analyticity of minors.
Also a linear condition on a graph map over $R_J$ extends
wherever projection onto $R_J$ is invertible, by multiplying
with the determinant first.

\subsection{The chart outside a face}\label{common:chart}
\index{face!transverse chart}

Both arguments use the following coordinates on an orbit of planes.
In the first we need only the highest space itself. In the second
we shall also project to larger faces.

Use $R=R_J$ from \eqref{mult:face}, allowing
$J=\varnothing$ and $R=E$. Take $R\ne V$.
Write $H$ for the Carnot subgroup it generates
and $\pi:N\to H$ for the graded retraction.
Call a loss outside $J$ the part of a simple-root
combination at nodes outside $J$. For each non-zero
outside loss $\tau$ put
\[
 \mathfrak v_\tau=\bigoplus_{\xi\in\mathbb N J}
                       \mathfrak a_{-\tau-\xi},\qquad
 L_\tau=\bigoplus_{\xi\in\mathbb N J} V_{\mu-\tau-\xi},
 \qquad \mathcal X_\tau=\mathfrak v_\tau|_R .
\]
Use the analogous decomposition of the $j$th Lie
layer with losses from $j\mu$. The subgroup has
outside loss zero. Its complementary spaces have
positive outside loss, adding under brackets.

In each $\mathfrak v_\tau$ take the orthogonal complement
$\mathfrak p_\tau$ of the kernel of restriction to $R$.
Every plane in $\mathcal A^0 R$ projecting invertibly
onto $R$ has the form $UR$ with
\[
          U=\exp\Big(\sum_\tau Y_\tau\Big),\qquad
          Y_\tau\in\mathfrak p_\tau .
\]
Indeed the omitted parts of the $\mathfrak v_\tau$ kill
$R$, so these complements together with the stabiliser
algebra span $\mathfrak a$.
The local product theorem gives the assertion near $R$.
The exposing flow contracts every such graph to $R$ and
acts by conjugation as a scalar on each $\mathfrak v_\tau$.
Conjugating back gives the assertion everywhere.

Write $|\tau|$ for the sum of the coefficients of $\tau$.
Since $Y_\tau$ raises the outside height by $|\tau|>0$,
we have $\pi U=\pi$. Write $v_\tau=Y_\tau|_R$.
The component in $L_\tau$ of the graph map over $R$ is
\begin{equation}\label{short:tri}
      v_\tau+P_\tau\big((v_\sigma)_{|\sigma|<|\tau|}\big),
                     \qquad P_\tau(0)=0 .
\end{equation}
This follows by expanding the exponential. The
polynomials are fixed, and the parameters are
uniquely recovered by the same order.

\subsection{The first increase in root multiplicity}

Both proofs eventually give us a highest line and a commuting
wall. To go further we shall use the following two facts about
the root diagram. A root space of dimension greater than one
and a root whose double is also a root play different roles.

For neighbouring simple roots $\delta,\beta$, write
\[
 h=-2(\delta,\beta)/|\beta|^2,\qquad
 h'=-2(\delta,\beta)/|\delta|^2 .
\]
They are positive integers with $hh'<4$ by
Lemma~\ref{mult:root} and strict Cauchy--Schwarz.

\begin{lem}\label{common:edge}
If the multiplicities of $\delta,\beta$ are respectively one and
at least two, then $h=2$, $h'=1$ and $2\beta$ is absent.
\end{lem}
\begin{proof}
For a fixed unit lowering $Y$ at $\delta$,
the vectors $(\operatorname{ad} X_u)^hY$ at the $\beta$
node have constant positive norm for unit $u$, since the
raising kills $Y$. They lie on the reflected root line, so
$h$ is even by connectedness. Thus $h=2,h'=1$.
If $2\beta$ were a root, take a non-zero lowering $Z$
there. By \eqref{mult:norm}, $[Z,Y]\ne0$ lies on the
same reflected line. Yet for $X=X_u$ the Frobenius
pairing gives, since $[X^{\mathsf T},Y]=0$,
\[
 \langle [X,[X,Y]],[Z,Y]\rangle
   =\langle Y,[[X^{\mathsf T},[X^{\mathsf T},Z]],Y]\rangle=0 .
\]
Indeed $[X^{\mathsf T},Z]$ is perpendicular to $X$ since
$[X,X]=0$. Thus $[X^{\mathsf T},[X^{\mathsf T},Z]]$
is skew by \eqref{mult:sl2} and polarisation.
\end{proof}

\begin{lem}\label{common:path}
\index{root!multiplicity}
Suppose $\dim E=1$. Let $\alpha_1,\ldots,\alpha_l$, with $l\ge2$,
be a shortest path between its endpoints in the simple root
graph. Suppose the first $l-1$ root spaces are lines and the last
has dimension $p\ge2$. Assume that only the first node on this
path is active, with $q_{\alpha_1}=1$ and $R_{\alpha_1}$ commuting.
Set $J=\{\alpha_1,\ldots,\alpha_l\}$ and
$\epsilon_i=\alpha_i+\cdots+\alpha_l$. Then
\begin{enumerate}
\item $\epsilon_1$ is a root, $2\epsilon_1$ is not a root,
and $2(\mu,\epsilon_1)=2|\epsilon_1|^2$.
\item The space $R_J$ is proper and commuting. It contains a
non-zero vector of loss $2\epsilon_1$.
\item Deleting any one node from $J$ lowers $\dim R_J$ by at
least two.
\end{enumerate}
\end{lem}
\begin{proof}
Work backwards along the path. Put $s=|\alpha_l|^2$.
For $i<l$ we claim that $\epsilon_i$ is a root of squared
length $s$ with no double, and that
\[
 |\alpha_i|^2=2s,\qquad
 (\epsilon_i,\alpha_i)=s,\qquad
 (\epsilon_i,\alpha_j)=0\quad(i<j\le l).
\]
For $i=l-1$ reflect $\alpha_l$ in $\alpha_{l-1}$ and
use Lemma~\ref{common:edge}. For the induction put
$\eta=\epsilon_i$, $\beta=\alpha_i$ and $\delta=\alpha_{i-1}$.
The path has no chord, so $(\delta,\eta)=(\delta,\beta)<0$.
Hence $-\delta(H_\eta)=-2\delta(H_\beta)$ is a positive
even integer. Its product with the positive integer
$-\eta(H_\delta)$ is less than four. The two integers
are therefore $2,1$. Thus $|\delta|^2=2s$ and
$(\delta,\beta)=-s$. Reflecting $\eta$ in $\delta$ gives
$\delta+\eta$, proving the claim.

Put $\epsilon=\epsilon_1$ and $H=H_\epsilon$.
Only $\alpha_1$ is active in $J$, so $(\mu,\epsilon)=s$ and
$\mu(H)=2$. Among the roots in $J$ only $\alpha_1$ is
non-zero on $H$, with value two. Hence the levels of $H$
on $R_J$ are even and at most two. Reflection in $\epsilon$
fixes an exposing direction for $R_J$, so the spectrum is
symmetric and contained in $\{2,0,-2\}$. The top is just
$E$, since the first lowering to act non-trivially must
be at $\alpha_1$.
The bottom is the reflected line.

Take $0\ne x\in E$. It commutes with the middle level.
Indeed a lowering word reaching this level uses $\alpha_1$
exactly once, at the start. The resulting vector commutes
with $x$ by the wall hypothesis. All subsequent lowerings
kill $x$, so preserve its centraliser. Now take a unit
lowering $Z$ at $\epsilon$. We have $[x,Zx]=0$, and applying
$Z$ gives $[x,Z^2x]=0$. By \eqref{mult:string}, $Z^2x$
spans the bottom line. Thus $x$ centralises $R_J$.
The simple lowerings in $J$ preserve $R_J$, hence also
its centraliser. As this contains $E$, it contains $R_J$.
The commuting space $R_J$ is proper since $V_3\ne0$.

Finally $Zx,Z^2x$ have losses $\epsilon,2\epsilon$.
Omitting any node of $J$ loses both weight spaces by
\eqref{mult:face}, even if nodes outside $J$ are added.
\end{proof}
\route{First proof. Commuting planes and homology}
\section{Polynomial coordinates on a projected leaf}\label{red:leaves}

We now have a single orbit \(K_0 E=\mathcal A E\), whose span is
\(V\). The subgroup generated by \(E\) can be noncommutative.
Restriction of a bilipschitz map to one of its cosets gives an
embedding. Composing with an appropriate graded retraction makes
its differential invertible almost everywhere, but may lose global
injectivity. We first explain how constancy of the tangent planes
leads to affinity. We then study the coordinates of the projection.

\subsection{The Gauss map of a leaf}\label{prin:gausssection}
\index{Gauss map}

For a linear subspace \(R\subset V\) write \(H_R\) for the subgroup generated by
\(\exp R\). Let \(\mathcal R=\mathcal A^0R\) be the
orbit of \(R\) in the Grassmannian. We use the analytic dependence of \(kR\) on \(k\in\mathcal A^0\).
Let \(F\) be a global bilipschitz self-map and \(T\in\mathcal R\). On
almost every left coset \(aH_T\) the restriction of \(F\) has
horizontal tangent plane \(A(az)T\) at almost every point \(az\), by
restriction of the Pansu differential and Fubini in local product
charts. We call \(z\mapsto A(az)T\) the \emph{Gauss map} of the leaf.
The next two statements reduce affinity to its constancy.

\begin{lem}[Parallel leaves]\label{prin:parallel}
\index{parallel leaves}
Let \(F\) be a global bilipschitz self-map and \(a,b\in N\). Suppose
\[
    F(aH_R)=F(a)H_{T_a},\qquad F(bH_R)=F(b)H_{T_b}
\]
for subspaces \(T_a,T_b\) of \(V\). Then \(T_a=T_b\).
\end{lem}
\begin{proof}
For \(X\in T_a\) and \(r\ge1\) choose \(z_r\in H_R\) with
\(F(az_r)=F(a)\exp(rX)\). Then \(d(1,z_r)=O(r)\) by the lower
bilipschitz bound, and
\[
 \frac1r d(F(az_r),F(bz_r))
        \le \frac{C}{r}d(1,z_r^{-1}a^{-1}b z_r)\longrightarrow0.
\]
Indeed after dilation by \(1/r\) the conjugators are bounded and
the conjugated element tends to the identity. The first projection of
\(F(bz_r)\) differs from \(pF(b)\) by an element of \(T_b\), and from
\(pF(a)+rX\) by \(o(r)\). Division by \(r\) gives \(X\in T_b\). The
other inclusion follows by symmetry.
\end{proof}

\begin{prop}[Constant Gauss map]\label{prin:gauss}
\index{Gauss map!constant}
Suppose that the planes in \(\mathcal R\) span \(V\) and have zero
intersection. Let \(F\) be a global bilipschitz self-map such that,
for every \(T\) in some countable dense subset of \(\mathcal R\), the
plane \(A(g)T\) is almost everywhere independent of \(g\). Then \(F\)
is affine.
\end{prop}
\begin{proof}
Choose a Pansu point \(g_0\) in the common set of full measure and
postcompose \(F\) with the graded automorphism extending
\(A(g_0)^{-1}\). The new blocks preserve every plane of the countable
subset almost everywhere, hence every plane of \(\mathcal R\) by
continuity in the plane. Let \(\mathcal B\) be the linear space of
endomorphisms preserving every \(T\in\mathcal R\). Suppose its
complexification contains \(w\otimes\ell\ne0\). Then \(w\) lies in
each complexified plane on which \(\ell\) is non-zero. Such planes
exist by the spanning hypothesis, and they are dense by analyticity
on the connected group \(\mathcal A^0\). Thus \(w\) lies in the
intersection of all the complexified planes. This intersection is
stable under complex conjugation, so it is the complexification of
the real intersection, which is zero. Proposition~\ref{prin:liouville}
applies.
\end{proof}

In this section \(R=E\) and \(\mathcal R=K_0E\). The two statements
will be used again for other commuting subspaces.

\subsection{Local first moments}

Use \(H,h,B,J,V_Y\) as in Lemma~\ref{red:cofactor}.
Throughout this section and \S\ref{flux:section} assume also that
$D_Ph$ is invertible almost everywhere. We shall secure this
hypothesis by a generic choice of projection in the proof of
Proposition~\ref{red:rows}. The signed cofactor identity alone
would allow the constant map, for which a zero horizontal block
would lose all information about the parameters below.

Call a measurable \(D\subset H\) admissible if
\index{admissible set}
\begin{equation}\label{red:admissible}
                 \operatorname{div}_H(1_D V_Y)=0\qquad (Y\in E).
\end{equation}
This holds initially for all of \(H\). One may test these equations
with compactly supported locally Carnot Lipschitz functions by
smoothing with small left translations and using strong local
\(L^1\) convergence of horizontal derivatives. For fixed \(Y\)
and a locally Lipschitz vector function \(b\),
\begin{equation}\label{red:localization}
 D_H b\,V_Y=0\text{ a.e. on }D
 \quad\Longrightarrow\quad
         \operatorname{div}_H(1_D\Phi(b)V_Y)=0
\end{equation}
for bounded Borel \(\Phi\). This follows first by the product rule
for smooth \(\Phi\), then by bounded approximation against finite
measures on the support of each test function.

\begin{prop}[Signed first moments]\label{red:moment}
\index{moment!signed}\index{polynomial branch}
Let $h$ be locally Lipschitz with almost everywhere invertible
Pansu differential. Let \(D\) be admissible, \(U,L\) finite-dimensional real spaces,
and \(X:U\to\operatorname{Hom}(E,L)\) injective with no rank-one
matrix in its complexified image. The case \(U=0\) is allowed.
Suppose \(g:H\to L\) is locally Lipschitz, \(v:D\to U\) measurable,
and \(R:H\to\operatorname{Hom}(E,L)\) polynomial. Assume
\[
            D_H g=(X_v+R(h))B\qquad\text{a.e. on }D .
\]
Then there are countably many polynomial pairs \(P_l,Q_l\) on
\(H\) such that
\begin{equation}\label{red:branches}
 \begin{split}
 D_H P_l&=X_{Q_l}+R\quad\text{on }H,\\
      (g,v)&=(P_l(h),Q_l(h))\quad
                  \text{for some }l\text{ at a.e. point of }D.
 \end{split}
\end{equation}
\end{prop}
\begin{proof}
The density \(1_D vJ\) is locally bounded. Multiply the gradient
identity by \(JB^{-1}\) and use a fixed left inverse to \(X\).
Take relatively compact open balls \(B_0,W_0\) with
\(\overline W_0\cap h(\partial B_0)=\varnothing\).
On \(W_0\) consider the signed measures
\[
             (\nu,G,M)=h_*(1_{B_0\cap D}(1,g,v)J\,dx)|_{W_0}.
\]
Test \eqref{red:admissible} with \(\eta(h)\) and \(g\eta(h)\)
restricted to \(B_0\) and extended by zero, for smooth \(\eta\)
supported compactly in \(W_0\). These functions vanish in a collar
of \(\partial B_0\). By \eqref{red:div},
\[
                 D_H\nu=0,\qquad D_HG=X_M+R\nu
\]
distributionally. All commutators kill \(\nu\), so
\(\nu=c_0\,dy\) on the connected ball. Project the second equation
off the image of \(X\). By Lemma~\ref{red:module} and the character
calculation of Lemma~\ref{red:gradient}, \(G\) has polynomial
density and then so does \(M\).

Use countable bases of balls in both spaces. At almost every
\(x\in D\) we have invertible Pansu differentiation and the
Lebesgue point property for all three densities before pushforward.
Choose \(B_0\ni x\) with closure inside the neighbourhood of
\eqref{red:center}, then \(W_0\ni h(x)\) as above. Test the measures
with \(\epsilon^{-Q_H}\eta(\delta_{1/\epsilon}(h(x)^{-1}y))\)
where \(\eta\) is smooth compactly supported of mass one.
After writing \(x'=x\delta_\epsilon z\), the relevant \(z\) stay
in a fixed bounded set by \eqref{red:center}. The scaled maps
converge uniformly there to \(D_Ph(x)\), and the input densities
converge locally in \(L^1\) to their values. The absolute volume
factor of the limit is \(|J(x)|\). Thus the output densities at
\(h(x)\) are
\[
                           \operatorname{sgn} J(x)(1,g(x),v(x)).
\]
For each pair of balls with \(c_0=\pm1\), divide the polynomial
densities of \(G,M\) by \(c_0\). Their differential identity
extends from \(W_0\) by polynomial identity. These pairs give
\eqref{red:branches}. Only the one-centre lower bound was used.
\end{proof}

\begin{lem}[Separating the branches]\label{red:separate}
\index{polynomial branch!separation}
Suppose further that \(E=\bigoplus_{i=1}^b E_i'\),
\(L=\bigoplus_{i=1}^b L_i\) with \(b\ge2\), \(E_i'\ne0\), and
\[
       X_v E_i'\subset L_i,\qquad
             v\longmapsto X_v|_{E_i'}\text{ injective for every }i .
\]
Then the rank hypothesis of Proposition~\ref{red:moment} holds,
and \(D\) splits up to null sets into countably many admissible
sets with one fixed pair from \eqref{red:branches} on each.
\end{lem}
\begin{proof}
The injections remain injective after complexification. Each
non-zero parameter gives at least one image direction in every
summand. Merge identical polynomial pairs. If \(Q_l\ne Q_{l'}\),
then \(P_{l,i}-P_{l',i}\) is nonconstant for every output component
\(L_i\), since its derivative on \(E_i'\) is
\(X_{Q_l-Q_{l'}}|_{E_i'}\). If the two parameter polynomials
coincide then the whole difference \(P_l-P_{l'}\) is constant by
horizontal generation. Nonconstant polynomials take any prescribed
value on a Haar-null set by exponential coordinates and Fubini.
Their null sets pull back to null sets by Lemma~\ref{red:cofactor}.

Fix a parameter polynomial \(Q_*\) in the list and an associated
\(P_*\). For every \(i\) the same parameter set is described modulo
null sets by
\[
     g_i-P_{*,i}(h)\ \in\
         \{P_{l,i}-P_{*,i}: Q_l=Q_*\}\qquad\text{on }D.
\]
The right side is a countable set of constant vectors. The
description follows from the preceding null-set argument over all
pairs. For \(Y\in E_j'\) choose \(i\ne j\). The derivative of the
left side along \(V_Y\) equals
\(J\operatorname{pr}_{L_i}(X_v-X_{Q_*(h)})Y=0\) on \(D\).
Thus \eqref{red:localization} proves admissibility of this parameter
set, allowing a different index \(i\) for each \(j\). On that set
\(v=Q_*(h)\), so \(g-P_*(h)\) has zero horizontal derivative
there in every direction. Use \eqref{red:localization} again for
each value of the remaining additive constant.
\end{proof}

\subsection{Propagation through the whole image}

\begin{lem}\label{red:extension}
\index{polynomial branch!extension}
Let \(f:H\to N\) be a global bilipschitz embedding and
\(\pi:N\to H\) a graded homomorphism with horizontal part \(\Pi\).
Suppose \(h=\pi f\) has invertible Pansu differential almost
everywhere and use the notation of Lemma~\ref{red:cofactor}.
Suppose \(D\) is admissible of positive measure and \(P:H\to V\)
is polynomial with
\[
  \Pi P=p_H,\qquad pf=P(h),\qquad D_H(pf)=(D_H P)(h)B
                           \quad\text{a.e. on }D,
\]
the first identity being polynomial on \(H\).
Then \(pf=P(h)\) everywhere and \(h(H)=H\). The image \(f(H)\)
is preserved by the complete flows of the fields
\[
                 Z_Y(n)=(dL_n)_1\big((D_Y P)(\pi n)\big),
                             \qquad Y\in E .
\]
\end{lem}
\begin{proof}
Use the locally finite signed Radon measure
\(\nu=f_*(1_D J\,dx)\) on \(N\), acting on compactly
supported functions. Local finiteness follows from
properness, and injectivity gives
\(|\nu|=f_*(1_D|J|\,dx)\). Thus its support is non-empty and
contained in the closed set \(f(H)\). Testing \eqref{red:admissible}
with \(\varphi(f)\) for smooth compactly supported \(\varphi\)
and using horizontality and the differential identity gives
\(\int Z_Y\varphi\,d\nu=0\).

The projected flow curve from \(n\) is \((\pi n)\exp(tY)\)
since \(\Pi P=p_H\). Thus the prescribed left velocity is polynomial
in \(t\), and successive integration in the layers gives a complete
flow \(\Phi_Y^t\) polynomial in \(t\) in exponential coordinates.
Using \(\varphi\circ\Phi_Y^t\) in the preceding integral shows
that \(\int\varphi\circ\Phi_Y^t\,d\nu\) is constant, since the field
commutes with its flow. Supports stay in a common compact set on
compact time intervals by the inverse flow. The support \(K'\)
of \(\nu\) is therefore invariant.

It is relatively open in \(f(H)\). Choose a basis of
\(\operatorname{Lie} H\) of the form
\(\operatorname{Ad}_{a_j}Y_j\), \(Y_j\in E\), \(a_j\) products of
horizontal exponentials. Indeed their span contains \(E\) and
is stable under bracketing with \(E\). For \(n\in K'\) the map
\[
          (t_j)_j\longmapsto
             (\pi n)\prod_j a_j\exp(t_j Y_j)a_j^{-1}
\]
is locally a diffeomorphism at zero. Lift each word successively
by the flows above, using inverse flows in reverse order for the
inverse words. The resulting map at zero returns exactly to \(n\),
and is locally injective by projection. It lies in \(K'\).
Composing with \(f^{-1}\) and applying invariance of domain
gives relative openness at \(n\). Hence \(K'=f(H)\) by connectedness.
The closed condition \(pn=P(\pi n)\) holds on this support by
the definition of the measure. Flow invariance and horizontal
generation give \(\pi f(H)=H\).
\end{proof}

\begin{lem}[Comparing projections]\label{red:planes}
Let \(E\subset V\), \(H=H_E\), and \(\pi\) be a graded retraction
with horizontal part \(\Pi\) the orthogonal projection. Suppose the
image planes of \(D_H(pf)\) of a bilipschitz embedding \(f:H\to N\)
belong almost everywhere to \(K_0 E\). Assume a dense set of
\(k\in K_0\) satisfies Lemma~\ref{red:extension} for \(kf\), with
possibly different polynomials and sets. Then the image plane is
almost everywhere fixed and \(f(H)\) lies in a left coset of the
group generated by this plane.
\end{lem}
\begin{proof}
After postcomposition with one good element assume the identity
is good. For good \(k\) put \(h_k=\pi k f\), let \(P_k\) be the
polynomial and \(L_k=D_H P_k\). Use \(h,P,L\) for the identity.
Then \(pk f=P_k(h_k)\) everywhere, and \(\Pi L_k=I\).
Writing \(B_k=D_H(p_H h_k)\), differentiation gives a.e.
\[
 B_k=\Pi k L(h)B,\qquad B=\Pi k^{-1}L_k(h_k)B_k .
\]
Cancel the invertible \(B\) and extend by continuity to obtain
\[
   \big(\Pi k^{-1}L_k(\pi k n)\big)
                   \big(\Pi k L(\pi n)\big)=I\quad(n\in f(H)).
\]
For each \(k\) this uses only its own set of full measure.
Along the polynomial flow curves in Lemma~\ref{red:extension}
for the identity, both determinants are polynomials in time with
product one. They are constant. The projected curves include
every horizontal line of \(H\) since \(h\) is onto. Hence
\(\det(\Pi k L(y))\) is constant on \(H\). By continuity in \(k\)
this holds for every \(k\in K_0\).

Let \(e\) be a unit volume vector of \(E\), \(d=\dim E\), and
\(v(y)=(\Lambda^d L(y))e\). Its plane belongs to \(K_0 E\) for
all \(y\). Indeed this holds at \(h(x)\) for almost every \(x\)
by the differential identity and invertibility of \(B\), these
values are dense by surjectivity and continuity, and the orbit is
compact. Thus \(v(y)\) belongs to the span of the exterior orbit
of \(e\). Its inner products with all \((\Lambda^d k^{-1})e\)
are exactly the constant determinants. It is therefore constant.
The image plane is fixed, and horizontal line integration and
continuity give the coset assertion.
\end{proof}

\subsection{The reduction to irreducible identity component}

\begin{prop}[A criterion on each lower row]\label{red:rows}
\index{projection!generic}
In a smallest counterexample, assume the conclusions of
Propositions~\ref{red:compact} and \ref{red:span}. For
some lowering root space acting non-trivially on the highest
space \(E\), the splitting into admissible polynomial branches
of Lemma~\ref{red:separate} must fail for the parameter map
given by its restriction to \(E\). Here the conclusion of
that lemma, for all data as in Proposition~\ref{red:moment}
apart from its rank hypothesis, is the property being tested.
\end{prop}
\begin{proof}
Suppose every such row permits the indicated splitting.
Rows with no parameter automatically do by
Proposition~\ref{red:moment} and \eqref{red:localization},
since the different polynomials \(P_l\) then differ only by
additive constants.
Take \(H=H_E\), the graded retraction \(\pi:N\to H\) with
horizontal projection \(\Pi\), and use
\(\mathcal A E=\mathcal A^0 E=K_0 E\) by Lemma~\ref{red:orbit}.

For a plane \(T'\) in the transverse chart \eqref{red:chart}
write \(L(T'):E\to V\) for its graph map with \(\Pi L(T')=I\).
Index the lower horizontal weight spaces by losses \(\beta\),
so they are \(V_{\mu-\beta}\) with \(\beta(D)>0\).
If the negative root space of \(-\beta\) acts non-trivially on
\(E\), let \(U_\beta\) be that space, otherwise put \(U_\beta=0\).
Define \(X^\beta_v=v|_E\) for \(v\in U_\beta\).
We have
\begin{equation}\label{red:triangular}
  \Pi_{\mu-\beta} L(T')=
             X^\beta_{v_\beta(T')}+
          R_\beta\big((v_\gamma(T'))_{\gamma(D)<\beta(D)}\big)
\end{equation}
with fixed polynomials \(R_\beta\) and measurable parameters
\(v_\beta(T')\). This is \eqref{short:tri} for the highest space,
with \(J=\varnothing\). Indeed every nonlinear term at loss
\(\beta\) uses two or more positive losses adding to \(\beta\).
Each has smaller value on \(D\), so we may use this order too.
By \eqref{red:norm} restriction to \(E\) is injective on each
non-zero parameter space. Successive linear left inverses
recover the parameters, giving measurability.

On almost every left leaf \(aH\) the map \(f(z)=F(az)\) is a
global bilipschitz embedding of \(H\) with image planes \(A(az)E\)
a.e., by restriction of the Pansu differential and Fubini in
local product charts. Fix such a leaf. For each fixed plane
\(T'\in K_0E\) the determinant of \(\Pi k|_{T'}\) is real analytic
in \(k\in K_0\) and non-zero somewhere. Its zero set is null by
connectedness and analyticity. Thus for almost every \(k\) the
map \(h=\pi k f\) has invertible horizontal block \(B\) almost
everywhere by Fubini. The full graded differential is then an
automorphism by generation. With \(T'(z)=\operatorname{im}D_H(pk f)(z)\)
we have
\[
                        D_H(pk f)(z)=L(T'(z))B(z).
\]
For the first lower row use our assumed splitting into
admissible sets with \(D=H\) and the constant term from
\eqref{red:triangular}. On each resulting admissible set both that
row and its parameter are polynomials of \(h\). At every further
row the earlier parameters therefore give a polynomial of \(h\)
on each current set. Iterate the splitting, including the rows
with zero parameter space. There are finitely many rows and only
countably many sets at the end. On a set of positive measure
assemble the polynomial rows together with the top row \(p_H\)
to get one polynomial \(P\) satisfying the hypotheses of
Lemma~\ref{red:extension}, including the derivative identity by
\eqref{red:branches}. The good \(k\)'s form a dense family, so
Lemma~\ref{red:planes} gives a fixed tangent plane \(T_a\) on the
leaf. In particular
\[
                        F(aH)=F(a)H_{T_a}.
\]
Indeed the inclusion is equality by invariance of domain and
properness, since the planes are automorphic images of \(E\).

By Lemma~\ref{prin:parallel} the plane is the same on all good leaves.

Precompose by a countable dense family of representatives of
\(K_0 E\). The leaf argument applies to each of these maps.
After the changes of variables, on a common full-measure set the
image of each of these planes by \(A(g)\) is independent of \(g\).

The planes of this orbit span \(V\) by Proposition~\ref{red:span}.
Their real intersection is an \(\mathcal A^0\)-invariant
space in \(E\). Every element of the derived algebra acts there
with trace zero, while some element of \(\mathfrak t_{\mathfrak l}\)
acts there by a non-zero scalar by Lemma~\ref{red:orbit}. The
intersection is therefore zero. Proposition~\ref{prin:gauss} gives
affinity, the required contradiction.
\end{proof}

\begin{thm}\label{red:reduction}
\index{irreducibility!identity component}
A smallest counterexample as in Proposition~\ref{red:minimal}
has irreducible horizontal action of \(\mathcal A^0\) and
\(\mathfrak l\cap\operatorname{Sym}(V)\ne0\).
\end{thm}
\begin{proof}
By Propositions~\ref{red:compact} and \ref{red:span} only the
irreducibility assertion remains. Suppose there is an orthogonal
decomposition \(V=\bigoplus_{i=1}^b R_i\) into at least two
non-zero \(\mathcal A^0\)-invariant spaces. Reducibility implies
such a decomposition by transpose stability. The projections
commute with \(\mathfrak a\), so \(E=\bigoplus_i E_i'\) with
\(E_i'=R_i\cap E\), all non-zero by Proposition~\ref{red:span}.
For a lowering root space of loss \(\beta\) acting non-trivially
on \(E\), \(X^\beta_v E_i'\subset R_i\cap V_{\mu-\beta}\)
in the notation of \eqref{red:triangular}. By \eqref{red:norm}
any non-zero real parameter acts injectively on \(E\), so its
parameter map on each summand \(E_i'\) is injective.
Lemma~\ref{red:separate} gives the required splitting on every
row, contradicting Proposition~\ref{red:rows}.
\end{proof}
% Admissibility without an a priori splitting of the horizontal space.
\section{Signed counts on commuting planes}\label{flux:section}

The splitting in Lemma~\ref{red:separate} used a direct
sum of horizontal spaces. We give another criterion, using
a family of commuting pairs spanning the horizontal space.
We first show how signed counts in the target can detect
the divergence of the cofactor on the source.

\subsection{From counts to divergence}

Keep the hypotheses of Lemma~\ref{red:cofactor} for
$h:H\to H$ and require $D_Ph$ to be invertible almost everywhere. For a measurable $D\subset H$ and relatively
compact open $A\subset H$ let
\[
           n_A(y)=\sum_{x\in A\cap D,\ h(x)=y}
                                         \operatorname{sgn} J(x).
\]
The sum is finite almost everywhere and gives the density
of $h_*(1_{A\cap D}J\,dx)$, as verified below.

\begin{lem}\label{flux:div}
\index{signed count}\index{cofactor!divergence}
Suppose $h$ is locally Lipschitz and $D_Ph$ is invertible almost
everywhere. If for every relatively compact open $A$ the function
$n_A$ is almost everywhere
locally constant off $h(\partial A)$, meaning that it has a
locally constant representative there, then $D$ is admissible
in the sense of \eqref{red:admissible}.
\end{lem}

\begin{proof}
Fix a unit $Y\in E$ and write
\[
      y=w\exp(sY),\qquad w=\pi_Y y\in H_Y,\qquad
      H_Y=\{w:\langle p_H w,Y\rangle=0\}.
\]
Thus $dy=dw\,ds$ with a choice of Haar normalisation on
$H_Y$. The action on lines $w\mapsto\pi_Y(a w)$ preserves
$dw$, since left translation preserves $dy$ and changes
$s$ by a constant. Dilations scale $dw$ with exponent
$Q_H-1$ where $Q_H$ is the homogeneous dimension of $H$.

\lead{Two area formulas.}
For a smooth non-negative compactly supported test $\psi$
on $H$ consider
\[
           P(x)=(\pi_Y h(x),\psi(x)),\qquad
           d(x)=D_H\psi(x) B(x)^{-1}Y .
\]
We use the area formula
\begin{equation}\label{flux:area}
 \int_{H_Y\times\mathbb R}
       \sum_{x:P(x)=(w,t)} b(x)\,dw\,dt
                 =\int_H b(x)\,|J(x)d(x)|\,dx
\end{equation}
for bounded compactly supported Borel $b$. For $h$ itself the
density is $|J|$ by the area formula of Magnani
\cite{Magnani}*{Theorem 4.4}. Indeed the Hausdorff and Haar
normalisations cancel since source and target are the same group.
For $P$ we have replaced one coordinate of $h$ by a function on
the source. We give the argument for both maps to avoid any
regularity assumption on a foliation of preimages.

At a point $x$ of invertible Pansu differentiation let
$\widehat B=D_P h(x)$. On a closed unit Carnot ball use
$u\mapsto x\delta_r u$ in the source. In the first target
component of $P$ act on the lines by $h(x)^{-1}$ and
dilate by $1/r$, and in the last component subtract
$\psi(x)$ and divide by $r$. These changes have volume
factor $r^{-Q_H}$. The normalised maps converge uniformly
to
\[
               u\longmapsto
     \left(\pi_Y\widehat B(u),\ D_H\psi(x)\,p_H u\right).
\]
In coordinates $\widehat B(u)=w\exp(sY)$ the last
component is $D_H\psi(x)B^{-1}p_H w+s\,d(x)$. Thus if
$d(x)\ne0$ this is a diffeomorphism with absolute Jacobian
$|J(x)d(x)|$. If $d(x)=0$ the image has measure zero.

It follows that the volume of the image of the ball of
radius $r$ at $x$, divided by the ball volume, tends to
$|J(x)d(x)|$. For the upper bound use uniform convergence
and compactness. For the lower bound in the invertible case
use that every compact subset of the interior of the limit
image is eventually covered, by topological degree. The
boundary of a Carnot ball is null by the volume scaling,
and the limiting diffeomorphism preserves null sets.
For $h$ the same argument uses just the limit $\widehat B$
and gives $|J|$.

On bounded sets the measure of the image of a sufficiently
small ball of radius $r$ is bounded by $C r^{Q_H}$ also at
other centres. Indeed the projection of a target ball onto
the lines has measure bounded by $C r^{Q_H-1}$ by translation
and dilation, while the oscillation of $\psi$ is $O(r)$.
Thus image outer measure is bounded by a constant times
source measure by covering an open neighbourhood with fivefold
enlargements of disjoint balls inside it. In particular
exceptional null sets have null image. The points with
$d(x)=0$ have null image as well. At each such good point
take arbitrarily small centred balls whose fivefold
enlargements have image measure at most $\epsilon r^{Q_H}$,
and use the same covering in a fixed bounded neighbourhood.

At a point with invertible limit the point is isolated
in its fibre by uniform approximation on a rescaled unit
sphere. Thus these points split into countably many
injective pieces, by a common rational isolation radius
and subdivision to smaller diameters. The radius conditions
are measurable by projecting compact coincidence sets on
distance annuli. Take compact pieces up to null sets. On
each injective piece, image measure defines a measure
absolutely continuous with respect to source volume by
the covering bound. At density points of the piece, removing
its complement from small balls costs $o(r^{Q_H})$ also
in image measure. Differentiating gives the indicated
Jacobian as density. Sum on the pieces, obtaining
\eqref{flux:area} and its version for $h$, first for positive
tests. In particular the fibres in a fixed compact set
are finite almost everywhere, and the density formula for
$n_A$ follows.

\lead{Jumps on a line.}
Take almost any $(w,t)$ with $t>0$. By \eqref{flux:area}
there are only finitely many $x$ with $P(x)=(w,t)$,
and all are points of invertible Pansu differentiation
with $d(x)\ne0$ and Lebesgue points of $1_D J$. Put
$A=\{\psi>t\}$. Every one of these points lies on
$\partial A$ by transversality. On the line $w\exp(sY)$
the locally constant representative of $n_A$ vanishes at
both ends and is constant between the finitely many
crossings. At a crossing $y$ its jump in direction $Y$ is
\begin{equation}\label{flux:jump}
              \sum_{x\in\partial A,\ h(x)=y}
                            1_D(x)\operatorname{sgn}(J(x)d(x)).
\end{equation}

Indeed take disjoint small closed balls at the indicated
boundary points with radii less than the radii of the
one-centre lower bounds \eqref{red:center}. Their boundaries
are null and their images miss $y$. The open part of $A$
outside them therefore contributes no jump at $y$. Consider
the intersection of $A$ with the interior of one such ball.
Its boundary image misses small open cones at $y$ about
the two directions $\exp(\pm Y)$. By cones we mean unions
of sufficiently small dilates based at $y$ of connected
neighbourhoods of those two points. To see the claim, any
possible preimages at scale $r$ stay within $O_x(r)$ of
$x$ by \eqref{red:center}. In rescaled coordinates the
level set tends into $D_H\psi(x)p_H u=0$ and the maps to
$\widehat B$, whose image of this hyperplane misses both
directions since $d(x)\ne0$.

On each of these cones the corresponding density is constant
by the hypothesis, also for the smaller open set. Evaluate
it by testing with a rescaled smooth probability density on
that side. In coordinates $x\delta_r u$ the source tends
almost everywhere to the half-space $D_H\psi(x)p_Hu>0$.
The input density tends locally in $L^1$ to $1_D(x)J(x)$,
and the maps converge uniformly on the bounded integration
region to $\widehat B$. The constant is therefore
$1_D(x)\operatorname{sgn} J(x)$ on the inside and zero on
the outside. The positive direction is inside precisely
for $d(x)>0$. The locally constant densities of the pieces
add on the cones since they add almost everywhere, proving
\eqref{flux:jump}.

The sum of jumps along the line is zero. Integrate in
$(w,t)$ for $t>0$ and apply \eqref{flux:area} with the
corresponding signed test. Since $D_H\psi=0$ where
$\psi=0$, this gives
\[
             \int_H 1_D J d\,dx=\int_H 1_D D_H\psi\,V_Y\,dx=0 .
\]
This is admissibility, by linearity in the test function.
\end{proof}

\subsection{Separation by holomorphic moments}

\begin{prop}\label{flux:separate}
\index{commuting plane}\index{moment!holomorphic}
In Proposition~\ref{red:moment} assume $\dim E\ge3$, and
suppose a collection of commuting orthonormal pairs spans
$E$. Assume also
\[
                     |X_v a|^2=q |v|^2 |a|^2,\qquad q>0 .
\]
Then the rank hypothesis is automatic and the conclusion
of Lemma~\ref{red:separate} holds, with no requirement of
splittings of $E$ and $L$.
\end{prop}
\begin{proof}
A complex rank-one matrix has real and imaginary parts of
real rank at most two. The norm identity rules this out
for the complexification of the parameter space. Thus
Proposition~\ref{red:moment} gives the countably many
polynomial pairs $(P_j,Q_j)$. Merge identical pairs.
Distinct pairs have different $P_j$ by injectivity of $X$.
Outside a null set their values at $h(x)$ are pairwise
distinct, since a non-zero polynomial has null zero set
and $h$ pulls null sets back to null sets. Write $D_j$ for
the resulting disjoint pieces of $D$ up to null sets.
We can suppose the list non-empty.

Fix a commuting orthonormal pair $e,f$. The image of
$v\mapsto X_v(e+i f)$ on the complexified parameter space
is totally isotropic for the complex bilinear extension of
the metric of $L$, by polarisation of the norm identity and
complex linear extension. Thus it contains no non-zero real
vector. Its complex annihilator separates real vectors.
Choose a complex functional $l$ in that annihilator for
which $l(P_i-P_j)$ is a non-zero polynomial for every distinct
pair of indices. For each pair avoid the proper linear subspace
vanishing at one non-zero difference vector, and use countability.

Fix one polynomial pair $(P_*,Q_*)$ in the list. Put
\[
          a=l(g-P_*(h)),\qquad a_j=l(P_j-P_*).
\]
On $D$ we have $D_H a\,V_{e+i f}=0$ by
$D_H(g-P_*(h))=X_{v-Q_*(h)}B$. On the target
$(D_e+iD_f)a_j=0$ everywhere. For an arbitrary relatively
compact open $A$ in the source and $k\ge0$, let $m_k$ be
the density of $h_*(1_{A\cap D}a^k J\,dx)$. Then
\[
                (D_e+iD_f)m_k=0
                         \quad\text{off }h(\partial A).
\]
Indeed test admissibility of $D$ with $a^k\eta(h)$ on $A$,
extended by zero. Here $\eta$ is smooth and compactly
supported off $h(\partial A)$ so the test vanishes in a
collar of the boundary. Use \eqref{red:div} and the product
rule. The densities are locally integrable by the area
formula.

Use local product boxes in this open set by left translates
of $\exp\langle e,f\rangle$, with disk coordinates $s+i t$
on the translates. Haar measure disintegrates with constant
density along each plane by invariance under the commuting
flows. On almost every such disk all the $m_k$ are
holomorphic after choice of representatives, by the weak
Cauchy--Riemann equation and Fubini. The $a_j$ are holomorphic
and pairwise distinct as functions there, by the null
zero sets of the polynomial differences. By the signed
density formula, simultaneously for all $k$ at almost every
point of such a disk,
\[
                 m_k(y)=\sum_j n_{A,j}(y)\,a_j(y)^k,
       \qquad
       n_{A,j}(y)=\sum_{x\in A\cap D_j,\ h(x)=y}
                                         \operatorname{sgn}J(x).
\]
Only finitely many of the integers $n_{A,j}(y)$ are non-zero.
There are countably many such integer tuples, so some tuple
occurs on a set of positive planar measure. For this fixed
tuple the identities extend over the disk by holomorphicity
for every $k$. Off the null union of pairwise collisions,
uniqueness of finite power sums by the Vandermonde determinant
makes the tuple constant almost everywhere on the disk.

Thus $D_e n_{A,j}=D_f n_{A,j}=0$ off $h(\partial A)$.
Use finitely many pairs spanning $E$ and horizontal generation
to obtain locally constant representatives on this entire
open set. Apply Lemma~\ref{flux:div} to each $D_j$.
\end{proof}
\section{Dimension of the highest space}\label{mult:structure}

We show that the highest space has dimension one. In dimension at least
three, commuting pairs and the signed-count argument suffice. A real plane
needs separate treatment because a complex direction can survive the
character test.

Suppose we have a smallest counterexample. Use
Theorem~\ref{red:reduction}, the metric of Lemma~\ref{mult:metric}
and the notation of \S\ref{red:orbits}. The highest
horizontal space $E$ has dimension $m$. The neutral
skew algebra $\mathfrak m$ acts irreducibly on $E$.
Indeed a commuting orthogonal projection would extend
to one commuting with the irreducible identity component
by Lemma~\ref{red:orbit}. In particular the orbit of
any non-zero vector under the neutral rotations spans $E$.

If $m\ge2$ then $E$ contains a commuting independent pair
by Lemma~\ref{red:euler} and Corollary~\ref{red:top}.
Transport and orthonormalisation therefore give a family
of commuting orthonormal pairs spanning $E$. If $m\ge3$,
each lowering root space acting non-trivially on $E$
satisfies Proposition~\ref{flux:separate} by
\eqref{red:norm}. This contradicts Proposition~\ref{red:rows}.

We treat the possible complex line at $m=2$. The
orientation of the differential on a plane can at first
depend on the point.

\begin{lem}\label{mult:plane}
\index{orientation}
Let $H:\mathbb R^2\to\mathbb C^d$ be injective and locally
Lipschitz with real differential of rank two and complex
image line almost everywhere. Let $D$ be the set where $dH$
has positive sign relative to the complex orientation of that
line. Then for every real constant one-form $\omega$ on
$\mathbb C^d$ we have $d(1_D H^*\omega)=0$ weakly.
\end{lem}
\begin{proof}
For almost every complex functional $\ell$, $h=\ell H$ has
non-zero real Jacobian $J$ almost everywhere, by Fubini.
Its sign agrees with that of $dH$ since $\ell$ is complex
linear. Fix such an $\ell$ and a relatively compact open set
$A$ in the plane. For a second complex functional $b$ write
$m_j$, $j\ge0$, for the densities of
\[
                        h_*(1_A (bH)^j J\,dz).
\]
They are holomorphic off $h(\partial A)$. Indeed for $\psi$
smooth and supported compactly there, integrate
$d\big((\psi\circ h)(bH)^j\,dh\big)$ over $A$. The integral
is zero by approximation by smooth maps, since the form
vanishes on a collar of the boundary. The term
$d(bH)\wedge dh$ vanishes because the image differential
is a complex line. The remaining term gives
$\int m_j\partial_{\bar w}\psi=0$, up to a non-zero constant.

By the area formula the $m_j$ are almost everywhere power
sums on the finite fibre in $A$, with signs of $J$.
Choose $b$ separating the points of almost every such
fibre, using injectivity of $H$ and Fubini. The coincidence
event is measurable by exhaustion by compact sets of pairs
of distinct points and bounded functionals. With $n$ distinct
values the leading $n$ by $n$ minor of the Hankel matrix
$(m_{i+j})_{i,j\ge0}$ is the square of a Vandermonde
determinant times the product of the signs. All larger
minors vanish. Thus its rank equals the fibre cardinality,
including the empty fibre. On each component off
$h(\partial A)$ the rank is constant almost everywhere
since each of the countably many holomorphic minors either
vanishes identically or has a discrete zero set. Also $m_0$
is constant there since it is integer-valued almost everywhere.

Consequently the number of positive points of the fibre,
half the sum of the rank and $m_0$, is locally constant
almost everywhere off the boundary image. This is precisely
the signed count for $D$. Apply Lemma~\ref{flux:div} on
the abelian plane. Cofactor divergence there says
$d(1_D h^*\eta)=0$ for both real coordinate forms $\eta$,
as is seen by writing the two by two adjugate. The good
$\ell$ span the complex dual, proving the assertion.
\end{proof}

\begin{lem}\label{mult:complex}
Suppose for each $x$ in a spanning set there are a commuting
independent partner $y$ and a real complex structure $J$ on
the target first layer, possibly depending on $x$, with
$A(g)y=\pm J A(g)x$ almost everywhere. Then $F$ is affine.
\end{lem}
\begin{proof}
On almost every left translate of $\exp\langle x,y\rangle$,
parameterised by $(s,t)$ in that basis, the restriction
$f$ is a bilipschitz embedding for the Euclidean metric,
and the asserted Pansu differential is available almost
everywhere by Fubini. Write $u$ for the horizontal projection.
Then $u_t=\pm Ju_s$ and $du$ has rank two with commuting image.

To apply Lemma~\ref{mult:plane} we need injectivity, which
is only given for $f$. Form the quotient of the free real
Lie algebra of step $c$ on $V$ by the ideal generated by
$\Lambda^2 L$ for all commuting $J$-complex lines $L$ in
the original algebra. The corresponding Carnot group projects
onto the given one. In its Lie algebra $du$ still satisfies
the Maurer--Cartan equation, since its bracket vanishes.
It integrates to a lift of $f$ locally Lipschitz in exponential
coordinates. Indeed, take the prescribed value over $f(0)$,
and lift one central layer at a time by a smooth section.
The difference between the logarithmic differential and
$du$ at that step is central and closed. The equation for
the section lift holds weakly by mollification in coordinates
and local convergence of first derivatives in finite $L^p$.
Subtract a Lipschitz primitive of the error in the central
coordinate, obtained by smoothing on disks and normalising at
the origin. Uniqueness by the same induction gives projection
to $f$, whose logarithmic differential is $du$ by horizontality
on almost every coordinate line.

In the complexification write $V_{\mathbb C}=V^+\oplus V^-$
for the $i,-i$ eigenspaces. The ideal of relations is
bihomogeneous in these letters, since each complexified
$L$ splits into its two eigenlines. The subalgebra
$\mathfrak b$ generated by $V^-$ thus misses its conjugate,
hence misses the real algebra. Choose a graded linear complement
$D$ with first layer $V^+$. In the complex nilpotent group the
factorisation $\exp z=\exp w\exp b$, $w\in D$, $b\in\mathfrak b$,
is unique and polynomial by successive degrees in BCH.
The map to $w$ is injective on the real group since two equal
images differ on the right by a real element of $\exp\mathfrak b$.
Its complex differential kills the left translates of
$\mathfrak b$. Since $Jv-iv\in V^-$, it intertwines $J$ and
multiplication by $i$ on horizontal derivatives. Its first
coordinate on real vectors is $(v-iJv)/2$.

Composing this coordinate map with the lift now gives an
injective map satisfying Lemma~\ref{mult:plane}, with orientation
sign the sign in $u_t=\pm Ju_s$. Its first coordinate recovers
$u$ by a real linear projection. Thus $d(1_Du^*\omega)=0$
for all constant one-forms $\omega$ on $V$. Part 2 of
Lemma~\ref{mult:leaf} applied to $f$ shows that the sign
is almost everywhere constant. Hence $u$ is weakly holomorphic
or antiholomorphic. Its bounded first derivatives are constant
by Liouville's theorem. For any bases $g,h$ and fixed $v\in V$,
\begin{equation}\label{mult:sublinear}
 d(g\exp(tv),h\exp(tv))=O_{g,h,v}(1+|t|^{1-1/c}),
\end{equation}
since the logarithm of the displacement in layer $j$ has
degree at most $j-1$ in $t$ by conjugation. Comparing first
projections and dividing by $t$ gives the same slope along
$x$ on all good leaves. Taking a basis of such $x$ gives a
constant horizontal block. This determines the map
up to a left translation by horizontal path lifting, first on
almost all parallel basis lines and then on all of them by
continuity.
\end{proof}

\begin{thm}\label{mult:multiple}
\index{highest space}
In a smallest counterexample the highest space $E$ is a line.
\end{thm}
\begin{proof}
It remains to exclude $m=2$, in which case $E$ is commuting.
Choose a quarter turn $J_E$ on the oriented Euclidean plane
$E$. The non-zero neutral skew action is $\mathfrak{so}(E)$.
Thus $J_E$ extends by Lemma~\ref{red:orbit} to an orthogonal
complex structure $J$ on $V$ commuting with $\mathcal A^0$.
The whole commutant is $\mathbb R I+\mathbb R J$. Indeed any
member preserves the highest weight space since it commutes
with the symmetric torus, and its restriction commutes with
$\mathfrak{so}(E)$. Uniqueness follows by generation
under the identity component. Conjugation by any element of
$\mathcal A$ preserves this commutant and sends $J$ to one
of its two square roots of $-I$. On a basis $x,Jx$ of $E$
and all its transports under $\mathcal A^0$ the hypotheses
of Lemma~\ref{mult:complex} hold. Those transports span $V$,
so the map is affine, a contradiction.
\end{proof}

From here on $m=1$. The root calculations and the final
homology tests only use the single highest line, irreducibility
of $\mathcal A^0$, a non-zero symmetric element in $\mathfrak l$
and step at least three. In particular $M_*$ preserves
the highest weight $\mu$ and its line, by
Lemma~\ref{red:orbit}.
\section{From a commuting face to a wall}\label{wall:projection}

We now have a highest line. We project a larger face onto one
of its translates and ask how far the differential can drop in rank.
A loss of two dimensions makes all the relevant minors vanish.
This singles out the first simple root of multiplicity greater than one.

\subsection{Detecting graphs by one less dimension}

Let $R\subset V$ be commuting of dimension $n\ge2$.
Suppose its $\mathcal A$-orbit consists of finitely many
compact $\mathcal A^0$-orbits $\mathcal R_i$ of representatives
$R_i$, with
\begin{equation}\label{mult:rank}
 \operatorname{rank}(\Pi_{R_i}|_T)\le n-2
       \qquad(T\in\mathcal R_j,\ j\ne i)
\end{equation}
for orthogonal projections $\Pi$. The condition is empty
for one orbit.

\begin{lem}\label{mult:membership}
For almost every $g$ the planes $A(g)R$ belong to the same
orbit $\mathcal R_i$. More generally suppose $R$ is a
commuting subspace of a possibly larger $R_0$, the orbits
now refer to $R_0$, and \eqref{mult:rank} still uses $n=\dim R$.
Then $A(g)R_0$ belongs almost everywhere to a single orbit.
\end{lem}
\begin{proof}
On almost every translate of $\exp R$, the horizontal projection
$u$ of the restricted map has image differential $A(g)R$
almost everywhere. Let $a$ indicate membership of $A(g)R_0$
in the $i$-th orbit. For $k\in\mathcal A^0$ and constant
$(n-1)$-forms $\omega$ on $R_i$,
\[
                 d\big(a\,(\Pi_{R_i}ku)^*\omega\big)=0 .
\]
Indeed off this orbit the unweighted form already vanishes.
By transpose stability of $\mathcal A^0$ the metric identifies
the span of the forms $(\Pi_{R_i}k)^*\omega$ with a space containing
every $\Lambda^{n-1}T$ for $T\in\mathcal R_i$. Thus the forms span
modulo the common annihilator of these spaces. This suffices because of
the indicator. Lemma~\ref{mult:leaf} makes it constant on
the leaf.

For two good leaves based at $g_1,g_2$ take along a common
subsequence $t\to\infty$ locally uniform limits of
\[
    v\longmapsto\delta_{1/t}\big(F(g_a)^{-1}F(g_a\exp(tv))\big),
                   \qquad v\in R,\quad a=1,2 .
\]
The limits are bilipschitz and their first projections agree
by \eqref{mult:sublinear}. Denote this common projection by
$u_\infty$. Its derivative has rank $n$ almost everywhere.
On almost every line of any rational direction the curve is
horizontal, and length dominates the lower bilipschitz bound
for every interval. Apply differentiation and take all
rational directions. The top minors converge weak star locally
as in Lemma~\ref{mult:leaf}. Thus the non-zero differential
$n$-vector of $u_\infty$ lies in both corresponding spaces
$\sum_{T\in\mathcal R_i}\Lambda^n T$. Different such spaces are
orthogonal by \eqref{mult:rank}, moving the group element in
one argument across the pairing by transposition. This proves
the lemma.
\end{proof}

\begin{prop}\label{mult:projection}
\index{projection!commuting face}
Use \eqref{mult:rank} for $R$ itself. Choose $L_i\perp R_i$ and
$P_i=\Pi_{R_i\oplus L_i}$. For $T\in\mathcal R_i$ with
$\Pi_{R_i}|_T$ invertible suppose $P_i T$ is the graph of some
$D\in\mathcal X_i$, a fixed linear subspace of
$\operatorname{Hom}(R_i,L_i)$. For at least one index \(i\) at least two
distinct graphs must occur. Suppose for each $i$ and every $e$ in some basis
of $R_i$ we have
\begin{equation}\label{mult:graphkernel}
            D\in\mathcal X_i,\quad D R_i\subset\mathcal X_i e
                   \quad\Longrightarrow\quad D=0 .
\end{equation}
Then $F$ is affine.
\end{prop}
\begin{proof}
Work on a good leaf from Lemma~\ref{mult:membership},
with $T(z)=\operatorname{im}du(z)\in\mathcal R_i$. Endow the
leaf with a probability equivalent to Lebesgue measure and
$\mathcal A^0$ with one equivalent to Haar measure. For each
fixed $T$ the projection of $kT$ onto $R_i$ is generically
invertible, by analyticity and the orbit condition. Fix $k$
for which this holds almost everywhere on the leaf. Write
\[
         h=\Pi_{R_i}k u,\qquad g=\Pi_{L_i}ku,\qquad dg=D(z)dh.
\]
We first show that $D$ assumes only countably many values
up to a null set.

Project $(h,g)$ onto
\begin{equation}\label{mult:quotient}
         (R_i/\mathbb R e)\oplus (L_i/\mathcal X_i e).
\end{equation}
The projected graph has rank $n-1$ and determines $D$
by \eqref{mult:graphkernel}, with Borel inverse by linear
inversion on induced quotient maps. The contractions of
the volume of $R_i$ by these $e$ span all constant
$(n-1)$-forms and come from the first quotient. Thus
Lemma~\ref{mult:leaf} gives
\begin{equation}\label{mult:weighted}
                d\big(\Phi(D)h^*\omega\big)=0
\end{equation}
for bounded Borel $\Phi$ and any constant $(n-1)$-form.
Take balls $B,W$ in source and target of $h$ with rational
data, $\bar W\cap h(\partial B)=\varnothing$. The signed
image measure on $W$ of $1_B\Phi(D)\det dh\,dz$ is constant
times Lebesgue measure, by testing \eqref{mult:weighted}
with a smooth function of $h$ supported over $W$ inside $B$.
Such Lipschitz tests are justified by approximation.

At an invertible differentiability point $z$ of $h$ there
is a neighbourhood with $|h(t)-h(z)|\ge c|t-z|$. Take $B$
containing $z$ with closure there and $W$ containing $h(z)$.
Testing the measure at $h(z)$ with a rescaled smooth density
of mass one gives the constant
$\operatorname{sgn}(\det dh(z))\Phi(D(z))$ at Lebesgue points
of the source density. Indeed after the corresponding scaling
at $z$ the integration domain stays bounded, the rescaled maps
converge uniformly there to $dh(z)$ and the densities converge
in local $L^1$. Taking $1$ and a countable separating family
of $\Phi$ proves countability by the rational choice of balls.

On $\mathcal R_i$ call $T,T'$ equivalent if all $(n+1)$-minors
of the combined projected frames
\[
                        P_i k[\,T\ \ T'\,]
\]
vanish for every $k\in\mathcal A^0$. This is a closed relation.
It is equality of the projected graphs for generic $k$, hence
transitive. Equivalent planes give the same graph wherever both
base projections are invertible. Distinct classes give different
graphs for almost every $k$, by analyticity.

These minors for all frames span a finite-dimensional space of
functions of $k$ since their degree in its entries is at most
$n+1$. Choose finitely many $k$ from the conull set for the leaf
whose evaluations separate this span, possible by density and
linear duality. Almost everywhere on the leaf the resulting tuple
of graphs takes only countably many values. Equal tuples imply
equivalence, so only countably many classes occur up to a null set.

Take one representative from each such class. Almost every $k$
makes all these representatives transverse to the projection
kernel and their graphs pairwise distinct. Thus each class
indicator is almost everywhere a bounded Borel function of the
one graph for each such good $k$. Equation~\eqref{mult:weighted}
holds with this indicator for a dense set of $k$. The span
argument of Lemma~\ref{mult:membership} and Lemma~\ref{mult:leaf}
force each indicator to be constant almost everywhere. By
countability a single class has full measure on the leaf.

For two good leaves the common first limit $u_\infty$ in the proof
of Lemma~\ref{mult:membership} now has $P_i k u_\infty$ in the
intersection of the two fixed graphs for almost every $k$, by
integration on each leaf before passing to the limit. Choose a
differentiability point of $u_\infty$ with non-zero $n$-vector in
$\sum_{T\in\mathcal R_i}\Lambda^n T$. The determinant of
$\Pi_{R_i}k\,du_\infty$ there is not identically zero in $k$
by transposition and the span. Thus the two graphs agree for
almost every $k$. The equivalence class is the same on all
good leaves.

Apply the same argument after fixed precompositions by graded
automorphisms sending $R$ to a countable dense family in
its full orbit. Choose one common differential $A_*$ of full
validity. For almost every $g$, $A(g)T$ and $A_*T$ belong
to the same orbit and are equivalent for every $T$ by
closedness. Precompose by the graded automorphism
of $A_*^{-1}$. The new blocks $B$ satisfy the linear conditions
\begin{equation}\label{mult:linear}
       P_i k B T\subset P_i k T
       \quad(T\in\mathcal R_i,\ \Pi_{R_i}|_{kT}\text{ invertible}).
\end{equation}
This holds first at simultaneously good $k$, then by closure.
Fix an index $i$ with two distinct graphs. A complex rank-one
matrix $z\otimes\ell$ in these conditions would put $P_i k z$ in every complexified good graph for
fixed $k$, since $\ell|_T$ is non-zero on a dense set by
irreducibility and analyticity. Thus $kz$ belongs for every
$k$ to the complexification of a fixed proper real subspace,
impossible by irreducibility applied to its real and imaginary
parts. Proposition~\ref{prin:liouville} gives affinity.
\end{proof}

\subsection{Projecting from a commuting face}

\begin{prop}\label{mult:wall}
Let $R=R_J\ne V$ be commuting of dimension at least two,
and suppose
\[
      \dim R_J-\dim R_{J\cap J'}\ge2
   \quad(J'=kJ,\ k\in M_*,\ R_{J'}\ne R_J).
\]
If $F$ is non-affine, for every unit $x\in E$ and every
non-zero loss $\xi\in\mathbb N J$ supported on all of $J$,
\begin{equation}\label{mult:fullsupport}
                   V_{\mu-\xi}=\mathfrak a_{-\xi}x ,
\end{equation}
with right hand side zero for a nonroot. In consequence
$F$ is affine if either
\begin{enumerate}
\item some positive root $\eta$ supported on $J$ has strictly
positive coefficients on every node in $J$ and
$2(\mu,\eta)>|\eta|^2$, or
\item there are active simple roots both in $J$ and outside it.
\end{enumerate}
In particular the first case applies to every proper
commuting active wall $R_\alpha$ with $q_\alpha\ge2$, where
the dimension condition holds automatically.
\end{prop}
\begin{proof}
The orbit of $R$ has representatives $R_{J'}$ as in the
statement. Projection of the connected orbit of $R_{J'}$
onto $R_J$ has rank at most $\dim R_{J\cap J'}$. Indeed in
the lowering chart all initial weight vectors with loss
outside $\mathbb N J$ already project to zero after lowering,
and the rank bound extends analytically. Thus distinct
representatives yield different connected orbits, with
\eqref{mult:rank}. At an active wall with $q_\alpha\ge2$
both $X_u E$ and $X_u^2 E$ for fixed unit $u$ have dimension
$m$ by \eqref{mult:string}, so the dimension bound is
automatic.

Choose a simple lowering outside $J$ acting non-trivially
on $R$ and denote its node by $\beta$. Such a choice exists
by generation. Take an active outside node if available. Put
\[
 \mathfrak v=\bigoplus_{\xi\in\mathbb N J}\mathfrak a_{-\beta-\xi},
 \qquad L=\bigoplus_{\xi\in\mathbb N J}V_{\mu-\beta-\xi},
 \qquad \mathcal X=\mathfrak v|_R .
\]
Internal root operators on $J$ preserve $R,L$ and normalise
$\mathfrak v$. In the chart after \eqref{mult:face}, the
projection to $R\oplus L$ gives precisely the graphs of
$\mathcal X$ on the good set. A product of two lowerings
outside $J$ cannot have the required loss, and every graph
occurs by exponentiation. There are at least two by choice
of $\beta$.

Suppose $F$ is non-affine. For every unit $x\in E$,
\eqref{mult:graphkernel} must fail at $x$. Indeed if it
held, so would its transports by neutral rotations and
exponentials of internal lowerings, which preserve $R$
and normalise $\mathfrak v$. Here $E$ is a line and
internal lowering words span $R$ by generation. This gives a basis,
and all other orbits follow by conjugation. Proposition~\ref{mult:projection}
would apply. Fix such an $x$ and write $\mathfrak b_x=\{Y\in\mathfrak v:YR\subset
\mathfrak v x\}$ and $\mathfrak b_0=\{Y\in\mathfrak v:YR=0\}$.
Both are sums of weight subspaces and are preserved under
commutation with internal raising operators, which kill $x$.
The orthogonal complement of $\mathfrak b_0$ in $\mathfrak v$
is also preserved since the lowerings normalise $\mathfrak b_0$.
Choose a unit $Y\in\mathfrak b_x\cap\mathfrak b_0^\perp$
of weight $-\gamma=-\beta-\xi_0$ minimising the sum of coefficients
of $\xi_0$. Then every internal raising operator commutes with
$Y$. In particular $(\gamma,\alpha)\le0$ for all $\alpha\in J$
by \eqref{mult:norm}.

Here and below take unit Frobenius norms for $Y$ and the
chosen lowerings $X$. Set $b=(\mu,\gamma)\ge0$. If $b=0$,
then $YE=0$ by \eqref{red:norm} and some $(\gamma,\alpha)<0$
for $\alpha\in J$. Otherwise $Y$ would also commute with
all internal simple lowerings by \eqref{mult:norm} and
would kill $R$.

Now take any full-support loss $\xi$ as in
\eqref{mult:fullsupport}, independently of $\xi_0$,
and $v\in V_{\mu-\xi}$.
Then $Y^{\mathsf T}v=0$ since $\xi-\gamma$ has a negative
coefficient outside $J$. By the definition of $\mathfrak b_x$
and projection to this weight, $Yv=Zx$ for some
$Z\in\mathfrak a_{-\gamma-\xi}$, allowing $Z=0$. Hence
\[
       (\mu-\xi,\gamma)v
               =Y^{\mathsf T}Yv=[Y^{\mathsf T},Z]x
                   \in\mathfrak a_{-\xi}x .
\]
The scalar is positive by full support and the preceding
strictness when $b=0$. The reverse inclusion is automatic.
This proves \eqref{mult:fullsupport}.

In case 1 take a lowering $X$ at $\eta$. By the string
formula $X^2x\ne0$. For every lowering $T$ at $2\eta$,
polarisation of \eqref{red:norm} gives
\[
 \langle X^2x,Tx\rangle
   =\langle Xx,[X^{\mathsf T},T]x\rangle
   =(\mu,\eta)\langle [X,X],T\rangle_{\rm Frob}=0 .
\]
This contradicts \eqref{mult:fullsupport} at $2\eta$,
including if $2\eta$ occurs.

In case 2 we have $b>0$ by the choice of $\beta$.
Let $X$ be a lowering at an active internal simple node
$\delta$, with $a=(\mu,\delta)>0$. As above $YXx=Zx$
with $Z$ of weight $-\gamma-\delta$. Apply $X^{\mathsf T}$
and $Y^{\mathsf T}$ in turn, using $[X^{\mathsf T},Y]=0$.
This gives
\[
 [X^{\mathsf T},Z]x=aYx,\qquad
 [Y^{\mathsf T},Z]x=(\mu-\delta,\gamma)Xx .
\]
The two root evaluation maps at $x$ are injective by
\eqref{red:norm}. Thus these are operator identities
after dropping $x$. Pair the first with $Y$ and the
second with $X$ to get
\[
 a=\langle Z,[X,Y]\rangle_{\rm Frob},\qquad
 (\mu-\delta,\gamma)=\langle Z,[Y,X]\rangle_{\rm Frob}.
\]
The left sides are positive and the right sides have
opposite signs. This gives the last contradiction.
\end{proof}

\begin{lem}\label{mult:proper}
Suppose $m=1$. At an active reduced wall with $R_\alpha\ne V$,
non-affinity implies
\[
   \dim U=q_\alpha=1,\qquad [R_\alpha,R_\alpha]=0 .
\]
If there is another active simple root, this $\alpha$ cannot
be fixed by $M_*$.
\end{lem}
\begin{proof}
Put $R=R_\alpha$, $q=q_\alpha$ and $p=\dim U$.
The two endpoints of the wall string are lines by reflection.
Each internal weight is between them, since the $\alpha$
lowerings commute. A fixed positive-degree homology class
of the algebra generated by $R$ under the compact group
generated, up to closure, by
\[
 \exp(X_u-X_u^{\mathsf T}),\quad \exp K_{uv},\quad
      M_\alpha,\quad -I
\]
suffices. In fact take a non-zero homogeneous part, necessarily
of even Carnot weight $n>0$, then its highest $H$ component.
Its weight is $n\mu-j\alpha$ with $j>0$, since the top line
alone has no chains of weight greater than one. The component
is killed by the raising operators on the wall by invariance
under $\exp(X_u-X_u^{\mathsf T})$, taking the highest resulting
weight in the infinitesimal equation. All other positive roots
increase the exposing value, hence kill the entire wall space.
The component is fixed by $M_\alpha$, which is precisely its
weight stabiliser in $M_*$ since $\mu$ is fixed. It survives
by the retraction after \eqref{mult:face}, and has positive
value on a derived direction exposing $R$, by trace zero and
properness. Thus the highest weight and growth criteria
Lemma~\ref{red:ray}, Proposition~\ref{red:test} apply.

Assume $[R,R]\ne0$. Let $x,x_-$ span the extreme lines.
Then $[x,x_-]\ne0$. Otherwise applying lowering words to
this equality gives $[R,x_-]=0$, since the lowerings kill
$x_-$ and their words on $x$ span $R$. Raising from the
other end would then give $[R,R]=0$.

For a unit $v\in U$ consider $i(X_v-X_v^{\mathsf T})$
on the complexification. It is conjugate to $H$ by the
complex $\mathfrak{sl}_2$ in this direction. Indeed the
two elements of $\mathfrak{sl}_2$ have eigenvalues
$\pm1$ in the standard plane, and the conjugation is
a product of elementary exponentials, hence acts on the
bracket as well. The extreme lines are therefore conjugate
lines $\mathbb C u,\mathbb C\bar u$ with $[u,\bar u]\ne0$.
When $p=1$ the compact group displayed above preserves
their real plane. On it a reflection fixes a vector
and an orientation preserving element fixes the non-zero
bracket. Lemma~\ref{red:euler} applies.

For $p\ge2$ let $K_0$ be the connected compact group
generated up to closure by the first two families in the
display. The second family acts transitively on the unit
sphere of $U$ by \eqref{mult:reduced}. In particular it
can reverse $v$ and interchange the two complex lines.
Decompose $R_\C$ orthogonally into irreducibles for $K_0$.
Since the extreme eigenspace is a line and the operator
is in the complexified Lie algebra, exactly one summand
contains $u$. It contains $\bar u$ as well, so equals
its conjugate by irreducibility. Thus it is the
complexification of an absolutely irreducible real
summand $L$ with $[L,L]\ne0$. The entire compact group
preserves $L$. Indeed $M_\alpha$ normalises $K_0$ and
sends the extreme line for $v$ to that for another unit
parameter, already in the same orbit.

If some element $k$ of this group has no fixed vector
on the generated algebra, this holds on a dense subset
of $K_0 k$ by analyticity. For any such element the
skew part of its action on $L$, viewed as a bivector by
the metric, is invariant under that element. Its bracket
therefore vanishes, and by continuity this holds on the
whole coset. But the real span on $L$ of $K_0$ is the
full endomorphism space. Indeed project orthogonally in
$L^{\dim L}$ onto the tuples $(B e_i)_i$ for $B$ in this
span and a fixed basis $(e_i)$. Each block of the
projection commutes with $K_0$ and is therefore scalar.
Every endomorphism applied simultaneously to all entries
preserves this space. Apply this to $(e_i)_i$ to get the
assertion. The skew parts on the coset thus span all
bivectors, a contradiction. Lemma~\ref{red:euler} again
gives the desired homology.

The wall is therefore commuting. Proposition~\ref{mult:wall}
gives $q=1$. Then $p=1$ since $v\mapsto X_vx$ is
injective and takes values in the bottom line. If $M_*$
fixes $\alpha$, there is just one orbit, and another active
simple root is excluded by the second case of that proposition.
\end{proof}

\subsection{Propagation to a multiple simple root}

\begin{prop}\label{mult:path}
\index{root!multiplicity}
Suppose $m=1$. If an active reduced simple root has proper
wall space and its connected component contains a simple
root of multiplicity at least two, then $F$ is affine.
\end{prop}
\begin{proof}
Suppose $F$ is non-affine and choose a shortest path
$\alpha_1,\ldots,\alpha_l$ from an active reduced node in
this component to a node of multiplicity $p\ge2$.
The component has at least two nodes by Lemma~\ref{mult:proper}
at the given proper wall. Every active node there has proper
wall space. Indeed a different active node gives an additional
weight, and in its absence a neighbouring inactive simple
lowering $Y$ gives $YXx=[Y,X]x\ne0$ on a top unit $x$,
by \eqref{mult:norm} and \eqref{mult:sl2} for the bracket
root. Thus $l\ge2$, and the first node has label
$q_{\alpha_1}=1$ with commuting wall. All later nodes are
inactive by shortest choice. Indeed, each intermediate node
has multiplicity one, so has no double root by generation
from the simple root spaces. The last node is reduced by
Lemma~\ref{common:edge}.

Apply Lemma~\ref{common:path} to $J=\{\alpha_1,\ldots,\alpha_l\}$.
The commuting face $R_J$ satisfies the dimension condition
in Proposition~\ref{mult:wall}, since a different translate
of $J$ omits a node. The root $\eta=\epsilon_1$ is supported
on all of $J$ and satisfies $2(\mu,\eta)>|\eta|^2$.
This contradicts non-affinity.
\end{proof}

\section{The rotations of a non-reduced wall}\label{mult:doublewall}
\index{root!non-reduced}\index{Clifford relations}

A double root introduces extra rotations which are invisible on the
highest line. We compute their action and use a homology class fixed by
the neutral group to exclude the remaining non-reduced case in this proof.

Fix a simple root $\alpha$ with $2\alpha$ present. Use
\eqref{mult:sl2} and let $Y_z$ be the lowerings for $2\alpha$
with $[Y_z^{\mathsf T},Y_z]=|z|^2 H/2$ on the parameter
space $Z_\alpha$. Put $p=\dim U$, $r=\dim Z_\alpha$,
$q=\mu(H)$. Thus $q$ is even by the long string. Set
\[
 [X_u^{\mathsf T},Y_z]=X_{J_z u},\qquad
 \langle [u,v]_0,z\rangle=\langle J_z u,v\rangle.
\]
Then
\begin{equation}\label{mult:clifford}
 J_z^{\mathsf T}=-J_z,\qquad J_z^2=-|z|^2I,\qquad
 [X_u,X_v]=4Y_{[u,v]_0}.
\end{equation}
Indeed the squared Frobenius norms at unit parameters have
ratio $4:1$ for short and long. Pairing with $X_v$ gives
skewness and the last equality. The transpose identity gives
$[Y_z^{\mathsf T},X_u]=X_{J_z u}^{\mathsf T}$ and
$[Y_z,X_u]=0$. Pairing
$[Y_z,[Y_z^{\mathsf T},X_u]]=|z|^2X_u$ with $X_u$ gives
the norm identity.

On a Euclidean space use $F_{uv}w=\langle u,w\rangle v-
\langle v,w\rangle u$ and on skew operators use the product
$(A,B)=\tfrac12\operatorname{tr}(A^{\mathsf T}B)$, so
$(A,F_{uv})=\langle Au,v\rangle$. Write $J_i$ for the
operators at an orthonormal basis of $Z_\alpha$.
The action $K_{uv}^U$ by commutator on the parameter space
is given by
\begin{equation}\label{mult:D}
 K_{uv}^U=-2\mathcal D(F_{uv}),\qquad
 \mathcal D(A)=A+\sum_i J_i A J_i^{\mathsf T}+\sum_i(J_i,A)J_i .
\end{equation}
In fact the difference of $[[X_u^{\mathsf T},X_v],X_w]$
and the expression with $v,w$ interchanged is
$4X_{J_{[v,w]_0}u}$. Relative to \eqref{mult:reduced}
the required additional action on $w$ is
$2(J_{[v,w]_0}u+J_{[w,u]_0}v-J_{[u,v]_0}w)$, by substitution
and the opposite symmetry argument there. This is
\eqref{mult:D}. In a reduced direction we use the same
notation with $r=0$ and $\mathcal D=I$.

\begin{lem}\label{mult:rotation}
For $r>0$ the possibilities for the image of the self-adjoint
map $\mathcal D$ are as follows, with eigenvalues in parentheses.
\[
\begin{array}{c|c|l}
 r&p&\operatorname{im}\mathcal D\\ \hline
 1&2d&\mathfrak{su}(d)\ (2)\ \oplus\ \mathbb R J_1\ (2+p/2)\\
 3&4d&\mathfrak{sp}(d)\ (4)\ \oplus\ \mathcal J\ (p/2)\\
 7&8 &\langle J_iJ_j:i<j\rangle\cong\mathfrak{so}(7)\ (4)
\end{array}
\]
Here $\mathcal J=\operatorname{span}\{J_i\}$, and
$\mathfrak{sp}(d)$ denotes skew quaternion-linear matrices.
For $r=3,7$ every action of $M_\alpha$ on $U$ is realised
by connected neutral rotations. For $r=1$ all unitary
actions occur in this way, and the only possible further
component consists of antiunitary matrices. Write $\chi$
for the character on the long root line when $r=1$.
\end{lem}
\begin{proof}
The $J_i$ anticommute. The image of $\mathcal D$ normalises
$\mathcal J$ by equivariance of \eqref{mult:clifford}, and
$\mathcal D(J_i)=(3-r+p/2)J_i$. For $r\ge2$ if this coefficient
is non-zero, $J_1J_2$ belongs to $\mathcal J$ and can be
chosen as $J_3$. A fourth unit could neither commute nor
anticommute consistently with this product. Hence $r=3$
and $p=4d$ by quaternionic lines. For $r=1$ one has simply
$p=2d$.

If the coefficient vanishes, $p=2r-6\ge r+1$ by orthogonality
of $u,J_1u,\ldots,J_ru$ for unit $u$. Products of subsets
of the first $r-1$ operators in fixed order are mutually
orthogonal in the matrix algebra. For a non-empty product of
even length conjugate by a participating unit, and for odd
length by the last unit, to see the trace is zero. Apply
this to the symmetric difference for inner products. Thus
$2^{r-1}\le(2r-6)^2$, impossible from $r=8$ onward by the
initial value and successive ratios. So $r=7$, $p=8$, and
the products span all endomorphisms.

The skew normaliser acts by skew operators on $\mathcal J$.
The $J_iJ_j/2$ give all elementary rotations there. The kernel
is the skew centraliser, namely $\mathfrak u(d)$ for $r=1$,
$\mathfrak{sp}(d)$ for $r=3$ and zero for $r=7$ by the spanning
result. Substitution in \eqref{mult:D} gives the table.
For $r=3$ the centraliser is orthogonal to $\mathcal J$ by
conjugation with a second unit. For $r=7$ the products
$J_iJ_j$ are orthogonal to $\mathcal J$ by the trace test,
and exactly two of the seven conjugations give a minus sign.
Thus the image is the entire skew normaliser.

For $r=3,7$ the product of all $J_i$ is scalar, in the latter
case by commutation and the product basis. Alternating it shows
that the parameter action on $Z_\alpha$ has determinant one.
Cancel this rotation using exponentials of $J_iJ_j$ on $U$.
The remaining orthogonal centraliser for $r=7$ consists of
$\pm I$, with $-I=\exp(\pi J_1J_2)$. For $r=3$ we obtain generators
by exponentiating $\mathfrak{sp}(d)$. Indeed multiply individual
coordinates by unit quaternions to make the first column
real, rotate it to the first coordinate, then continue on the
complement. For $r=1$ normalisation of $\mathbb R J_1$ gives
exactly the stated alternatives. In particular
\begin{equation}\label{mult:orientation}
 \det D=1\ (r=3,7),\qquad \det D=\chi^d\ (r=1)
\end{equation}
on the parameter actions $D$ of $M_\alpha$.
\end{proof}

\subsection{Neutral homology}

\begin{lem}\label{mult:neutral}
\index{homology!neutral part}
Let $\mathfrak r$ be the algebra generated by $R_\alpha$
for an active simple root. In Carnot degree $n$ and weight
$n\mu-j\alpha$ call $j$ the loss. For $0<\theta\le q/2$
take the derivation $D_\theta$ with eigenvalues
$n\theta-j$, so $D_\theta=H/2+(\theta-q/2)D_{\rm deg}$.
Write $P,L_0$ for its positive and zero spaces and $s=\dim P$.
At the maximum eigenvalue $\operatorname{tr}(D_\theta|_P)$
on the Chevalley--Eilenberg complex the homology is
\begin{equation}\label{mult:neutralformula}
 H_{s+i}(\mathfrak r)_{\max}
        =\Lambda^s P\otimes H_i(L_0).
\end{equation}
A non-zero $M_\alpha$-fixed class there of definite Carnot
weight and positive loss implies affinity.
\end{lem}
\begin{proof}
A chain of maximal value uses all positive and no negative
directions. The boundary terms from two positive inputs
duplicate a higher positive direction. Terms from one positive
and one neutral input give up to sign the trace on $P$ of
a nilpotent adjoint, hence vanish. The rest is the neutral
boundary up to sign, giving \eqref{mult:neutralformula}
equivariantly. The maximum is positive since it includes
the top. Thus $H$ has positive value there. Positive roots
on the root line increase $D_\theta$, the others increase
the exposing value of the wall, so they all kill the class.
It survives in full homology by retraction. Since $\mu$ is
fixed and the loss positive, the weight stabiliser in $M_*$
is $M_\alpha$. Apply Lemma~\ref{red:ray} and Proposition~\ref{red:test}.
\end{proof}

\begin{thm}\label{mult:simple}
Assume that $c\ge3$, $\mathcal A^0$ acts irreducibly,
$\mathfrak l$ has a non-zero symmetric element and $m=1$.
Nonaffinity requires either a split derived algebra
or exactly one positive restricted root, reduced and of
multiplicity greater than one.
\end{thm}
\begin{proof}
First suppose $\alpha$ is active and non-reduced. Then $q\ge4$.
Indeed $q$ is positive even. If $q=2$, for unit $u,z$ and
a top unit $x$ the two vectors $X_u^2x,Y_z x$ are on the
same bottom line. But their images under $X_u^{\mathsf T}$
are $2X_u x,X_{J_z u}x$, non-zero and perpendicular by
\eqref{mult:clifford}. For the orthonormal parameter basis
put $v=\sum_i X_i^2x$. This vector is non-zero, since for
unit $u$
\[
         \langle X_u^2x,v\rangle=2q(q+p+2r-2).
\]
Indeed take $u$ first in the basis. Its term is $2q(q-1)$.
For unit $w\perp u$, $X_u^{\mathsf T}X_w^2x=X_{K_{uw}^U w}x$
because the neutral skew operator kills $x$, and
$\langle u,K_{uw}^U w\rangle=2+4\sum_i\langle J_i u,w\rangle^2$
by \eqref{mult:D}.

Remove the sign on $x$ from the horizontal action of
$M_\alpha$, hence its $n$-th power in degree $n$.
The resulting action on $\mathfrak r$ factors through
the action on $U$ since lowering words generate and
\eqref{mult:clifford} also determines the long root.
By Lemma~\ref{mult:rotation} the only possible determinant
characters on invariant real spaces after this normalisation
are $1$, or $\chi$ if $r=1$. The vector $v$ is now fixed,
while $Y_z x$ for $r=1$ transforms by $\chi$.

In Lemma~\ref{mult:neutral} start with $\theta=2$.
The volume of $P$ has positive loss since the first lowering
is included. Write $N_+$ for its Carnot weight and $\delta$
for its normalised character. A neutral class of the same
character and parity suffices. For odd $N_+$ take $v$ if
$\delta=1$ and $Y_z x$ for non-zero $z$ if $\delta=\chi$.
Both have loss two and a non-zero horizontal vector cannot
be a boundary. For even $N_+$ and $\delta=1$ take the unit
in degree zero.

Suppose then $N_+$ is even and $\delta=\chi\ne1$, $r=1$.
Let $n_0$ be the largest ordinary degree represented in $P$.
It is at least two, since otherwise $N_+=1+p$ is odd.
The part $L'$ at degree $n_0$ and loss $2n_0-1$ is non-zero.
Indeed for $j<2n$ a unit lowering satisfies
\[
           |X_u a|^2=|X_u^{\mathsf T}a|^2+(nq-2j)|a|^2
\]
on the corresponding weight, so one can lower to the last
such loss. At $\theta'=2-1/n_0$ the neutral space is exactly
$L'$ and the positive space is $P\ominus L'$, by integrality
of $j$ and maximality of $n_0$. The neutral algebra is abelian,
as its brackets would have belonged to $P$ in degree $2n_0$.

On $L'$ the normalised central unitary circle has no fixed
vector since $-I_U$ acts by $(-1)^j$, here negative, by
counting lowering letters. Its generator is skew invertible,
so $\dim L'$ is even and the corresponding bivector is
non-zero. It has character $\chi$ by conjugation of the circle.
The new positive volume retains even Carnot weight and positive
loss. Take the unit or this neutral bivector according to
its normalised character. This proves affinity in the last
non-reduced case.

Each simple component contains an active node. If the
component contains a simple root of multiplicity greater
than one, Proposition~\ref{mult:path} forces the wall of an
active node there to be all of $V$. Then there is no other
active node, and no inactive neighbour by the two-lowering
argument of that proposition. This gives the single reduced
root alternative. Otherwise all simple spaces are lines.
Every skew neutral operator kills the top line and commutes
with the simple lowerings, hence vanishes. The derived
symmetric torus is then self-centralising in the derived
algebra, with real root decomposition. To see the semisimple
assertion explicitly, on the complexified derived algebra use
the Hilbert--Schmidt metric. The adjoint of $\operatorname{ad}X$
is $\operatorname{ad}X^*$ by transpose stability. Thus every ideal
has an invariant orthogonal complement. The algebra is a direct
sum of commuting minimal ideals, all simple by perfection.
The self-centralising derived symmetric torus is therefore
a split Cartan. The symmetric centre acts by scalars, so
the derived torus gives the same highest space.
\end{proof}
% One-dimensional highest space. This part includes arbitrary step.
\section{Determining the higher layers of a face}\label{split:current}

We first bound the weights in the layers generated by
a highest line and its lowerings. The following calculation works with
one additional generator and the relations at the bottom of
the grading. Only non-zero weights require a reflection
argument. For two families we also need the full layers,
which we identify by matrix brackets.

\subsection{The extra generator}

Here work over $\C$. Let $\mathfrak k$ be finite dimensional
semisimple with simple roots $\alpha_i$, $1\le i\le r$, and
simple lowerings $F_i$. Let $\mathfrak r$ be a graded Lie algebra
generated in degree one by a finite-dimensional irreducible $\mathfrak k$-module
with highest vector $x$ and weight $\mu$, with $\mathfrak k$
acting by derivations. Suppose
\[
  (\ad x)^{m_i} F_i x=0,\qquad
  a=2(\mu,\alpha_i)/m_i\quad\text{whenever }m_i>0 ,
\]
where $m_i$ is a positive integer at each marked node
$(\mu,\alpha_i)>0$, zero elsewhere, and $a$ is common.
We assume $a>0$ and $a\ge|\mu|^2$. Give pairs of degree and weight the
form and the basis
\[
    |(n,\nu)|^2=|\nu|^2+n^2(a-|\mu|^2),\qquad
    \beta_0=(1,\mu),\qquad \beta_i=(0,-\alpha_i).
\]
Put $A_{ij}=2(\beta_i,\beta_j)/|\beta_i|^2$. For $i>0$,
$A_{i0}$ is minus the $i$th label of $\mu$, and $A_{0i}=-m_i$.

Let $\mathfrak b$ have generators $e_i$ in multidegrees
$\beta_i$, now including $i=0$, with defining relations
\index{Serre relations}
\begin{equation}\label{split:serre}
                   (\ad e_i)^{1-A_{ij}} e_j=0\qquad(i\ne j).
\end{equation}
It maps onto $\mathfrak n_-(\mathfrak k)\ltimes\mathfrak r$
by $e_0\mapsto x$ and $e_i\mapsto F_i$ for $i>0$. Indeed
the new row gives the assumed relations and the new column
gives the strings on $x$. Write $\mathfrak u$ for the
positive-degree ideal of $\mathfrak b$. It is generated as a Lie
algebra by the lowering words on $e_0$, since the algebra
they generate is an ideal containing $e_0$.

\begin{lem}\label{split:root}
Among non-negative integer combinations of the $\beta_i$,
the multidegrees of positive norm occurring in $\mathfrak b$
are exactly those in the simple reflection orbits of the
$\beta_i$. Each has multiplicity one. In particular
\[
   \mathfrak u_{n,\nu}\ne0\quad\Longrightarrow\quad
      |\nu|^2+n^2(a-|\mu|^2)\le\max_i|\beta_i|^2 .
\]
Each $\mathfrak u_n$ is a finite-dimensional $\mathfrak k$-module,
and $\mathfrak u\to\mathfrak r$ is equivariant.
\end{lem}
\begin{proof}
For each $i$ let $h_i$ act on $e_j$ by $A_{ij}$. Define a
derivation $f_i$ into $\C h_i\ltimes\mathfrak b$ by
$f_i(e_j)=-\delta_{ij} h_i$. On $(\ad e_i)^b e_j$, $j\ne i$,
it gives $-b(A_{ij}+b-1)(\ad e_i)^{b-1}e_j$. For a relation
ending in $e_i$ the second bracket with $h_i$ vanishes,
and in the single bracket case $A_{ij}=A_{ji}=0$.
This proves well-definition.

On the ideal of words containing some letter other than
$e_i$, the operators $\ad e_i,f_i,\ad h_i$ form an
$\mathfrak{sl}_2$ triple. The first is locally nilpotent
by \eqref{split:serre} and the derivation rule, the second
by the count of $e_i$. The Weyl operator
$\exp(\ad e_i)\exp(-f_i)\exp(\ad e_i)$ reverses the $h_i$-weight,
leaving the other letter counts fixed. Thus reflection
preserves the occurring multidegrees and multiplicities if
we formally include their negatives to handle $e_i$ itself.
For a nonsimple occurring $\eta=\sum n_i\beta_i$ of positive
norm some $(\eta,\beta_i)>0$. Reflecting there lowers the sum
of counts and stays positive since another letter occurs.
Induction gives the first assertions.

The bound and discreteness give only finitely many weights
in each positive degree, and every multidegree is finite.
For $i>0$ take $\ad e_i,f_i,-\ad h_i$ as the lowerings,
raisings and coroots on $\mathfrak u$. The simple commutators
hold by construction. A Serre word in the raisings commutes
with every lowering by the same coroot calculation and kills
$e_0$. Being a derivation on $\mathfrak u$ it vanishes by
generation. The finite Serre presentation gives the action,
and commuting the raisings through lowering words also gives
equivariance of the surjection.
\end{proof}

\subsection{Two orthogonal models}

Let $A$ be a complex orthogonal space of dimension $M\ge3$.
Use orthonormal weight coordinates $\epsilon_i$ for
$\mathfrak k=\mathfrak{so}(A)$, $1\le i\le\lfloor M/2\rfloor$.
The roots $\Phi$ are the signed pairs
$\pm\epsilon_i\pm\epsilon_j$, $i<j$, together in odd
dimension with $\Sigma=\{\pm\epsilon_i\}$. This includes
$M=3,4$.

\begin{prop}\label{split:layers}
\index{matrix model}
For $\mu=\epsilon_1$ take $m_i=2$ on the marked nodes.
For $\mu=2\epsilon_1$ take $m_i=1$ there. In both cases
$a=|\mu|^2$. The positive-degree algebra $\mathfrak u$
has alternating layers $P,\mathfrak k,P,\mathfrak k,\ldots$,
where $P=A$ in the first case and $P=\sym^2_0 A$ in the
second. The brackets are the matrix brackets of
$\mathfrak{so}(A\oplus\C)$ or $\mathfrak{sl}(A)$,
respectively, adding degrees.
\end{prop}
\begin{proof}
In the first model $P$ consists of the off-diagonal blocks,
and in the second of the traceless self-adjoint matrices.
We have $[P,P]=\mathfrak k$ by matrix units and
$[\mathfrak k,P]=P$ by irreducibility. The models are
therefore generated in degree one. The new relations hold
by the first weight coordinate. For any marked node the
required vanishing bracket $(\ad x)^{m_i}F_i x$ would
have value two in $A$ or three in $\mathfrak k$, respectively.
Thus $\mathfrak u$ maps onto the corresponding model.

The non-zero weights of $\mathfrak u_n$ are precisely
\[
\begin{array}{c|cc}
     &n\text{ odd}&n\text{ even}\\\hline
 \epsilon_1&\Sigma&\Phi\\
 2\epsilon_1&\Phi\cup2\Sigma&\Phi .
\end{array}
\]
Indeed the extra reflection is
\[
        (n,\nu)\longmapsto
        (n-2(\nu,\mu)/|\mu|^2,s_\mu\nu).
\]
It flips the first coordinate, changing the degree by
twice that coordinate in absolute value for the first row
and by its absolute value for the second. The lists,
extended to all signed degrees, contain the simple
projections and are stable under this operation and
the finite Weyl group. Lemma~\ref{split:root} therefore
gives the upper bound with multiplicity one. The models
already have all the listed weights, by the weights of
$A$ and its exterior and symmetric squares.

The kernel consequently consists of trivial modules.
It is central since its bracket with $P$ lies again in
the kernel, and $P$ has no trivial quotient. If the
kernel first occurs at $n$, take an equivariant projection
onto one scalar direction there. Applying it to brackets
defines an invariant scalar alternating cocycle $c$ on
the model, supported on pairs with degrees summing to
$n$. It satisfies the cocycle identity by Jacobi since
all intermediate degrees are below $n$. It is non-zero
because brackets span that layer.

Write $B$ for the matrix trace pairing, nondegenerate
on both parts. If $P$ and $\mathfrak k$ have no common
constituent, $n$ must be even. In the only exception,
$M=3$ in the vector case, identify $P$ with
$\mathfrak{so}(A)$ by the volume form. Rescaling the
odd copy identifies all brackets with those in this
simple algebra since the map from its exterior square is
unique up to scalar. Use its trace form for $B$ in this
case and allow either parity.

On the pair $i,n-i$ the cocycle is $r_i B$ by
irreducibility, with $r_{n-i}=-r_i$. For $M=4$ on
even indices use one scalar per simple ideal. On
degrees $1,i,n-i-1$, invariance of $B$ and Jacobi give
\[
             r_{i+1}=r_i+r_1\qquad (1\le i\le n-2).
\]
Indeed the common trilinear form is $B([u,v],w)$,
non-zero for some triple, even when the even entry in
dimension four is restricted to either specified ideal,
since $[P,P]$ spans both. This proves the recurrence for
each choice at its even index. Thus $r_{n-1}=(n-1)r_1$
and skewness force zero, including when $n=2$. This
contradiction proves the proposition.
\end{proof}

For the real models of signature $(M-1,1)$ the same
bracket formulas apply. Every layer is real irreducible.
Only the adjoint layer at $M=4$ needs explanation. The
Hodge operator on two-forms commutes with the internal
Lie algebra and squares to $-I$. Its two conjugate
eigenspaces are the two nonisomorphic simple ideals in
the complex adjoint module. A non-zero real image must
contain both. Thus whenever the relations hold on the
complexification of a real quotient with the indicated
degree-one module, the quotient agrees with the matrix
model through its last non-zero layer. Indeed the graded
map is uniquely determined by the identification of the
generators, so respects the real forms.

\section{A single reduced positive root}\label{split:rankone}

We first treat the string generated by a single reduced root. The location
of its last non-zero bracket determines whether a three-chain suffices or
we need an additional commuting direction. The case of a one-dimensional
root space reduces to binary forms.

Throughout the rest of the proof the Carnot group has step
$c\ge3$, $\mathcal A^0$ acts irreducibly and the highest space
is a real line $\mathbb R x$ with $\|x\|=1$. In particular
$S=0$ by invariance and $[V,V_2]=V_3\ne0$.
In this section assume the only positive root is a reduced
root $\alpha$. Write $H$ for its coroot,
$Hx=qx$, and $X_u$ for the lowering operators parametrised
by the Euclidean space $U$ of dimension $p_\alpha$. In this
section set $p_0=p_\alpha$. We use the normalisation of
Lemma~\ref{mult:root}, in particular
\begin{align*}
 [H,X_u]&=-2X_u,\qquad [X_u,X_v]=0,\\
 [X_u^{\mathsf T},X_v]&=\langle u,v\rangle H+K_{uv},&
 [K_{uv},X_w]&=2\langle v,w\rangle X_u-2\langle u,w\rangle X_v .
\end{align*}
Here $K_{uv}$ is skew and kills $x$. The non-negative integer $q$
is positive, since otherwise all lowerings kill $x$. For unit
$u$ the string has
\[
       X_u^{\mathsf T}X_u^j x=j(q-j+1)X_u^{j-1}x .
\]
By commutativity and polarisation the pure powers span each level.
The bottom is a line by reflection of $H$, and $X_u^q x/q!$
has norm one. If $p_0\ge2$ it is constant on the connected unit
sphere, so $q$ is even.

We will use the highest vector test, Corollary~\ref{prin:highest},
with $\mathcal G=\mathcal A$. It suffices to find in real
homogeneous homology a common weight vector killed by the raising
operators and the skew neutral operators, of non-zero weight on
the symmetric part of $\mathfrak l$, fixed by every element of
$M_*$ stabilising its weight.
In rank one the symmetric Cartan consists of $H$ and scalars
since the neutral symmetric central directions are scalar by
irreducibility. The skew neutral operators exponentiate in $M_*$.
We also use the following elementary way of producing homology
classes. Let $D_{\rm gr}$ denote the grading derivation.
If a real diagonalisable derivation has no eigenvalue zero, the
wedge of a basis of its positive eigenspaces is the unique line
of largest eigenvalue in the whole exterior algebra. As the CE
boundary preserves eigenvalues, this line survives in homology.

\subsection{An Euler coefficient}

Write $P_{n,j}\subset V_n$ for the eigenspace with $H$-value
$nq-2j$, so $j$ counts the total loss from the highest line.
Every element of $M_*$ acts on $x$ by a sign and on the
lowerings by an orthogonal transformation of $U$. After removing
the sign by the scalar horizontal automorphism, these actions
factor through the compact image $C\subset O(U)$, since the
lowering words on $x$ generate $V$. The omitted sign acts to
power $n$ on ordinary degree $n$.

For a real representation $P$ of $C$ write
$\lambda_-(zP)=\sum_k(-z)^k\Lambda^kP$. Products denote tensor
products and $\langle\,\cdot\,\rangle_C$ takes invariant dimensions
coefficientwise on virtual representations.
\begin{lem}\label{split:euler}
\index{Euler test}
If
\[
   \left\langle\lambda_-(bU)
          \prod_{n,j}\lambda_-(a^n b^j P_{n,j})\right\rangle_C
\]
has a non-zero coefficient at $a^n b^l$ with $n$ even and
$nq-2l>0$, affinity follows. In particular it suffices to have
a non-zero $C$-fixed vector in an actual Lie layer $P_{n,j}$
with $n$ even and $nq-2j>0$.
\end{lem}

\begin{proof}
The product excluding $\lambda_-(bU)$ is the Euler sum of CE
chains and hence of homology. On each homology module $P$ in
degree $n$ take the complex $P\otimes\Lambda^k U$ with differential
$\sum X_i\iota_i$ for an orthonormal basis of $U$, where
$X_i$ abbreviates the corresponding lowering and $\iota_i$
contraction. Its square is zero. At total loss $l$ the loss
in $P$ is $l-k$. The adjoint is
$\sum X_i^{\mathsf T}\varepsilon_i$ with $\varepsilon_i$
exterior multiplication, by the transpose-compatible metric
on homology. Both operators preserve the invariants. There
the Laplacian equals
\[
        \sum_i X_i X_i^{\mathsf T}
              + k(nq-2l+2k) I+2k(p_0-k)I .
\]
Indeed the extra term before restriction is
$\sum_{ij}[X_j^{\mathsf T},X_i]\varepsilon_j\iota_i$.
On a fixed vector the action of $K_{ji}$ on $P$ can be
replaced by minus its exterior action
$-2(\varepsilon_j\iota_i-\varepsilon_i\iota_j)$, before
applying $\varepsilon_j\iota_i$. Each pair with $j$ present
and $i$ absent contributes two. Thus positive exterior degrees
give no homology at the indicated weight. Degree zero supplies
exactly the fixed vectors killed by all raisings. A non-zero
Euler coefficient forces one in some CE degree, and the even
ordinary degree restores invariance under the full $M_*$.
This proves the first assertion.

For the second, split off the fixed line and an invariant
complement. The even part in $a$ after averaging is then
$(1-a^n b^j)G$ with $G$ of constant coefficient one. Give a
monomial $a^r b^s$ value $rq-2s$. Terms of greatest value in
$G$ have value at least zero. Multiplying them by $-a^n b^j$
gives distinct terms of strictly higher value which cannot
cancel. This proves the assertion.
\end{proof}

\subsection{The end of the bracket string}

Put $y_k(u)=(\operatorname{ad}x)^k X_u x$. For the rest of
this section let $m$ denote the last index with $y_m\ne0$. All the maps through index $m$
are injective, since the $K_{uv}$ generate rotations on $U$
and fix $x$, or simply because $\dim U=1$.

\begin{lem}\label{split:chain}
\index{bracket string}\index{cycle!three-chain}
If $m\ge2$ and $mq>2$, affinity follows. The same holds for
$m=2,q=1$ in step three.
\end{lem}
\begin{proof}
With $u_i$ an orthonormal basis of $U$, use the chain
\[
             \sum_i x\wedge y_{m-1}(u_i)\wedge y_m(u_i).
\]
Its three degrees are distinct, and injectivity shows that
it is non-zero. Its total degree $2m+2$ is even and its loss
is two. The two $U$ factors are paired orthogonally so the
chain is fixed by $M_*$. All raisings kill it, since they
send $X_u x$ into the line of $x$ and hence kill $y_k(u)$
when $k\ge1$. Its boundary is up to sign $x\wedge b'$ with
$b'=\sum_i[y_{m-1}(u_i),y_m(u_i)]$. If $b'=0$ it represents
a non-zero class since a four-chain cannot have loss two.
Indeed only the line of $x$ has loss zero in the whole algebra.
The weight $(2m+2)q-4$ is positive. This covers the stated
step-three exception. Otherwise
\[
 b'=\left[x,\sum_i[y_{m-2}(u_i),y_m(u_i)]\right]
\]
by Jacobi and $y_{m+1}=0$. The inner sum is a non-zero fixed
vector of degree $2m$ and weight $2mq-4>0$. Apply
Lemma~\ref{split:euler}.
\end{proof}

\begin{prop}\label{split:q2}
For $q=2$ every global bilipschitz self-map is affine.
\end{prop}
\begin{proof}
The first layer has the orthogonal decomposition
$\mathbb R a\oplus U\oplus\mathbb R b$, with $a=x$, $b$
the bottom unit vector and $U$ identified by
$X_u a=\sqrt2\,u$. The string and polarisation give
$X_u w=\sqrt2\langle u,w\rangle b$ on $U$, $X_u b=0$.
This also holds for $\dim U=1$ by choosing the bottom sign.
If $m=0$, differentiating $[a,X_u a]=0$ and separating the
symmetric and alternating parts gives $[U,U]=[a,b]=0$.
Reflection gives $[b,U]=0$, impossible. By
Lemma~\ref{split:chain} it remains to consider $m=1$.

Use now the symmetric form $B$ making $a,b$ null with
$B(a,b)=-1$ and retaining the Euclidean form on $U$ orthogonal
to both. The lowerings and raisings preserve $B$ infinitesimally.
They and their commutators generate $\mathfrak{so}(B)$
by the explicit formulas. Write $A=V$ and $M=p_0+2$.
Use a complex Cartan with first coordinate read by $H/2$,
so the highest weight is $\epsilon_1$. Each simple lowering
at a marked node takes $a$ into $U_\C$. Thus $m=1$ gives
the vector relations of Proposition~\ref{split:layers},
since $(\ad a)^2 U=0$. The algebra agrees through its
last layer with that model. After removal of the horizontal sign, $M_*$ fixes $a,b$
and acts orthogonally on $U$. These transformations act by
conjugation on the model, hence agree on every layer by
generation. All $H/2$-values are at most one. The top
spaces are respectively $\R a$ and $a\wedge U$.

If the step is at least four use $D=H/2-2D_{\rm gr}/9$.
There are no neutral directions. Its positive space consists
of the four top parts $\mathbb R,U,\mathbb R,U$ in degrees
one through four. Its top wedge has degree $4+6p_0$ and
$H/2$-value $2+2p_0$. The sign exponent is even and the
two copies of $U$ give the square of a determinant. All
raising operators increase $D$ and hence kill this highest
invariant class.

In step three the actual layers are $V,\Lambda^2 V,V$.
Their modules in order of increasing loss, starting at losses
$0,1,2$ respectively, are
\[
  (1,U,1),\qquad (U,1+\Lambda^2U,U),\qquad (1,U,1).
\]
For explicit verification of the Euler test, put $e_j=\Lambda^j U$
and $B_2=1+e_2$. In degree six and loss four, multiplication
of the exterior factors including $\lambda_-(bU)$ gives before
averaging
\[
 \begin{split}
 &e_3U+e_2^2+U^2+e_2+U^2 B_2+e_2\\
 &\hspace{8mm}{}-\big(e_2 B_2+U^2+U^2+B_2+U^2e_2+e_3 U\big)=-1 .
 \end{split}
\]
Here powers are tensor powers. The weight $12-8$ is positive,
so Lemma~\ref{split:euler} finishes this case.
\end{proof}

\subsection{The quartic string}

\begin{lem}\label{split:quartic}
\index{quartic string}
Suppose $q=4$ and $[x,X_u x]=0$ for every $u$. Then
every global bilipschitz self-map is affine.
\end{lem}
\begin{proof}
Use a real space $A=\mathbb R a\oplus U\oplus\mathbb R b$
with $a,b$ null, pairing $-1$ with each other and orthogonal
to the Euclidean $U$. Use the vector model with
$X_u a=\sqrt2\,u$, $X_u w=\sqrt2\langle u,w\rangle b$
for $w\in U$, and $X_u b=0$. The horizontal representation
identifies with the subspace generated by $x=a^2$ in
$\operatorname{Sym}^2 A$. Indeed take also the Euclidean
metric with $a,b$ orthonormal. The operators on this
symmetric power satisfy the reduced commutator formulas,
with the same value four on the top unit. The raisings
and $K_{uv}$ kill that unit. Commuting transposes through
lowering words determines all their inner products
recursively, since the commutators with lowerings shorten
the words. Hence both spaces have identical Gram matrices.
These operators generate $\mathfrak{so}(A)$ as in the
vector case, so the generated space is the irreducible
traceless part $P$.

Choose the complex Cartan as in the vector case. The weight
of $a^2$ is $2\epsilon_1$ and the simple lowerings at marked
nodes take it to the first lowered level. The commutations
therefore give the second model of Proposition~\ref{split:layers}
through its last layer. After removal of the horizontal
sign, the compact chamber group acts by conjugation by the
orthogonal changes of $U$ fixing $a,b$, by generation
from the top line.

Put $s=c+1$. The matrix bracket on inputs of total degree
$s$, zero on other pairs, is a closed two-form $R$ with
values in the omitted layer as a trivial coefficient space,
by Jacobi. Let $R_+$ be its projection to the highest
$H/2$-space, of value $k=1$ for even $s$ and $k=2$ for
odd $s$. Pair two copies to form
$\langle R_+\wedge R_+\rangle$, using a positive metric
invariant under the compact group. The resulting closed
form is fixed by that group, including the horizontal
sign since the degree is $2s$.

Write $v\odot w$ and $v\wedge w$ for the sum and
difference of $v\otimes w^\flat$ and $w\otimes v^\flat$
in the null metric. Up to scaling take $x=a\odot a$ and
$y=a\odot u$ for a unit $u\in U$. Use the following
two matrices in degree $c$.
\[
 \begin{array}{c|cc}
     &z_1&z_2\\\hline
 s\text{ even}& b\odot u&u\odot u-(2/M)I\\
 s\text{ odd}& a\wedge b&a\wedge u
 \end{array}
 \qquad M=\dim A .
\]
The chain $x\wedge y\wedge z_1\wedge z_2$ is closed by
$[x,y]=0$ and truncation. In the matrix model $[x,z_2]=0$
and $[x,z_1],[y,z_2]$ are non-zero multiples of $a\wedge u$
in the first row and of $a\odot a$ in the second.
Thus the form pairs non-trivially with the chain. It is
supported on $H/2$-value $2k$ and kills lowering images
since the bracket is equivariant and no lowering has
image in the top space. The representing vector for this
functional in the transpose-compatible homology metric
therefore gives a highest invariant class of positive
value, proving affinity.
\end{proof}

\subsection{An enlarged commuting subspace}

\begin{lem}\label{split:enlarged}
\index{commuting subspace}
Suppose $q\ge6$, $p_0\ge2$ and $[x,X_u x]=0$ for every $u$.
Then every global bilipschitz self-map is affine.
\end{lem}
\begin{proof}
Put $y_u=X_u x$ and $l_{uv}=X_u X_v x$. Differentiating the
assumed bracket by $X_v$ and separating symmetric and skew parts
gives $[x,l_{uv}]=[y_u,y_v]=0$. The $l_{uv}$ realise
$L=\operatorname{Sym}^2 U$ injectively. Indeed
\[
 X_a^{\mathsf T}l_{uv}=(q-2)
     (\langle a,u\rangle y_v+\langle a,v\rangle y_u)
                         +2\langle u,v\rangle y_a .
\]
A symmetric relation matrix $C'$ would satisfy
$(q-2)C'+\operatorname{tr}(C')I=0$, which implies $C'=0$.

For an orthonormal basis $e_i$ set $l_0=\sum_i l_{e_i e_i}$,
$w_u=[y_u,l_0]$. All raisings kill $w_u$ by the commutations
above. The sum $w=\sum_i X_{e_i}w_{e_i}$ is $M_*$-fixed
and satisfies
\[
             X_a^{\mathsf T}w=(2q-6+2(p_0-1)) w_a .
\]
Indeed $H w_u=(2q-6)w_u$ and $K_{a e_i}$ acts on the subscript
of $w_u$ as on $U$. If $w\ne0$, its degree is two and its
$H$-value $2q-8$ is positive, so Lemma~\ref{split:euler}
suffices. Otherwise every $w_u$ vanishes. Thus with
$B=\mathbb R x\oplus y_U$ the space
\[
                 R=B\oplus\mathbb R l_0
\]
is commuting. It is proper since $L/\mathbb R l_0\ne0$.
It is preserved by the neutral and positive operators
and by $M_*$. As in Lemma~\ref{red:orbit}, the orbit
$\mathcal R=\mathcal A R=\mathcal A^0R$ is compact. Indeed
the non-negative operators together with the skew algebra
span the Lie algebra, so the compact orbit is open as well
as closed in the connected orbit.

Put $n=\dim R$. Let $P$ keep the first two levels $B$ and
the third modulo $l_0$, dropping all lower ones. Also let
$P_B$ project to $B$ alone. The plane $R_z=\exp(X_z)R$
projects under $P$ to the graph over $B$ of
\[
          sx+y_u\longmapsto
           l_{zu}-\tfrac12 s l_{zz}\pmod{\mathbb R l_0} .
\]
The three retained terms before taking the quotient follow
by expanding the exponential on $x,y_u,l_0$. Thus the
projected rank is $n-1$, and the graph determines all of
$z$, continuously on this family. Indeed the restriction
to $y_U$ is linear in $z$ with zero kernel, since a non-zero
$z\otimes z$ cannot be a multiple of the identity.

For each fixed $T\in\mathcal R$ almost every
$k\in\mathcal A^0$ sends $T$ to some $R_z$. To see this,
write $P_B(gx)=a(g)x+y_{b(g)}$. Near identity the local
factorisation into negative, neutral and positive operators
gives $gR=R_{b(g)/a(g)}$. The containment
$\exp(-X_{b(g)/a(g)})gR\subset R$ becomes analytic after
clearing denominators by nilpotence. It holds throughout
$a(g)\ne0$ in the connected group. Apply this to $g=kh$
for $T=hR$, using analyticity and $a(1)=1$.

Restrict $F$ to a good left coset of $\exp R$, identified
with $\mathbb R^n$, and write $u'$ for the horizontal
projection of the restriction. On almost every coset the
ambient differential exists at almost every point and
$T=\operatorname{im}du'$ lies in $\mathcal R$. Fix such
a coset. By Fubini, for almost every $k$ the differential
image of $P k u'$ has rank $n-1$ and determines $T$ almost
everywhere by the preceding graph calculation. This recovery
is Borel. Indeed the graph gives $z$ continuously on its image,
and then $T=k^{-1}R_z$. The image is Borel since the parameter
space is a countable union of compact sets. Thus any bounded Borel
function of $T$ can be read on the projected planes, extending it
by zero elsewhere. For a volume $\omega$ of $B$ put
$\Theta_k=(P_B k)^*\omega$. By
Lemma~\ref{mult:leaf} applied to $P k u'$,
\[
                  d\big(\phi(T)(u')^*\Theta_k\big)=0
\]
for every bounded Borel $\phi$. For fixed $\phi$ this extends
to every $k\in\mathcal A^0$ by continuity in the form.

For every $T\in\mathcal R$ the restrictions of the $\Theta_k$
span $\Lambda^{n-1}T^*$. At $R$ take $k=\exp(X_a^{\mathsf T})$.
The kernel of the non-zero restricted form is spanned by
\[
           k^{-1}l_0
          =l_0-2(q-2+p_0)y_a+q(q-2+p_0)|a|^2 x .
\]
These vectors span $R$ as $a$ varies, proving the assertion
by contraction with a volume. Transport by the group gives
it at every plane. Express any constant $(n-1)$-form restricted
to $T$ in local bases of such restrictions. A finite partition
of unity on the compact orbit gives bounded coefficients
depending on $T$, which can be included in the weight $\phi$.
Thus closedness holds with every constant form. By the second
part of Lemma~\ref{mult:leaf} every such $\phi(T)$ is constant
almost everywhere. Applying this to the entries of the
orthogonal projection gives constancy of $T$ on the leaf.

Any two good leaves give the same plane. Indeed vanishing
transverse derivative puts the first image in its affine
plane, and horizontality puts the entire image in a translate
of the corresponding abelian subgroup. The image fills this
coset by properness and invariance of domain. Now apply
Lemma~\ref{prin:parallel}.

Repeat after precomposition on a countable dense family of
orbit planes. For each of these planes its image under the
horizontal block is almost everywhere constant. The span and the
intersection of the planes in $\mathcal R$ are invariant under the
irreducible group $\mathcal A^0$, and $R$ is non-zero and proper.
Thus the planes span $V$ and have zero intersection.
Proposition~\ref{prin:gauss} gives affinity.
\end{proof}

\subsection{Binary forms}

\begin{prop}\label{split:one}
If the only positive restricted root is reduced and the
highest space is a line, every global bilipschitz self-map
is affine.
\end{prop}
\begin{proof}
For $q>2$ and some $[x,X_u x]\ne0$ take
\[
           w=\left[x,\sum_i X_{u_i}^2 x\right]\in P_{2,2}.
\]
It is fixed under $M_*$. Commuting $X_u^{\mathsf T}$ through
the two lowerings gives
$X_u^{\mathsf T}w=2(q-2+p_0)[x,X_u x]$, so that
Lemma~\ref{split:euler} applies. The cases $q=2,4$ now follow
from Proposition~\ref{split:q2} and Lemma~\ref{split:quartic}.
For $p_0\ge2$ the remaining case is Lemma~\ref{split:enlarged}
since $q$ is even.

Let $p_0=1$, and write $F$ for the lowering and $x_i=F^i x$
for $0\le i\le q$. The horizontal representation is the single
$\mathfrak{sl}_2$ string $L_q$. At $q=1$ the first two
generators are $x,y=Fx$. In degree three $[x,[x,y]]$ and
its lowering span, so $m=2$ if the step is three. If the step
is at least four the fourth layer is spanned by
\[
             [x,[x,[x,y]]],\qquad [y,[x,[x,y]]],
                              \qquad [y,[y,[x,y]]]
\]
by Jacobi. Lowering the first gives twice the middle and
lowering the middle gives the last. Hence $m\ge3$ in this
case. Lemma~\ref{split:chain} suffices, and $q=2$ was treated
above.

For $q\ge3$ the second layer is a quotient of
\[
              \Lambda^2 L_q=\bigoplus_{\substack{1\le k\le q\\
                                       k\ {\rm odd}}} L_{2q-2k}.
\]
Indeed the count of pairs $i<j$ with $i+j=k$ for
$0\le k\le q$ is $\lfloor(k+1)/2\rfloor$. Its successive
differences count the new highest lines. Elements of
$M_*$ send $x$ to $\pm x$ and conjugate $F$ to $\pm F$.
Thus every even loss in even degree is fixed. A surviving
summand with $k\le q-2$ would have the even loss $k+1<q$,
giving the conclusion by Lemma~\ref{split:euler}.
For odd $q$ this leaves only the alternating line. Its form
is nondegenerate by irreducibility. For every $v\ne0$, its
symplectic orthogonal contains a pair with non-zero pairing
since $q+1\ge4$. Jacobi would then give $[v,V_2]=0$, impossible.

For the remaining even $q\ge6$ we are left with $V_2=L_2$, the adjoint
module. The invariant symmetric form $B$ on $L_q$ has only
antidiagonal entries $B(x_i,x_{q-i})=(-1)^i$ by the string
formula. By multiplicity one, pairing the bracket against
$A\in\mathfrak{sl}_2$ gives $B(Ax_i,x_j)$ up to a common
non-zero factor. Indeed this is a non-zero equivariant alternating
map into the dual adjoint module. Evaluating at $F,H,F^{\mathsf T}$
shows that the non-zero pairs are exactly
\[
             i\ne j,\qquad i+j\in\{q-1,q,q+1\}.
\]
Pair $q-2$ with $1,2,3$ to obtain three vectors
spanning $V_2$ as brackets of elements commuting with $x$.
This contradicts $S=0$ by Jacobi.

\end{proof}

\section{Split algebras of higher rank}\label{split:higher}

There remain split algebras with at least two simple roots. We restrict to
smaller diagrams until only five configurations require a calculation.
Each supplies a homology class incompatible with the failure of affinity.

Assume throughout this section that $\mathcal A^0$ acts
irreducibly, that $E=\mathbb R x$ is a line and that
$\mathfrak l$ is split of rank at least two. We argue under
the assumption of non-affinity. Write $F_\alpha$ for a non-zero
lowering at each simple root $\alpha$. The skew neutral
algebra $\mathfrak m$ acts trivially on the highest line
and on every simple root space by skewness, hence vanishes
by generation. The complexification of $V$ is irreducible
by complete reducibility and generation from the highest line.
The same reasoning applies to each face $R_J$ of
\eqref{mult:face} for the semisimple algebra of the subdiagram
$J$. Its highest labels are the restrictions of
$q_\alpha=2(\mu,\alpha)/|\alpha|^2$. Call a node with
$q_\alpha>0$ marked.

\subsection{Two tests on a face}

Write $\mathfrak r$ for the graded algebra generated by
$R_J$ and $\mu_J$ for the internal highest weight, obtained
by restriction to the coroots in $J$. In ordinary degree $n$
a weight on its chains has the form
\[
           n\mu-\xi,\qquad
           \xi=\sum_{\alpha\in J}t_\alpha\alpha,\quad
           t_\alpha\in\mathbb N .
\]
Here ordinary degree counts the sum of the layer indices.
On the internal Cartan the label vector is
$nq_J-A_J t$, with $(A_J)_{\alpha\delta}
=2(\alpha,\delta)/|\alpha|^2$. The loss $\xi$ is determined
by this restriction since the internal Cartan matrix is
invertible.

\begin{lem}\label{split:sign}
Suppose $\mathfrak r$ has a non-zero homogeneous real homology
class of positive homological degree and weight $n\mu-\xi$,
killed by all internal raisings.
Suppose $n$ and all $t_\alpha$ are even, each $t_\alpha>0$
on $J$, and each element of $M_*$ preserving $\xi$ fixes
$J$ pointwise. Then non-affinity requires $R_J=V$ and
$nq_J-A_Jt=0$.
\end{lem}
\begin{proof}
The graded retraction following \eqref{mult:face} makes the
class survive in the whole algebra. Each positive root outside
the subsystem raises the value on an exposing Cartan element
beyond the maximum in degree $n$, hence kills the class.
For a proper face this maximum is positive on the exposing
element taken in $\mathfrak l$, by trace zero and a nonconstant
spectrum in degree one.

Every element of $M_*$ preserves $\mu$ and permutes the
simple roots. If it fixes $\xi$, it acts on $x$ and each
$F_\alpha$ for $\alpha\in J$ by signs. Every chain in the
indicated weight is spanned by expressions built from $n$
copies of $x$ with $t_\alpha$ applications of $F_\alpha$,
by generation and the weight decomposition. Thus the product
of signs is one. Elements changing $\xi$ give coefficient
zero by orthogonality. Lemma~\ref{red:ray} and
Proposition~\ref{red:test} give affinity whenever the weight
is non-zero on the Cartan in $\mathfrak l$.
\end{proof}

We will use \eqref{mult:fullsupport} for commuting faces
of dimension at least two satisfying the dimension condition
in Proposition~\ref{mult:wall}. Such a face is proper since
$c\ge3$. Thus a non-zero loss supported on the whole face
must be a root whenever its weight space is non-zero.

\subsection{The marked subdiagrams}

All active walls are proper. Otherwise every weight would be
in one string, so the other simple lowerings would vanish on
$V$. By Lemma~\ref{mult:proper} every marking is one and
\[
                [x,F_\alpha x]=0\qquad(\alpha\text{ marked}).
\]
Suppose two marked nodes $\alpha,\delta$ are nonadjacent.
Their face is the tensor product of two standard planes.
Take both root squares two, as we may on this disconnected
diagram. The commutations give $m_i=1$ on marked nodes,
$a=2$ and $|\mu_J|^2=1$. By Lemma~\ref{split:root}
the second layer vanishes. A distinct transport retains
at most one of the nodes and thus at most two of the four
dimensions in the intersection. This contradicts
\eqref{mult:fullsupport} with $\xi=\alpha+\delta$, using
$F_\alpha F_\delta x\ne0$.

Each simple component has a marking. Hence the diagram is
connected, and its marked nodes consist of one node or two
neighbours since the diagram is a tree. In the latter case
Lemma~\ref{mult:proper} forces an interchange by $M_*$.
Thus they have equal length and their edge is simple.

\begin{prop}\label{split:five}
\index{marked diagram}
There exists a face whose diagram, marked highest weight and
first two layers are among the following. Entries describe
complexified modules. The double edge is on the right in
$B_3,C_3$, and the short node is first in $G_2$.
\[
\begin{array}{c|c|c|c|c}
 J&q_J&R_J&\mathfrak r_2&(\dim R_J,\dim\mathfrak r_2)\\ \hline
 A_2&11&\mathrm{ad}&\mathrm{ad}&(8,8)\\
 B_3&001&\mathrm{Spin}&L_{\omega_1}&(8,7)\\
 C_3&010&L_{\omega_2}&\mathrm{ad}&(14,21)\\
 G_2&10&L_{\omega_1}&L_{\omega_1}&(7,7)\\
 G_2&01&\mathrm{ad}&\mathrm{ad}&(14,14)
\end{array}
\]
In each case the bracket is unique up to identification of
the second layer.
\end{prop}
\begin{proof}
Apply Lemma~\ref{split:root} with $m_i=1$ on marked nodes,
normalising long roots to square two. A face commutes if
$4(a-|\mu_J|^2)>2$. This includes the standard module of
$A_s$ and its dual, the middle of $A_3$, and the vector
modules of $B_s,D_s$. In these cases $a=2$ and the weight
squares are $s/(s+1)$ for the standard and dual, one for
the others.

With two markings choose their $A_2$. With one marking the
following gives the choice or a contradiction, using the
finite Dynkin list. For a commuting face we apply
\eqref{mult:fullsupport} to the difference between the
highest and lowest internal weights. This is the actual loss
by restriction, and a root supported on $J$ would be an
internal root. We bound the intersection dimension by deleting
any one node, since a distinct transport must miss one.

If the marking has two simple incident edges, take the
three-node path with middle marking. This gives
$\Lambda^2\mathbb C^4$ of type $A_3$. The loss $(1,2,1)$
in simple roots is not a root, and deletion leaves dimension
at most three out of six. If the mark is incident to a double
edge at its long end, use the $B_2$ vector module of dimension
five. The loss
$2\epsilon_1$ is not a root and deletion leaves at most two
dimensions. Both cases are impossible. A short marking at
a double edge with a second neighbour gives the $C_3$ row.

At a marked end a triple edge gives $G_2$. An immediate
double edge with the marking short gives the $B_3$ spin row
if the rank is at least three, and the symplectic standard
module in rank two. Otherwise follow the simple edges to the
first branch, double edge or other end. A full path of type
$A$ gives the standard module or its dual, impossible on
the whole group. At a branch
adjoin the first node in each of the two new directions.
This gives a vector end of $D_s$, $s\ge4$, choosing that
numbering also for $D_4$. At a double edge adjoin the opposite
node, giving the vector end of $B_s$ if the initial roots are
long, or the symplectic standard module of $C_s$ if short.
Both orthogonal vector cases commute. Their losses $2\epsilon_1$ have simple
coefficients $(2,\ldots,2,1,1)$ in $D_s$ and $(2,\ldots,2)$
in $B_s$, neither a root. Deletion leaves dimension at most
$s$ out of $2s$ or $2s+1$, since the marked component is
then at most an $A_{s-1}$ path marked at the end. This
excludes both cases.

The symplectic standard module has $a=1$ and
$|\mu_J|^2=1/2$. Only the zero weight with multiplicity
at most one can occur in degree two by Lemma~\ref{split:root},
and the third layer vanishes. If the bracket is non-zero
its form is symplectic by irreducibility. Thus this cannot be
the whole diagram. The only proper possibility in the list
is $C_3$ at the short end of $F_4$. If commuting, take the
exterior square of the inverse symplectic bivector, a non-zero
invariant chain in degree four. Otherwise take the full
volume of the seven-dimensional Heisenberg algebra, of
ordinary degree eight. Both survive, by zero boundary in
the first case and unimodularity in the second. Their losses
are respectively $(4,4,2)$ and $(8,8,4)$ since the standard
highest weight is $(1,1,1/2)$ in simple roots. Lemma~\ref{split:sign}
applies, since $C_3$ has no non-trivial diagram symmetries.

For $A_2,C_3,G_2$ the weight $\mu_J$ is, respectively,
the highest root, the highest short root, and the highest
short or long root according to the marking. Directly
$a=|\mu_J|^2$. The extra reflection sends
\[
       (j,\nu)\longmapsto
          (j-2(\nu,\mu_J)/|\mu_J|^2,s_{\mu_J}\nu).
\]
Thus all non-zero projections are finite roots, of
multiplicity one by Lemma~\ref{split:root}. In the
highest-short-root cases a long root can occur only
in even degree for $C_3$ and in degrees divisible by
three for $G_2$, since the degree change is divisible by
that number. Reflecting $(0,-\mu_J)$ gives $(2,\mu_J)$.
For $C_3$, reflecting $(0,-2\epsilon_1)$ also gives
$(2,2\epsilon_2)$ since $\mu_J=\epsilon_1+\epsilon_2$.
Thus in degree two the indicated irreducible occurs and
uses all possible non-zero weights. For the short $G_2$
module these are the six short roots.

There is no extra trivial summand there. Indeed
$\mathfrak u_1$ is the irreducible generated from the
highest line by complete reducibility, and has no
invariant alternating form. For the adjoint modules use
the Killing form and Schur's lemma. For $C_3$ the
primitive exterior square inherits a non-zero symmetric
form from the symplectic form. The remaining module has
odd dimension seven. Thus $\Lambda^2\mathfrak u_1$
has no trivial quotient.

In the spin row $\mu_J$ is the half
sum of the three coordinate vectors, $a=1$ and
$|\mu_J|^2=3/4$. Thus degree three is absent. In degree
two only integral weights of square at most one can occur,
each at most once by positive norm of the multidegree.
Reflecting the finite root $-\epsilon_1-\epsilon_2$ at
$\beta_0$ gives $(2,\epsilon_3)$. Therefore $\mathfrak u_2$
contains the vector module with weights
$0,\pm\epsilon_i$, and these exhaust the possibilities.

If the remaining bracket were zero, $G_2$ would already
contradict the step of the group. In the first three rows the
losses from highest to lowest are respectively
\[
        2(\alpha_1+\alpha_2),\qquad
        \epsilon_1+\epsilon_2+\epsilon_3,\qquad
        2\epsilon_1+2\epsilon_2 .
\]
These have full support and are not roots. Deletion leaves
dimensions at most $2,4,4$ respectively, by the rank-one
strings or the remaining two-node diagrams. Thus
\eqref{mult:fullsupport} excludes zero bracket. Hence each second layer
is the full one from the presentation, proving uniqueness.
\end{proof}

\subsection{Homology of the five faces}

\begin{prop}\label{split:volumes}
\index{homology!volume class}
None of the five rows of Proposition~\ref{split:five} is
possible under non-affinity.
\end{prop}
\begin{proof}
Let $d$ be the step of the face. First take the rows of
types $A_2,B_3,C_3$. Specify $H$ by the tuple $h$ of
its values on the internal simple roots. Take the wedge
of all positive directions of $H-bD_{\rm gr}$. The
table gives their dimensions $p_+$ by layer, omitting
trailing zeros, and the degree $n$, loss $t$ and
internal label of the wedge.
{\small
\[
\setlength{\arraycolsep}{3.5pt}
\begin{array}{c|c|c|r|c|r|c|c}
 J,q_J&d&h&b&p_+&n&t&\text{label}\\ \hline
 B_3,001&2&(8,0,4)&1&(4,3)&10&(2,6,10)&(2,0,2)\\
 A_2,11&\ge2&(0,5)&2&(2,2)&6&(4,2)&(0,6)\\
 C_3,010&2&(5,5,0)&2&(6,8)&22&(12,28,14)&(4,6,0)\\
 C_3,010&\ge3&(0,0,7)&2&(3,6,3)&24&(16,32,12)&(0,0,8)
\end{array}
\]
}
Here the weights are real since the Cartan is split.
In layer $j$ select $\nu$ for $h\cdot\nu>bj$ in simple
root coordinates, adding $j$ to $n$ and $j\mu_J-\nu$
to $t$. Equality never occurs. In the spin row the
values on the three orthonormal coordinates are $12,4,4$,
selecting the four half sums with positive first sign and
the three $\epsilon_i$ in layer two. In $A_2$ only the
second simple root and the sum contribute, in the first
two layers, since $5<6$.

In $C_3$ use the simple roots $\epsilon_1-\epsilon_2$,
$\epsilon_2-\epsilon_3$, $2\epsilon_3$. The short roots
are the signed pairs, the long ones $\pm2\epsilon_i$.
For $d=2$ the values on the $\epsilon_i$ are $10,5,0$.
This selects all six positive short roots in both layers
and two long ones in the second. For $d\ge3$ the third
layer has all short roots once. Indeed it has no trivial
summand, being an image of the tensor product of the
two inequivalent self-dual first and second modules.
Only short roots can occur as non-zero weights and they
form a single orbit. Now $H$ has value $7/2$ on each
$\epsilon_i$, selecting the three positive sums in each
of these layers and the three positive doubles in layer
two. No later layer contributes since $7<8$.

Each wedge survives by the largest eigenvalue argument
of \S\ref{split:rankone}. A simple raising increases
the eigenvalue or acts with trace zero on the positive
space, so kills the wedge. The $A_2$ loss is asymmetric
and the other diagrams have no symmetry. Thus all four
lines give the contradiction by Lemma~\ref{split:sign}.

Finally take either $G_2$ row. Choose $H$ strictly
dominant and generic on all non-zero weights. Let
$\sigma$ be the sum of all weights positive on $H$
with multiplicities. In simple root coordinates the
positive short roots are $(1,0),(1,1),(2,1)$, the
positive long ones $(0,1),(3,1),(3,2)$. Each orbit
contributes a multiple of $(4,2)$ or $(6,4)$, so
$\sigma$ has even coordinates. Take the positive wedge
for $H$. If its degree is odd append a non-zero horizontal
weight-zero vector, available in the adjoint and in the
seven-dimensional module. The latter has six non-zero
weights and one zero. The result survives in homology
by the boundary calculation of Lemma~\ref{mult:neutral},
which applies to any diagonalisable derivation. The
optional vector survives in the neutral abelianisation
by degree. All raisings increase $H$ and thus kill
the class. Its even degree $n$ gives an even loss
$n\mu_J-\sigma$ of full support, already from the
horizontal positive short roots. The internal weight
$\sigma$ is non-zero and the diagram has no symmetry.
Lemma~\ref{split:sign} again applies.
\end{proof}

\begin{thm}\label{split:final}
Under irreducibility of $\mathcal A^0$ and the standing
assumptions of step at least three and noncompact derived
action, a highest line forces global bilipschitz affinity.
\end{thm}
\begin{proof}
Theorem~\ref{mult:simple} leaves a single reduced positive
root or the split case. Proposition~\ref{split:one} settles
the former, including split rank one. In higher split rank
Propositions~\ref{split:five} and \ref{split:volumes}
are incompatible with non-affinity.
\end{proof}

\begin{proof}[Conclusion of the first proof of Theorem~\ref{aff:main}]
A counterexample of step \(c\) would give one of least horizontal
dimension among those of step at most \(c\), by
Proposition~\ref{red:minimal}. Theorem~\ref{red:reduction} gives
irreducibility of the identity component and a non-compact
derived action. By Theorem~\ref{mult:multiple} the highest space
is a line. Theorem~\ref{split:final} now gives affinity, a
contradiction.
\end{proof}
\route{Second proof. Signed moments and defining relations}
\section{Conjugates of translations and projected leaves}\label{short:leaves}

We start again after \S\ref{mult:faces}. Conjugating translations gives a
map with bounded displacement in its first two coordinates. This makes the
projection of a leaf proper and allows us to use its signed degree, even
when individual fibres contain cancellations.

We work henceforth in the smallest counterexample
of Proposition~\ref{red:minimal}, with the adapted
metric. Propositions~\ref{red:compact} and
\ref{red:span} give a non-zero symmetric derived
part and a single orbit $\mathcal A^0 E=K_0 E=\mathcal A E$
spanning $V$. In particular the symmetric centre
acts by scalars, since its joint eigenspace
containing $E$ is invariant under $\mathcal A^0$.

\begin{lem}\label{short:translations}
\index{translation!conjugate}
There exists a non-affine orientation-preserving global
bilipschitz map $G$ for which the first two layers of
$\log(g^{-1}G(g))$ are bounded throughout $N$.
Its horizontal differentials cannot almost everywhere
preserve a fixed non-zero proper real subspace.
\end{lem}
\begin{proof}
Suppose every map with the stated bounds and orientation
is affine. Such maps are left translations by the
first bound. Let $F$ be any counterexample based
at a Pansu point with graded differential $\widehat A$.
Descend on $j$ from $c$ to 2. Assume
\[
           F(hg)=\widehat A(h)F(g)\qquad(h\in\gamma_{j+1}N).
\]
For $Y\in V_j$ and fixed $t$, compare left and right
translation by $\exp(tY)$. Their difference on the
left is in $\gamma_{j+1}N$, and the right translation
moves input points by a bounded distance. The transferred
left correction does not change the first two output
layers, even after rebasing. Thus
$F L_{\exp(tY)} F^{-1}$ satisfies the bounds and is
orientation-preserving, so is translation by $F(\exp(tY))$.
These elements form a continuous one-parameter subgroup.
Its norm is $O(|t|^{1/j})$ at zero and infinity.
Its generator is therefore homogeneous of degree $j$
and equals $\widehat A Y$ by differentiability.
Generation gives the induction step.

Now take $Y\in V_2$. Right translation by $\exp(tY)$
at $g$ equals left translation there by
$g\exp(tY)g^{-1}$. The relative third component
of the output is
\[
        t\big(\widehat A[p(g),Y]-[pF(g),\widehat A Y]\big).
\]
It is $O(|t|^{3/2})$ at zero by Lipschitzness.
Since $S=0$, this gives $pF=Ap$, a contradiction
by horizontal lifting. The last assertion follows by
normalising $G$ at an essential differential, which
would preserve the same subspace, and applying
Proposition~\ref{red:minimal}.
\end{proof}

\subsection{A proper projection and its signed fibres}

Use the chart of \S\ref{common:chart} for a proper face space
$R=R_J$, with $H$ the subgroup it generates and $\pi:N\to H$
the graded retraction. We retain the notation for the losses outside
$J$ and the parameters in \eqref{short:tri}. Assume
\index{projection!rank loss}
\begin{equation}\label{short:rank}
 \operatorname{rank}\big(d\pi|_{\mathfrak h_T}\big)
                 \le\dim H-2\qquad
       (T\in\mathcal A R\setminus\mathcal A^0 R),
\end{equation}
where $\mathfrak h_T$ is the whole Lie algebra
generated by $T$. For $R=E$ this condition is
empty. On almost every source leaf $aH$ consider
\[
               f(z)=a^{-1}G(az)\qquad(z\in H),
\]
using Lemma~\ref{short:translations}. The first
two layers of $\log(z^{-1} f(z))$ are bounded.
By disintegration, almost everywhere on this
leaf the differential of $f$ is the restriction
of that of $G$. Denote its horizontal image by
$T(z)\in\mathcal A R$ and put
$D=\{z:T(z)\in\mathcal A^0 R\}$.

Choose $k\in K_0$ with $\pi k|_H$ an automorphism
and with $\pi k|_{T(z)}$ horizontally invertible
almost everywhere on $D$. Almost every $k$ works.
For each plane in this orbit some $k$ takes the
plane to $R$. Use analyticity of determinants and
Fubini. Set $h=\pi k f$. We may arrange $kR=R$
without changing $h$, now allowing $k\in\mathcal A^0$.
Indeed $kR=U R$ for a lowering as above, and one
replaces $k$ by $U^{-1}k$. Set $f'=k f$ using this
final choice. With
\begin{equation}\label{short:w}
              w=\log(h^{-1} f'),\qquad \pi w=0 ,
\end{equation}
the first two layers $w_1,w_2$ are bounded. For if
$f'(z)=kz\exp\eta(z)$, then $h(z)=kz\exp(\pi\eta(z))$
and $w=\log(\exp(-\pi\eta)\exp\eta)$. The first two
layers of $\eta$ are bounded.

All blow-downs of $f$ are the inclusion of $H$
by compactness, bounded first displacement and
horizontal lifting. Thus rescalings of $h$ at
infinity converge locally uniformly to $\pi k|_H$.
It follows that $h$ is proper, with
$h^{-1}(B_r)\subset B_{Cr}$ for $r\ge1$, and has
degree $1$ or $-1$ by comparison on the unit sphere
and straight homotopy in exponential coordinates.
Write $B=D_H(p_Hh)$, $\mathcal J=\det D_Ph$ and
$V_e$ for the cofactor from Lemma~\ref{red:cofactor}
in direction $e\in R$. The signed volume identity is
\index{degree!signed}
\begin{equation}\label{short:degree}
                   h_*(\mathcal J\,dz)=\deg(h)\,dy .
\end{equation}
Indeed smooth $h$ as in \eqref{red:mean}. These
maps are at uniformly bounded distance from $h$
and properly homotopic to it by interpolating
their relative logarithms. Preimages of a compact
target set remain in a common compact set. Use the
ordinary smooth degree formula and convergence
of the equal-weight pullbacks of volume.

On $D$ the Pansu differential of $h$ is invertible
almost everywhere by generation. Outside $D$ its
adjugate vanishes by \eqref{short:rank}, since $k$
lies in the identity component. Call a measurable
subset $D_0\subset D$ admissible if
$\operatorname{div}_H(1_{D_0}V_e)=0$ for every $e\in R$.
Thus $D$ itself is admissible. Testing by $\phi(h)$
for compactly supported smooth $\phi$ on $H$ gives
a constant signed image density for every admissible
subset, by horizontal generation. For any locally
Lipschitz vector function $b$ and fixed $e$ we have
\index{admissible set}
\begin{equation}\label{short:local}
 D_H b\,V_e=0\text{ a.e. on }D_0
 \quad\Longrightarrow\quad
         \operatorname{div}_H(1_{D_0}\Phi(b)V_e)=0
\end{equation}
for bounded Borel $\Phi$. Indeed one may test the
divergences against compactly supported locally
Lipschitz functions by smoothing with small left
translations and using strong local $L^1$ convergence
of horizontal derivatives. Use the product rule for
smooth $\Phi$, then bounded approximation against
the finite measures for each test.

After discarding a null set, $D$ is a disjoint
countable union of pieces on which $h$ is bilipschitz
by \eqref{red:center}. The pushforward of
$|\mathcal J|\,dz$ from a piece has density one on its
image and zero elsewhere. Indeed it is absolutely
continuous by the inverse bound. At a good point
test the density with rescaled smooth masses.
Preimages on that piece stay in a bounded rescaled
set by the same bound. Centred Pansu convergence
and the Lebesgue point property of the Jacobian
times the piece indicator give
$|\mathcal J(z)|/|\mathcal J(z)|=1$. Source null
sets have null image by Lipschitzness. Summing and
using properness gives finite fibres in $D$ almost
everywhere, with the density formula
\index{signed count}
\begin{equation}\label{short:push}
  \frac{d h_*(1_{D_0}\mathcal J b\,dz)}{dy}
      =\sum_{z\in D_0,\ h(z)=y}\operatorname{sgn}\mathcal J(z)\, b(z)
\end{equation}
for any locally bounded Borel $b$.

\begin{lem}\label{short:endleaf}
If all the graph parameters of $kT(z)$ vanish
almost everywhere on some admissible $D_0$ of
non-zero signed image, $f(H)$ is a left coset of $H$.
\end{lem}
\begin{proof}
On this piece the horizontal velocities of $f'$ and
$h$ are identical. Thus $b=f'h^{-1}$ has zero
horizontal derivatives there, since simultaneous
right multiplication by the same element leaves
this product unchanged. Its exponential coordinates
are locally Lipschitz. By \eqref{short:local} and
testing with functions of $h$ we get
\[
               (h,b)_*(1_{D_0}\mathcal J\,dz)=dy\otimes\mu
\]
for a finite non-zero signed measure $\mu$, obtained
by using a fixed compact test of Haar mass one on
the first factor. The image of $(h,b)$ is closed
by properness and contains the support. Thus
$b_0H\subset f'(H)$ for any $b_0\in\operatorname{supp}\mu$.
Applying invariance of domain to the inverse on
this coset shows that its preimage is open in $H$,
and it is closed. Connectedness gives equality.
Use $kH=H$ to conclude.
\end{proof}

If this lemma applies on almost every leaf, the
horizontal differential of $G$ preserves $R$ almost
everywhere, contradicting Lemma~\ref{short:translations}
for a non-zero proper $R$.

For a locally Lipschitz scalar or vector function on
the source leaf write $\partial_a b=D_H b\,B^{-1}a$
on $D$, $a\in R$. The derivative of
\eqref{short:push} in the target direction $a$
is given by replacing $b$ on the right by
$\partial_a b$. This is precisely integration by
parts against $\phi(h)b$ as above. The new density
is locally integrable, since
$\mathcal J\partial_a b=D_H b\,V_a$ is locally bounded.
We will not differentiate $B^{-1}$.
\section{One commuting pair in the highest space}\label{short:highest}

The bounded first displacement gives the same growth bound for
all horizontal powers in a signed moment. On a commuting plane this
gives, for each fixed upper weight, a common order of vanishing
finite differences. Interpolation on the fibres in one such
difference forces a horizontal tuple of non-zero aggregate weight
to recur. If the signs cancel, we vary the upper monomial until
the tuple becomes visible.

\begin{thm}\label{short:line}
\index{highest space}\index{commuting plane}
In the minimal example $\dim E=1$ and the derived
Lie algebra acts absolutely irreducibly on $V$.
\end{thm}
\begin{proof}
Assume first $\dim E\ge2$. If every independent
pair in $E$ has non-zero bracket, Lemma~\ref{red:euler}
and Corollary~\ref{red:top} contradict non-affinity.
Indeed $\mu$ is non-zero on the symmetric derived
torus by Lemma~\ref{red:orbit}. In particular $E$
is proper, since derived elements have trace zero.
Take an orthonormal commuting pair $e,f_1\in E$
and apply \S\ref{short:leaves} with $R=E$.
Here $D$ has full measure.

\subsection{The equations over a fibre}

Order the horizontal rows $g_i$ of $w_1$ by increasing
height as in \eqref{short:tri}. With $R=E$ each row
is a real weight space of a single loss $\beta_i$.
Write $X_v^i=v|_E$ with $v$ in the negative root
space at $-\beta_i$, taking parameter space zero if
the root space is absent or kills $E$. Use
\eqref{red:norm} and \eqref{short:tri} to get,
for $a\in E$,
\begin{equation}\label{short:rows}
 \partial_a g_i=X^i_{v_i}a+P_i(v_1,\ldots,v_{i-1})a,
          \qquad |X^i_v a|^2=q_i |v|^2 |a|^2,\quad P_i(0)=0 .
\end{equation}
For non-zero parameter spaces $q_i=(\mu,\beta_i)>0$
in the Frobenius metric. Indeed the projection of
the differential of $f'$ to $E$ is $B$ and its
normalised graph is exactly that of $kT(z)$.
Thus the derivative of each row in the one direction
$e$ determines its parameter once the earlier ones
are known. The upper components satisfy
\begin{equation}\label{short:upper}
         \partial_a w=[w,a]+\psi(\ad w)\partial_a w_1
\end{equation}
by the calculation of \eqref{red:contact}, with
$h$ as reference map. Hence the derivative of
$w_j$ for $j\ge2$ is polynomial in the preceding
layers and affine in $\partial_a w_1$.

Let $\zeta=e+i f_1$. For each row take a complex
linear functional $\ell_i$ annihilating the complex
span of $X^i_v\zeta$. This span is totally isotropic
for the complex bilinear extension of the Euclidean
form. Indeed the norm identity in \eqref{short:rows}
complexifies as a polynomial identity, and
$\zeta$ is isotropic. Its annihilator therefore
separates real vectors in that row. Fix a countable
dense set of such functionals in each annihilator.

Take a monomial $w_{\ge2}^b$ in all the real upper
coordinates of weighted degree $t(b)$, giving $w_j$
weight $j$. For any tuple $d$ of non-negative integers
and any choices of the $\ell_i$ in our countable sets,
consider
\index{moment!signed}\index{interpolation}
\notation{mbd}{m_{b,d}}{signed moment}
\begin{equation}\label{short:moments}
  m_{b,d}(y)=
       \sum_{h(z)=y}\operatorname{sgn}\mathcal J(z)\,
                 w_{\ge2}(z)^b\prod_i\ell_i(g_i(z))^{d_i}.
\end{equation}
These are the signed densities \eqref{short:push}.
With $Q_H$ the homogeneous dimension of $H$, we have
\begin{equation}\label{short:momentgrowth}
           \int_{B_r}|m_{b,d}|
                     \le C_{b,d,\ell} r^{Q_H+t(b)}\qquad (r\ge1)
\end{equation}
by the linear bound for the preimages, boundedness
of $w_1$ and the estimate $|w_j|=O(r^j)$ on the
preimage from Lipschitzness. The exponent is
independent of all horizontal powers.

\subsection{Finite differences on a commuting plane}
\index{finite differences}

For $u=s+it$ put $a(u)=\exp(se+t f_1)$ and
\[
          \Delta_u m(y)=m(y a(u))-m(y).
\]
The two generators commute, so these are ordinary
plane differences. The null sets in the following
identities may depend on the step $u$.

\lead{The order of a difference.}
Suppose $m$ satisfies \eqref{short:momentgrowth} with
exponent $q=Q_H+t(b)$ and $D_\zeta m$ is locally
integrable. Suppose for some $r$ and each $u$ we have
$\Delta_u^r D_\zeta m=0$ almost everywhere. Then for
each $u$ we have $\Delta_u^{q+1}m=0$ almost everywhere.
Indeed, for a smooth compactly supported test $\chi$ on
$H$ consider the smooth function
\[
             M(z)=\int_H m(y a(z))\chi(y)\,dy .
\]
By right invariance, applying $\partial_s+i\partial_t$
in $z=s+it$ replaces $m$ by $D_\zeta m$. Thus
$\Delta_u^r M$ is entire. The translated support lies
in a ball of radius $O(1+|z|)$, so $M$ and each fixed
difference are $O((1+|z|)^q)$. Cauchy estimates give
$\Delta_u^{r+q+1}M=0$.

Now if $\Delta_u^{k+1}M=0$ for all $u$, then
$\Delta_{2u}^k M=2^k\Delta_u^k M$, since
$\Delta_{2u}=\Delta_u(2+\Delta_u)$. After $j$ doublings
the left side grows at most as $2^{jq}$ for fixed $z,u$.
Thus $\Delta_u^k M=0$ whenever $k>q$. Descend to $q+1$,
evaluate at zero and vary $\chi$ to obtain the assertion.

\lead{Secants over a line.}
Since $h$ takes null sets to null sets, on almost every
fibre $f'$ and $h$ are Pansu differentiable at every
point and $D_Ph$ is invertible there. At such a point $z$,
if $z_n\to z$ and $h(z_n)=h(z)\exp(t_n e)$ with
$t_n\downarrow0$, then
\[
       \frac{g_i(z_n)-g_i(z)}{t_n}\longrightarrow
                         \partial_e g_i(z).
\]
Indeed invertibility of the Pansu differential of $h$
gives $d(z_n,z)=O(t_n)$ by rescaling on the unit sphere.
Hence $\delta_{1/t_n}(z^{-1}z_n)$ converges to
$\exp(B(z)^{-1}e)$, giving the formula by differentiation
of the rows.

Group the points of a fibre by their first $s$ rows.
On almost every fibre the parameters $v_1,\ldots,v_s$
agree within each group. To see this take two of the
countably many bilipschitz pieces of \S\ref{short:leaves}.
In the intersection of their images consider the set
where the two inverses give the same first $s$ rows.
Almost every point of this set is a density point along
its $e$-line by Fubini. Taking secants in the set gives
equal relative derivatives by the formula above. Now
use \eqref{short:rows} successively in $i$.

\lead{Return of a tuple.}
Give the points of each fibre complex weights and
write $g_{\le s}=(g_1,\ldots,g_s)$. Suppose all the weighted
moments in these rows, with arbitrary powers and allowed
functionals as in \eqref{short:moments}, have vanishing
differences of a common order $r\ge1$. The same holds
if we replace the product of powers by any function
of $g_{\le s}$. Indeed, fix $u$. For almost every $y$ the
$r+1$ fibres over $y a(ju)$, $0\le j\le r$, are finite
and all the countably many moment identities hold.
In each row choose an allowed functional separating its
distinct values on this finite union. This is possible
by density, since we need only avoid finitely many proper
hyperplanes. Interpolation in the resulting complex
coordinates gives the assertion.

In particular, interpolate the indicator of one tuple.
If its aggregate weight on the first fibre is non-zero,
it occurs again on some later fibre. Take a sequence
of positive real steps decreasing to zero. Discarding
only countably many null sets, we obtain such returns
for every tuple of non-zero aggregate weight. By
properness of $h$ a subsequence of the returning points
converges to a point of the original fibre with that tuple.
Along these secants the first $s$ rows are constant.
Their relative $e$-derivatives vanish at the limit, so
\eqref{short:rows} gives $v_1=\cdots=v_s=0$ at every
point of the original fibre with that tuple.

\subsection{Induction over all coordinates}

We claim that for every $u$
\[
          \Delta_u^{Q_H+t(b)+1}m_{b,d}=0
                       \qquad\text{almost everywhere}.
\]
Induct first on $t(b)$, and for each $b$ by
lexicographic induction on $d$ starting with the
last row and ending with the first. Include all
allowed choices of functionals. Differentiate by
$D_\zeta$ as at the end of \S\ref{short:leaves}.
The result is the signed sum of the $\partial_\zeta$
derivatives of the source integrand.

When a horizontal factor at $i$ is differentiated,
its term $\ell_i X^i_{v_i}\zeta$ vanishes. The remaining
multiplier $\ell_i P_i(v_1,\ldots,v_{i-1})\zeta$ uses
only earlier parameters. Group the fibre by its
earlier rows with weights
\[
       \operatorname{sgn}\mathcal J\,w_{\ge2}^b
            \ell_i(g_i)^{d_i-1}\prod_{j>i}\ell_j(g_j)^{d_j}.
\]
All moments in the earlier rows have vanishing
differences of the claimed order by induction, whatever
their powers. Where the aggregate weight is non-zero,
return of the tuple forces the earlier parameters to
vanish, so $P_i=0$. At a cancelled value the parameters
agree on the group, so the common multiplier times the
common earlier monomial still gives zero after summation.
Thus this entire differentiated term vanishes.

When an upper coordinate is differentiated, use
\eqref{short:upper}. The terms involve upper monomials
of strictly smaller weight, times polynomials in the
horizontal values and $\partial_\zeta w_1$. For each
such monomial group the fibre by all horizontal rows
with weights $\operatorname{sgn}\mathcal J$ times
that monomial. Induction on the upper weight now gives
a common order of vanishing differences for all moments
in these rows. At a non-zero aggregate weight all
parameters vanish by return, hence $\partial_\zeta w_1=0$.
At a cancelled value the parameters agree. We may
therefore set $\partial_\zeta w_1=0$ in the sum.
What remains is a function of the horizontal tuple
times the assigned weight. Interpolation gives the
same vanishing differences for this contribution.
Only the full derivative density needs to be locally
integrable, as guaranteed by the cofactor formula.

Thus some common order of differences kills the
derivative density, proving the claim by the first
observation. The initial signed mass is constant by
\eqref{short:degree}.

On a finite fibre, points with the same horizontal tuple
have distinct upper tuples, since $f'=h\exp w$ is injective.
By interpolation some upper monomial has
non-zero aggregate signed weight on that tuple, even if
the signs alone cancel. Apply the return argument with
this weight. There are only countably many monomials,
so on almost every fibre all the parameters vanish at
every point. This holds also almost everywhere on the
source by \eqref{short:push} with $b=\operatorname{sgn}\mathcal J$
and invertibility of the differential.
Lemma~\ref{short:endleaf} applied to $D$
and \eqref{short:degree} now give the contradiction.
Thus $\dim E=1$.

Finally any complex subspace invariant under the
complexified horizontal Lie algebra has invariant
orthogonal complement by transpose stability.
The commuting orthogonal projection must preserve
the generating weight line $E_\C$, so acts as zero
or the identity on the whole space. The complexified
action is irreducible. Its centre therefore acts by
scalars, giving irreducibility for the derived algebra
as well.
\end{proof}
\section{Proper faces and the second layer}\label{short:walls}

On a proper face we may lose invertibility on a set of positive measure.
We isolate pieces on which the cofactor still has zero divergence, then
test the first and second coordinates together. This forces the face to
commute.

Keep the face notation of \S\ref{short:leaves} and
write $x$ for a unit vector on the highest line.

\begin{thm}\label{short:face}
\index{face!proper}
Suppose $R=R_J\ne V$ and $J$ contains an active node.
Then $[R,R]=0$. If also
\begin{equation}\label{short:deletion}
 \dim R_J-\dim R_{J\cap J'}\ge2
    \qquad(J'=kJ,\ k\in M_*,\ R_{J'}\ne R_J),
\end{equation}
then some outside node is inactive and for every
$\xi\in\mathbb N J$ supported on all of $J$ one has
\begin{equation}\label{short:full}
                     V_{\mu-\xi}=\mathfrak a_{-\xi} x .
\end{equation}
The right hand side is zero for a nonroot.
\end{thm}

Let the internal group be the connected group
generated by the split torus, the neutral skew
operators and the root spaces supported on $J$
of either sign. It acts irreducibly on $R$.
Indeed a commuting orthogonal projection must act
by zero or one on the generating highest line,
and transpose stability allows invariant orthogonal
complements. In particular if $H$ is nonabelian
it has zero horizontal centre.

In either case of the argument below, noncommutation
or \eqref{short:deletion}, condition \eqref{short:rank}
holds. Indeed representatives of all connected orbits
are $R_{J'}$ as in \eqref{short:deletion} by
Lemma~\ref{red:roots}. Projection of their connected
orbits onto $R_J$ has horizontal rank at most
$\dim R_{J\cap J'}$. In the lowering chart all initial
weight vectors with a loss outside $\mathbb N J$
already project to zero after lowering, and the rank
bound extends to the connected orbit by analyticity.
So a different orbit loses at least one horizontal
dimension. When $H$ is nonabelian, a kernel of dimension
only one in the whole Lie algebra would be an ideal
spanned by a central horizontal vector, impossible
since these generated algebras are isomorphic.
Under \eqref{short:deletion} the horizontal loss
alone suffices.

\subsection{Real directional moments}

We record an observation for $h,D$ as in
\S\ref{short:leaves}. Suppose $D_0\subset D$ is
admissible with non-zero signed image, and $g:H\to W_0$
is bounded and locally Lipschitz, with $W_0$ real
finite dimensional. Let $K_e\subset W_0$ be subspaces
for $0\ne e\in R$, equivariant under the internal group
acting linearly also on $W_0$, such that
\begin{equation}\label{short:K}
                   D_Hg\,V_e\in K_e\quad\text{a.e. on }D_0 .
\end{equation}
Then some admissible subset of $D_0$ of non-zero signed
image has $g$ constant modulo $\bigcap_{e\ne0}K_e$.

Indeed fix a single orbit $O\subset R\setminus0$,
and put $K_O=\bigcap_{e\in O}K_e$. For $j\ge1$
form the tensor measure
\[
           T_j=h_*(1_{D_0}\mathcal J\,g^{\otimes j}\,dz).
\]
Consider it in the dual of the span of $\ell^{\otimes j}$
for $e\in O$ and $\ell$ killing $K_e$. For each
such pair
\[
               D_e\ang{\ell^{\otimes j},T_j}=0
\]
by \eqref{short:K} and the differentiated density
formula. This constant-coefficient horizontal
system has zero kernel at each non-zero complex
character $\xi$. Indeed $O$ spans $R$, and the $e$
with $\xi(e)\ne0$ are dense in $O$ by analyticity.
Their evaluation tensors still span by equivariance.
One can take a finite basis of the row operators.
Lemma~\ref{red:module} gives polynomial densities
for these components. Their total variation on
$B_r$ is $O_j(r^{Q_H})$ by boundedness of $g$
and the linear preimage bound. Hence they are
constant.

The signed atomic measures in \eqref{short:push}
of the values of $g$ modulo $K_O$ are therefore
independent of the target point almost everywhere.
To see this take a countable dense list of the
allowed rows. Any finite set of distinct values
modulo $K_O$ is distinguished by some row in this
list. Indeed each difference fails to lie in $K_e$
for generic $e$ in the orbit by analytic equivariance.
Then one can avoid finitely many hyperplanes in the
annihilator of this $K_e$. Compare the supports at
two good points using the univariate power sums
for such a row, together with the common signed mass.

Take a representative $b$ of an atom of non-zero mass.
Then $D_1=D_0\cap\{g-b\in K_O\}$ has non-zero signed
image. For generic $e\in O$ this condition on $D_0$
agrees almost everywhere with $g-b\in K_e$, by
Fubini over the acting group and analyticity for
each fixed difference. The latter condition preserves
admissibility in direction $e$ by \eqref{short:K}
and \eqref{short:local} applied after projection
modulo $K_e$. A basis of generic $e$ thus gives
admissibility of $D_1$. Iterate for finitely many
orbits giving the full intersection.

\subsection{Two simultaneous tests for an outside row}

\begin{proof}[Proof of Theorem~\ref{short:face}]
Work on a good leaf and use the notation
\eqref{short:w}. Start with $D$ and proceed in order of
increasing outside height. Suppose we have an admissible
$D_0\subset D$ of non-zero signed image on which all
earlier graph parameters vanish. At the present
outside loss $\tau$ put $L=L_\tau$,
$M=(V_2)_\tau$ in the outside decomposition and
$\mathcal X=\mathcal X_\tau$. For $g_j=w_{j,\tau}$
in layers one and two, on $D_0$ almost everywhere
\begin{equation}\label{short:pair}
              \partial_a g_1=v a,\qquad
              \partial_a g_2=[g_1,a],
                       \qquad v\in\mathcal X,\quad a\in R .
\end{equation}
Use \eqref{short:tri} and the second layer of
\eqref{short:upper}, valid for any $R$. In fact
$[w_1,\partial_a w_1]$ in this loss uses only
lower positive outside heights, since both factors
have zero projection to $R$. All the earlier
first derivatives are zero here.

Apply \eqref{short:K} to $g=(g_1,g_2)$ with
\[
           K_e=\mathcal X e\oplus[L,e]\subset L\oplus M.
\]
These subspaces are equivariant, since the internal
group preserves the spaces of fixed outside loss.
On the resulting piece $g_1$ is constant modulo
$L_0=\bigcap_e\mathcal X e$ and $g_2$ constant
modulo $M_0=\bigcap_e[L,e]$. Therefore
\[
            vR\subset L_0,\qquad [g_1,R]\subset M_0
                          \quad\text{a.e. there}.
\]
Differentiate the second linear condition on $g_1$
once more on that piece, giving
\begin{equation}\label{short:two}
                    vR\subset L_0,\qquad [vR,R]\subset M_0 .
\end{equation}
Here a locally Lipschitz function vanishing on a
measurable set has zero horizontal derivatives almost
everywhere there, by line differentiation. We never
differentiate $v$.

If \eqref{short:two} forces $v=0$ at every outside
loss, we can finish the induction. Lemma~\ref{short:endleaf}
then contradicts the choice of $G$. Consequently
there is an outside loss and a non-zero restriction
in $\mathcal X$ satisfying \eqref{short:two}.

\lead{The root calculation.}
The space of such restrictions is invariant under
the internal group. Lift it in $\mathfrak v_\tau$
perpendicularly to the kernel of restriction. This
space of lifts is invariant too, by transpose
stability for the internal Lie algebra. Choose in
it a unit Frobenius root vector $Y$ of root $-\gamma$
of minimal internal height. Then $Y$ commutes with
every internal simple raising operator, and
$(\gamma,\alpha)\le0$ at every $\alpha\in J$ by
\eqref{mult:norm}.

Suppose first $b=(\mu,\gamma)>0$. Choose a unit
Frobenius lowering $X$ at an active internal simple
node $\delta$, writing $a=(\mu,\delta)>0$.
Since $YR\subset\mathfrak v_\tau x$, some lowering
$Z$ of root $-\gamma-\delta$ satisfies $YXx=Zx$,
by projecting to that weight. A missing root means
$Z=0$. Apply $X^{\mathsf T}$ and $Y^{\mathsf T}$
using $[X^{\mathsf T},Y]=0$ and $Y^{\mathsf T}R=0$.
This gives
\[
 [X^{\mathsf T},Z]x=aYx,\qquad
 [Y^{\mathsf T},Z]x=(\mu-\delta,\gamma)Xx .
\]
Evaluation on $x$ is injective on both relevant
root spaces by \eqref{red:norm}. Drop $x$ and pair
with $Y,X$ respectively. Then
\[
      a=\ang{Z,[X,Y]}_{\rm Frob},\qquad
      (\mu-\delta,\gamma)=\ang{Z,[Y,X]}_{\rm Frob},
\]
impossible since both left sides are positive.

We have proved $b=0$, so $Yx=0$. Some
$(\gamma,\alpha)$ with $\alpha\in J$ is negative,
since otherwise $Y$ would commute with all the
internal lowerings by \eqref{mult:norm} and hence
kill $R$. At least one outside node is inactive,
since $\gamma$ has positive outside loss.

\lead{The noncommuting case.}
Suppose $H$ is nonabelian. Take $u\in R$ with
$Y^{\mathsf T}Yu\ne0$, and choose a functional
$\ell$ on $[R,R]$ for which
$\ell[Y^{\mathsf T}Yu,R]\ne0$, using the absence
of a horizontal centre in $H$. Write
$\ell[r,s]=\ang{r,B_\ell s}$ on $R$.
Since $Y|_R$ has a kernel, there is a non-zero
$e\in R$ with $Y B_\ell e=0$. The functional
$\ell Y^{\mathsf T}$ on $M$ kills $[L,e]$. Indeed
$Y^{\mathsf T}$ acts on the Lie algebra as a
derivation, takes $L$ into $R$ and $M$ into $[R,R]$,
and kills $e$. Thus for $u'\in L$,
\[
           \ell Y^{\mathsf T}[u',e]
                =\ang{u',Y B_\ell e}=0 .
\]
But $\ell Y^{\mathsf T}[Yu,R]=\ell[Y^{\mathsf T}Yu,R]\ne0$,
contradicting the second requirement in \eqref{short:two}.
This proves commutation.

\lead{The full-support identity.}
Under \eqref{short:deletion}, take any $\xi$ as
in \eqref{short:full} and $u\in V_{\mu-\xi}$.
Again $Yu=Zx$ for some $Z$ of root $-\gamma-\xi$,
allowing zero. Thus
\[
          (\mu-\xi,\gamma)u
             =Y^{\mathsf T}Yu=[Y^{\mathsf T},Z]x
                                      \in\mathfrak a_{-\xi}x .
\]
The scalar is positive by full support and the
strict inequality at an internal node. The reverse
inclusion follows from weights. This proves
\eqref{short:full} and completes the proof.
\end{proof}

\begin{cor}\label{short:marks}
In restricted rank at least two every active
simple root has marking one, multiplicity one
and no double root. Its wall $R_\alpha$ commutes.
\end{cor}
\begin{proof}
Every such wall is proper. If there are multiple
active nodes, another one gives a different loss.
Otherwise there is a neighbouring inactive node
since each component has a mark. Its lowering
acts non-trivially after an active lowering by
\eqref{mult:sl2} and the negative pairing,
since the neighbouring raising commutes with the
active lowering. Theorem~\ref{short:face} therefore
gives commutation.

If $q_\alpha\ge2$ then \eqref{short:deletion}
holds automatically, by the first two lowerings
in the string. But for a unit Frobenius lowering
$X$ at $\alpha$ we have $X^2x\ne0$, orthogonal
to the image of the double-root space. Indeed
for any lowering $T$ at $2\alpha$, polarisation
of \eqref{red:norm} gives
\[
 \ang{X^2x,Tx}
   =\ang{Xx,[X^{\mathsf T},T]x}
   =(\mu,\alpha)\ang{[X,X],T}_{\rm Frob}=0 .
\]
This contradicts \eqref{short:full}. Hence $q_\alpha=1$.
A double root would require $q_\alpha/2$ integral.
Finally the lowerings at $\alpha$ evaluate injectively
into the bottom line of the wall, by reflection
and \eqref{red:norm}.
\end{proof}
\section{Propagation to the first multiple root}\label{short:path}

The faces control adjacent nodes of the restricted root diagram. We follow
a shortest path from an active node to a multiple root and show that the
first increase in multiplicity is impossible in higher rank.

First, the complexified derived algebra is semisimple.
The Hilbert--Schmidt adjoint of $\ad X$ is $\ad X^*$
by transpose stability. Thus every ideal has an invariant
orthogonal complement. We get a direct sum of commuting
minimal ideals, all simple by perfection.

\begin{prop}\label{short:splitform}
\index{root!multiplicity}
If the restricted rank is at least two, the derived
symmetric torus is a split Cartan.
\end{prop}
\begin{proof}
If some simple node has multiplicity at least two,
take a shortest path $\alpha_1,\ldots,\alpha_l$
from an active node to one of multiplicity $p\ge2$,
using that each component has a mark. By
Corollary~\ref{short:marks}, $l\ge2$, all later
nodes are inactive, and the first has marking one
and commuting wall.

Apply Lemma~\ref{common:path} to $J=\{\alpha_1,\ldots,\alpha_l\}$.
In particular $R_J$ is proper and commuting. The dimension condition in
Theorem~\ref{short:face} holds, since any translate
with different face omits a node. Use
\eqref{short:full} at loss $2\epsilon_1$.
The left side is non-zero by the lemma and the right side is
zero since $2\epsilon_1$ is not a root. This is a contradiction.

Thus every simple root space is a line. Each skew
neutral operator commutes with the simple lowerings
and kills the generating highest line, so is zero.
The derived symmetric torus is self-centralising,
with a real root decomposition, as claimed.
\end{proof}
\section{A test using the differential on cohomology}\label{sym:extra}
\index{cohomology!loss}\index{character equations}
\notation{Hpq}{H^p_q}{cohomology in weight q}
\notation{alpha}{\alpha}{highest covector}
\notation{mu}{\mu}{highest weight}

We now seek equations for the action on cohomology. As in
Rumin's construction, we separate the algebraic part of the exterior
derivative and eliminate it. The resulting differential acts on
functions with values in Lie algebra cohomology. Two difficulties
remain. Terms of higher Carnot weight can enter an equation, and
a character can fail to detect a highest vector. The loss bound
below excludes the first difficulty. Injectivity of restriction
to a codimension-one ideal excludes the second.
\index{Rumin complex}

For the relation between Pansu pullback and the spectral sequence
of the weight filtration see \cite{KMXspectral}*{Theorem 1.1}.
The chain mapping results of \cite{KMXrumin}*{Theorems 1.2 and 1.5}
concern the differential ideal $J^*$ and the Heisenberg Rumin
complex, respectively. Our hypotheses allow cohomology
representatives outside $J^*$. We derive the equations in the
required quotients by eliminating the algebraic differential on
smooth pullbacks and passing to the limit in the controlled weights.

Work with complex coefficients. Assume the group
$\mathcal A$ of graded automorphisms in horizontal coordinates
is transpose stable in a Euclidean metric. As in
Lemma~\ref{mult:metric}, give the higher layers quotient
metrics from the free algebra. Let $\mathfrak l$ be the
semisimple derived algebra of the complexified Lie algebra
of $\mathcal A$. Assume $V_\C^*$ is irreducible under
$\mathfrak l$. Use the action on forms by inverse pullback.
Write $H^p_q$ for Lie algebra cohomology of exterior degree
$p$ and Carnot weight $q$. Fix a positive root system, a
highest horizontal covector $\alpha$ of highest weight $\mu$
and the ideal $\mathfrak k=\ker\alpha$ in $\n_\C$.
The \emph{loss} of a representation weight $\lambda$
in $H^p_q$ is the root combination $q\mu-\lambda$.
It is non-negative in every simple-root coordinate, since
the graded algebra is generated by $V$. Inequalities
between losses are coordinatewise.

\begin{thm}\label{sym:loss}
\index{cohomology!restriction test}
Let $W\subset H^p_q$ be a non-zero $\mathcal A$-invariant
subspace with non-trivial $\mathfrak l$ action. Suppose that
for each highest weight $\lambda$ occurring in $W$ the
following hold.
\begin{enumerate}
\item Restriction to $H^p(\mathfrak k)$ is injective on the
      space of highest vectors in $W$ of weight $\lambda$.
\item No weight in any $H^p_{q'}$, $q'>q$, has loss at most
      $q\mu-\lambda$.
\end{enumerate}
Then every global bilipschitz self-map is affine. The two
conditions on a highest-vector space can also be replaced
by injectivity of multiplication by $\alpha$ on that space
in Lie algebra cohomology.
\end{thm}

\subsection{Elimination of the algebraic differential}

In left frames write the ordinary exterior derivative as
$d=d_0+b$, with $d_0$ the algebraic differential on the
Chevalley--Eilenberg complex. Thus
$b=\sum e_i^*\wedge D_{e_i}$ with $e_i$ ranging over
a homogeneous basis of the whole algebra. It strictly
increases weight. Let $P$ denote the orthogonal projection
onto harmonic representatives. Let $h$ invert $d_0$ from
its image to the orthogonal complement of its kernel and
be zero on the orthogonal complement of that image. Then
\[
             d_0 h+h d_0=1-P,\qquad h^2=hP=Ph=0 .
\]
These maps preserve weight and are equivariant. Indeed the
induced actions are transpose stable, so invariant subspaces
have invariant orthogonal complements. Identify cohomology
with the image of $P$. Set
\[
   \mathcal D=P b(1+h b)^{-1}|_{\im P},\qquad
                   U=P(1+b h)^{-1}.
\]
The inverses are finite geometric sums. For any smooth
closed form $\theta$ we have $\mathcal D U\theta=0$.
In fact put $v=(1+b h)^{-1}\theta$ and
$\gamma=\theta-d h v=(1-d_0h)v$. Then $d\gamma=0$,
$h\gamma=0$ and $P\gamma=U\theta$. Consequently
$\gamma=P\gamma-hb\gamma$. Projection of its closed
equation proves the assertion.

Let $F$ be bilipschitz with almost everywhere graded
differential $\widehat A$. Take a harmonic representative
$\omega\in W$. For the closed forms $\theta_t=F_t^*\omega$
with smoothing \eqref{red:mean}, every component of weight
strictly below $q$ tends to zero locally in $L^1$, and the
weight $q$ component converges there to
$f=\widehat A^*\omega$. Hence the same limits hold
distributionally for $U\theta_t$ and for all fixed
derivatives of the components in question, since $U$
only raises weight beyond the projection and $f$ is
already harmonic pointwise. We do not assume convergence
of higher-weight components.

For each $r\ge1$ let $B_r\subset H^{p+1}_{q+r}$ be the
span of the coefficient images of the blocks of $\mathcal D$
from $H^p_{q'}$ with $q<q'<q+r$. We may take the coefficient
images before commuting any derivatives, by expanding the
finite sums as ordered words in the full homogeneous frame.
This is an invariant subspace. More precisely each such
coefficient map is an intertwiner from a tensor product
\[
   V_{j_1,\C}^*\otimes\cdots\otimes V_{j_l,\C}^*
                     \otimes H^p_{q'},\qquad \sum j_i=q+r-q',
\]
with each $j_i\ge1$. Thus every weight of $B_r$ has loss
at least that of a weight in one of those $H^p_{q'}$.
Project $\mathcal D U\theta_t=0$ modulo $B_r$ in weight
$q+r$ and take distributional limits. We obtain the
homogeneous system on $f$
\begin{equation}\label{sym:system}
        (\mathcal D f)_{q+r}=0\bmod B_r\qquad (r\ge1).
\end{equation}
Only finitely many output weights occur. In particular
$B_1=0$.

\subsection{The character calculation}

\begin{proof}[Proof of Theorem~\ref{sym:loss}]
At a non-zero complex horizontal character $\xi$ the
operator $b$ becomes exterior multiplication by $\xi$.
The equation in output weight $q+r$ is homogeneous
of degree $r$ in $\xi$, and the system is equivariant
under the connected complex group generated by
$\mathfrak l$. If a non-zero solution existed at some
non-zero character, there would be a highest vector
solution $w\ne0$ at $\alpha$. Indeed the condition is
closed on the projective product of $V_\C^*$ and $W$.
Translate both factors simultaneously so as to obtain
a non-zero highest projection in each irreducible
summand in which the initial factor has a component.
Each of these finitely many conditions is dense open
by irreducibility and analyticity. Now take a strictly
dominant Cartan element separating the distinct highest
weights and pass to the projective limit under its
positive exponential. The first factor becomes $[\alpha]$
and the second a highest line, allowing arbitrary
multiplicity of its weight.

For such a $w$ of weight $\lambda$ the output at
$\alpha$ has weight $\lambda+r\mu$ before projecting
modulo $B_r$. The loss remains $q\mu-\lambda$.
Under the second hypothesis $B_r$ has no such weight,
so the full character differential of $w$ vanishes.
Write $b_\alpha=\alpha\wedge$ and set
$\gamma=(1+h b_\alpha)^{-1}w$. Then $P\gamma=w$,
$h\gamma=0$, and $e=(d_0+b_\alpha)\gamma$ satisfies
\[
        h e=0,\qquad P e=0,\qquad
                   (d_0+b_\alpha)e=0 .
\]
The first follows from the definition of $\gamma$,
the second from the character differential, and the
last from $\alpha$ killing all brackets. It follows
that $e=-h b_\alpha e$ and hence $e=0$.

The twisted complex is acyclic. For $\alpha(X)=1$,
the anticommutator of its differential and contraction
by $X$ is the identity plus the nilpotent infinitesimal
action of $X$ on forms. It is invertible and commutes
with the twisted differential, giving a contracting
homotopy. Thus $\gamma$ is twisted exact and its
restriction to $\mathfrak k$ is ordinarily exact.
The ideal is homogeneous. Taking the component of
weight $q$ proves that $w$ restricts to zero in
cohomology, contrary to the first hypothesis.
For the alternative cup condition one uses just $r=1$
in \eqref{sym:system}. Its symbol is exactly
$w\mapsto \alpha\smile w$.

Lemma~\ref{red:module} now implies that $f$ is polynomial
and hence constant by boundedness. Use a basis of $W$
and normalise at one essential block of $F$. All the
resulting blocks act trivially on $W$. Write
$\mathfrak i$ for the kernel of the action of
$\mathfrak l$ on $W$ and $\mathfrak b$ for the sum of
the remaining simple ideals. The two are preserved
under conjugation by $\mathcal A$, and $\mathfrak b$
is non-zero. A normalised block centralises
$\mathfrak b$, by faithfulness on this ideal.
Its centraliser in $\operatorname{End}(V_\C)$ contains
no rank-one matrix. Otherwise the invariant image
line is killed by $\mathfrak b$ by perfection, whereas
the common kernel of $\mathfrak b$ is zero by irreducibility
and its non-trivial action on $V_\C$. Apply
Lemma~\ref{red:module} to the linear constraint that
the horizontal differential of the first projection
lie in this centraliser. At a character it tests
$v\otimes\xi$ and so has zero kernel. The first
coordinate is polynomial with bounded horizontal
derivatives, hence affine by dilation. Horizontal
lifting proves the theorem.
\end{proof}
\section{The loss of a defining relation}\label{short:loss}

The second cohomology group is dual to the space of generating relations.
We use restriction to a codimension-one ideal to bound the possible
highest weights in this space. This tells us which relations a proposed
matrix representation must satisfy.

Use Theorem~\ref{sym:loss} for the algebra in our
minimal example. Its irreducibility hypothesis holds
by Theorem~\ref{short:line}. The complexified derived
algebra is semisimple by \S\ref{short:path}. Here
and in the rest of the text simple losses on complex
modules refer to the complex root system. We explain
below the choice of positive systems for comparing
forms and vectors. A mark is a simple root with
positive highest horizontal weight on its coroot.

\begin{thm}\label{short:relation}
\index{loss!defining relation}\index{cohomology!second}
Suppose $\lambda$ is a non-trivial highest weight in
$H^2_q$ and no weight of $H^2_{q'}$ at $q'>q$ has
loss at most $q\mu-\lambda$. Then $q\mu-\lambda$ is
a single marked simple root. Consequently any non-trivial
highest relation weight of nonsimple loss must occur at
a strictly lower degree than some simple-loss relation
of smaller loss.
\end{thm}
\begin{proof}
Use the sum of the isotypic components in the orbit
of $\lambda$ under the full graded group. Indeed
each automorphism normalises the derived algebra,
and up to a connected complex inner action preserves
the chosen Cartan and positive roots. Such inner
actions are implemented by exponentials of derivations.
It thus permutes the simple roots and preserves the
highest horizontal weight $\mu$ since the horizontal
representation is equivalent to its twist. In
particular the loss hypothesis is preserved. If
restriction to $\mathfrak k=\ker\alpha$ were injective
on the corresponding highest vectors, Theorem~\ref{sym:loss}
would give affinity. Thus some non-zero highest class
restricts to zero. We may choose one of weight
$\lambda$ by transport, since the adjusted automorphisms
preserve the highest covector line and hence its kernel.

Choose a weight vector $x$ of weight $-\mu$ with
$\alpha(x)=1$, and write $E_j=H^1(\mathfrak k)_j$.
The map $N\beta=\beta\circ\ad x$ on these covectors
has degree $-1$ and weight $-\mu$. It is injective
on each $E_j$ with $j\ge2$, since a covector killing
both $[\mathfrak k,\mathfrak k]$ and $[x,\mathfrak k]$
vanishes in these layers. Wedging with $\alpha$ gives
an identification, shifting weight by $\mu$,
\begin{equation}\label{short:ideal}
 E_j/N E_{j+1}\simeq
   \ker\big(H^2_{j+1}(\n_\C)\longrightarrow H^2_{j+1}(\mathfrak k)\big).
\end{equation}
Indeed first subtract the differential of an extension
of a primitive on the ideal. The remaining cocycle
is $\alpha\wedge\beta$ with $\beta$ killing the
brackets of the ideal, and it is exact precisely
for $\beta$ in the indicated image, up to sign.
The positive root operators preserve the ideal and
commute with $N$ on its first cohomology. The
commutator is an inner action of an element of
$\mathfrak k$, since a positive operator sends
$x$ into that ideal.

Take a weight lift $\beta\in E_{q-1}$ of our highest
class. For a simple raising $e_i$ we have
$e_i\beta\in N E_q$. If non-zero, lift this vector
through $N$ to its last lift, in some $E_j$ with
$j\ge q$, using weight vectors. By \eqref{short:ideal}
this gives a non-zero relation at degree $j+1$ of
loss $q\mu-\lambda-\alpha_i$ for the simple root
$\alpha_i$. This contradicts the loss hypothesis.
Hence all simple raisings kill $\beta$ and also
the non-zero vector
\[
                 N^{q-2}\beta\in E_1=V_\C^*/\C\alpha.
\]
In this quotient a weight vector killed by all
simple raisings can only have weight $\mu-\alpha_i$
at a mark. Otherwise its weight lift would already
be killed by all raisings in the irreducible
representation. This proves the first assertion.

If the loss hypothesis fails, move to a larger
degree of no larger loss and then to a highest
weight above that weight. A trivial weight at such
a degree is impossible, since $q'\mu$ cannot be at
most $q\mu-\lambda$ for $q'>q$, by nonnegativity
of the simple-root coordinates of dominant weights
and $\mu\ne0$. Continue. Finiteness gives the last
assertion.
\end{proof}

\subsection{Use with Lie presentations}

Write $\mathfrak f$ for the free graded Lie algebra
on $V_\C$ with defining ideal $I$ for $\n_\C$.
The graded dual of $I/[\mathfrak f,I]$ is $H^2$.
Indeed a scalar central extension specifies a
functional on this space by bracketing lifted
generators. Conversely push out the central kernel
of $\mathfrak f/[\mathfrak f,I]$ by such a functional.
These operations are inverse on extension classes.
Equivariant splittings exist in each finite degree
by complete reducibility, and lifts of this quotient
generate $I$ as an ideal by induction on degree.

We transfer Theorem~\ref{short:relation} to the
generating relations themselves. Choose the positive
system on the dual side by transport under
$A\mapsto -A^{\mathsf T}$ on the complex Lie algebra.
The invariant tensor metrics, extended bilinearly,
identify the dual action after this twist with the
original action. Thus the loss calculations apply
unchanged to the relation modules. From now on
$\mu$ in a complex loss denotes the highest weight
of $V_\C$ in the vector convention.

In particular, if all simple-loss words already
vanish in degree two, the only non-trivial generating
relation modules are the simple losses in degree
two. Indeed a Lie word with simple loss uses only
the highest generator and one occurrence of its
simple lowering, by the one-dimensional highest
space and generation by lowerings. It is an iterated
adjoint by the highest generator. Once its quadratic
bracket is killed, no longer such word can generate
a new relation. Apply Theorem~\ref{short:relation}.

We shall use the following consequence repeatedly.
Suppose one embeds $V_\C$ equivariantly in a Lie
algebra with no invariant vectors and with the
required simple-loss relations equal to zero.
If there are no other non-trivial generating relations,
the homomorphism from $\mathfrak f$ descends to
$\n_\C$, since all trivial generators necessarily
map to zero. It is therefore a contradiction if
the image generates a non-nilpotent algebra.
\section{Split algebras in higher rank}\label{short:split}
\index{marked diagram}\index{matrix model}

We apply the relation test to proper faces and reduce the diagrams to
three matrix constructions. The point of the construction is to generate a
non-nilpotent image while killing every required generating relation.

Assume restricted rank at least two. By
Proposition~\ref{short:splitform} the restricted roots
are the complex roots of the derived algebra. All
marks are one and all simple-loss brackets vanish
by Corollary~\ref{short:marks}. Thus \S\ref{short:loss}
applies.

For a proper face $R_J$ containing just one mark,
$\Lambda^2(R_J)_\C$ is irreducible for the internal
semisimple algebra. Indeed the whole exterior square
is in the quadratic relations by Theorem~\ref{short:face}.
Each internal highest vector, chosen of full Cartan
weight, is also highest for the full Lie algebra since
the outside raisings kill the face. The full weight
is non-zero since the exposing derivation can be
chosen in the derived torus and has positive maximum
on $V$ by trace zero. Thus each such relation has
simple loss, and only the single marked lowering
can occur. Its loss has multiplicity one in the
exterior square. This proves the assertion.

\subsection{The diagrams}

We use the usual finite Dynkin diagrams and highest
weights. In a connected subdiagram with one mark
the face representation is the irreducible module
of the fundamental weight at that node, by the
generation from $x$ and the internal irreducibility
proved in \S\ref{short:walls}. Inactive components
of a subdiagram contribute only the highest line.

\lead{Several marks.}
Two nonadjacent marks give, on those two nodes,
the tensor product of two standard planes. If
proper it satisfies \eqref{short:deletion}, since
deleting a mark loses at least two dimensions.
The loss equal to the sum of the two marks gives
a non-zero weight space but is not a root, contrary
to \eqref{short:full}. If the face is all of $V$,
the only nodes are the two isolated marks. Indeed
any other active node yields an outside weight and
any neighbour of either gives another lowering by
the string identity. Every component has a mark.
In this two-node case the exterior square is the
sum of the two simple-loss modules, by the symmetric
and alternating decomposition in the two factors.
Thus the bracket vanishes.

It remains to consider precisely two adjacent marks,
since the diagrams have no triangles. Let $J$ be
everything except the first mark. This face is proper
and has no inactive outside node. Thus by
Theorem~\ref{short:face} there is a translate failing
\eqref{short:deletion}, necessarily interchanging
the two marks. The second mark has no neighbour in
$J$, since such a neighbour would allow a further
lowering after the marked lowering, with both weights
lost on deletion. By interchange the two roots
therefore have equal length and each has just the
other as neighbour. The diagram is $A_2$ with both
nodes marked, the adjoint representation.

\lead{One mark.}
There is just one component. The following standard
modules cannot occur on a connected subdiagram
containing the mark.
\begin{itemize}
\item For $B_s$, $s\ge2$, and $D_s$, $s\ge4$, take
the orthogonal vector representation with highest
weight $\epsilon_1$. Include also $A_3$ marked in
the middle, where $\Lambda^2\C^4$ is the orthogonal
six-dimensional representation by the wedge pairing
and equality of Lie algebra dimensions. On a proper
face, deletion of any node loses at least two weights.
In the usual orthonormal coordinates for $B,D$,
the losses $2\epsilon_1$ and
$\epsilon_1+\epsilon_2$ both contain every simple
root. For $A_3$ one can use the loss $(1,2,1)$
and the other full loss $(1,1,1)$. The lowest
weight loss $2\epsilon_1$, respectively $(1,2,1)$,
is not a root, contradicting \eqref{short:full}.
For the whole representation the exterior square
is the simple adjoint module, so its simple-loss
bracket already forces zero second layer.
\item In the standard symplectic representation
of $C_s$, $s\ge2$, the exterior square consists
of a scalar line and the irreducible kernel of
symplectic contraction. One sees the latter from
the highest vector of weight $\epsilon_1+\epsilon_2$
and the dimension $\binom{2s}{2}-1$ by the Weyl
formula. Thus a proper face is impossible by the
irreducibility above. In the whole space at most
the scalar symplectic bracket can survive. Then
each vector commutes with the second layer by
Jacobi, using a symplectic pair in its perpendicular.
\end{itemize}

If the mark has two or more neighbours and two
incident edges are simple, stop at these two
neighbours to obtain the excluded $A_3$. An incident
double edge gives $B_2=C_2$, with one of the two
standard modules just excluded. A triple edge
already exhausts its diagram. Otherwise start
at the marked endpoint and follow the path of
simple edges. At the first branch include the
first node in each forward direction, obtaining
the excluded $D_s$ vector module, allowing the
diagram symmetries of $D_4$. At a double edge
stop just beyond it, obtaining the excluded
$B_s$ or $C_s$ module. If the path ends without
any of these events the full module is standard
$A_s$ or its dual, whose exterior square is
irreducible. This too gives zero bracket.
The only remaining single-mark diagram is $G_2$
with either fundamental weight.

\subsection{Three non-nilpotent images}

For the adjoint representations of $A_2$ and $G_2$
take the simple Lie algebra itself. The simple-loss
brackets of the highest root vector are zero there,
since $2\mu-\alpha_i$ is not a root for each mark.
The target has no invariant vector, so
\S\ref{short:loss} gives the contradiction.

For the other $G_2$ representation let $U$ be the
seven-dimensional orthogonal module of the compact
form, subsequently complexified. Recall that its
non-zero weights are the six short roots with
multiplicity one, with a one-dimensional zero space.
The dimension is seven by the Weyl formula, and
the highest short root orbit gives the six weights.
Self-duality follows by reflection to the bottom
and the invariant bilinear form is symmetric by odd
dimension. Thus one may take the real orthogonal
compact model. In general an invariant symmetric
form on a complex irreducible compact module gives
a real form. Indeed, relative to an invariant Hermitian metric
it defines an antilinear operator whose square is
a positive scalar by symmetry and Schur's lemma.
Rescale and take the fixed space.

The inclusion $\mathfrak g_2\subset\mathfrak{so}(U)$
has a seven-dimensional invariant orthogonal complement.
It is another copy of $U$, since there are no invariant
skew operators and the least non-trivial complex
dimension is seven, attained only by this module.
This last assertion follows from monotonicity of
the Weyl formula and the two fundamental dimensions
$7,14$. Write this complement as $L_u$ for $u\in U$,
linearly and equivariantly. Then $L_uv$ is alternating
in $u,v$. Indeed $U\otimes U$ contains the standard
module just once, since $\operatorname{Sym}^2 U$ has
only a scalar and the highest weight $2\omega_1$
of dimension 27. The invariant trilinear form is
therefore alternating by uniqueness and skewness
in the last two places.

In $\mathfrak{so}(\R\oplus U)$ let
$J_u(t,w)=(-\ang{u,w},tu)$. Extend $L_u$ by zero
on the extra line. We have
\[
           [J_u,J_v]=u\wedge v,\qquad
           [L_u,J_v]=J_{L_uv},
\]
using $(u\wedge v)w=\ang{u,w}v-\ang{v,w}u$.
The adjoint component of $[L_u,L_v]$ is a non-zero
scalar $a$ times that of $u\wedge v$, by multiplicity
one. Nonvanishing follows by pairing with an adjoint
element $T$ in the invariant trace form, since
$[T,L_v]=L_{Tv}$ and the metric on this copy is
definite.

Complexify and choose $s^2=-1/a$. Then the bracket
of $W=\{J_u+sL_u\}$ with itself lands in the sum of
the two standard modules and its $J$ component
is $2sJ_{L_uv}$, non-zero. Thus the simple loss is
killed, since $2\omega_1-\alpha_1=\omega_2$ is the
highest adjoint weight. If $[W,W]=W$, the generated
algebra is already non-nilpotent. Otherwise $W$ and
$[W,W]$ span both standard copies, so the resulting
algebra contains all $J_u$ and their brackets and
is again non-nilpotent. There is no invariant vector.
This contradicts \S\ref{short:loss} and excludes
all higher ranks.
\section{Restricted rank one}\label{short:rankone}

In rank one a positive weight in an even layer can already obstruct the
existence of the minimal example. We prove this uniformly for both root
systems. The small strings and the higher orthogonal powers then dispose
of the reduced case.

Write $\alpha$ for the simple restricted root, $H$ for
its coroot, $Hx=qx$ on the highest unit vector and
$X_u$ for the lowerings parametrised as in
Lemma~\ref{mult:root} by a Euclidean space $U$ of
dimension $p$. We have $q\ge1$ by generation. Use
$\mathfrak u_-$ for the sum of the negative restricted
spaces, allowing a space at $-2\alpha$. Write $C$ for
the compact subgroup of $M_*$ fixing $x$. Every
element of $M_*$ acts on $x$ by a sign, removable
by a scalar horizontal sign. Thus on even Carnot
degrees fixing a vector under $C$ suffices for
invariance under $M_*$. The neutral skew algebra
$\mathfrak m$ kills the highest line.

\subsection{An exterior calculation for both root systems}

\begin{lem}\label{short:euler}
\index{Euler test}\index{homology!negative root spaces}
If any even Lie layer has a non-zero $C$-fixed
eigenvector of positive $H$-value, affinity follows.
\end{lem}
\begin{proof}
Use a Frobenius orthonormal basis $F_i$ of negative
root vectors of roots $-\alpha_i$ and put
$E_i=F_i^{\mathsf T}$,
$[F_i,F_j]=\sum_k c_{ij}^k F_k$. Here the indices
$\alpha_i$ can repeat and include $2\alpha$.
On a homogeneous homology representation $P$
of $\n$ with its transpose-compatible metric
consider the Lie homology of $\mathfrak u_-$ with
coefficients in $P$. Write $\varepsilon_i,\iota_i$
for exterior multiplication by $F_i$ and its adjoint.
The boundary is $A+B$ with
\[
  A=\sum_i F_i\iota_i,\qquad
  B=-\tfrac12\sum_{ijk}c_{ij}^k\varepsilon_k\iota_i\iota_j .
\]
Operators on the coefficient module and on the exterior
factor commute. Using braces for anticommutators gives
\begin{align*}
 \{A,A^*\}&=\sum_i F_i E_i+
                  \sum_{ij}[E_j,F_i]\varepsilon_j\iota_i,\\
 \{A^*,B\}&=-\sum_{ijk}c_{ij}^k E_j\varepsilon_k\iota_i .
\end{align*}
Since $\operatorname{tr}([E_k,F_i] F_j)=c_{ij}^k$,
the latter and its adjoint cancel the nonneutral part
of the bracket term in the first line.

In the neutral part the torus contributes
$\sum_i\alpha_i^\sharp\varepsilon_i\iota_i$.
The skew part contributes
$\sum_M \rho_P(M)\otimes\rho_\Lambda(M)$ for
an orthonormal basis of $\mathfrak m$, using the
infinitesimal representations. Indeed the coefficient
at $[E_j,F_i]$ is
\[
       -\operatorname{tr}([E_j,F_i]M)
                                      =\ang{[M,F_i],F_j}_{\rm Frob}.
\]
On $C$-invariants this part is non-negative, being
minus the sum of squares of the exterior actions.
At total restricted weight $\lambda$ positive on
$H$, an exterior monomial of weight $-\sigma$ has
torus contribution $(\lambda+\sigma,\sigma)>0$
in positive exterior degree. The other terms
$\sum F_i E_i$ and $\{B,B^*\}$ are non-negative.
All the operators defining the complex and Laplacian
respect the $C$-action and total restricted weight.
Thus in this range only exterior degree zero contributes
to homology on the invariants. Its harmonic space
consists exactly of the $C$-fixed vectors in $P$
killed by all raisings.

For the Euler sum take the exterior algebras of
$\n$ and of $\mathfrak u_-$, tensor them, and take
$C$-invariants. Grade by Carnot degree, giving the
second factor degree zero, and by total $H$-value.
Use signs $(-1)$ to the total exterior degree.
Restrict to even Carnot degrees. A fixed line as
in the lemma splits off a factor $1-a^n b^l$ of
this Laurent polynomial, with $a$ recording degree,
$b$ recording $H$-value and $l>0$. The remaining
factor has constant coefficient one at degree and
value zero, since every non-empty wedge in
$\mathfrak u_-$ has negative value. Thus terms of
largest value yield a non-zero coefficient at strictly
positive value in the product.

Taking homology first with respect to $\n$ and then to
$\mathfrak u_-$ on each coefficient module preserves
this Euler sum, by compact averaging and additivity.
The calculation above therefore gives a real
homology vector of $\n$ of positive $H$-value in
even degree, fixed by $M_*$ and killed by the
raisings. Apply Lemma~\ref{red:ray} and
Proposition~\ref{red:test}.
\end{proof}

If $q>2$, this lemma gives
\begin{equation}\label{short:quadratic}
                       [x,X_u x]=0\qquad(u\in U).
\end{equation}
Indeed consider $w=[x,\sum_i X_{u_i}^2 x]$ for an
orthonormal basis of $U$. It is $C$-fixed of
$H$-value $2q-4>0$, hence zero. For unit $u$,
\[
      X_u^{\mathsf T}\sum_i X_{u_i}^2 x=X_{S_0 u}x
\]
with $S_0$ invertible. To check this take $u$ first
in the basis. Its own contribution to
$\ang{S_0u,u}$ is $2(q-1)$ by the string identity.
For an orthogonal basis vector $v$ the contribution
comes from $[[X_u^{\mathsf T},X_v],X_v]x$, since the
neutral skew bracket kills $x$. It is non-negative by
\[
  \ang{[[X_u^{\mathsf T},X_v],X_v],X_u}_{\rm Frob}
             =-\operatorname{tr}([X_u^{\mathsf T},X_v]^2)\ge0 .
\]
Thus $X_u^{\mathsf T}w=0$ gives \eqref{short:quadratic}.
This argument includes the possible double root.

Choose complex positive roots refining the restricted
positive direction. The highest restricted line is
also the highest complex line. Every simple complex
lowering acting non-trivially on $x$ belongs to the
complexified restricted simple lowering space.
Indeed the neutral operators kill $x$, and the
restricted double-root space is generated by brackets
of restricted simple lowerings by Lemma~\ref{mult:root}.
In those brackets every complex root is a sum of
two negative roots. Thus \eqref{short:quadratic}
kills every complex simple-loss quadratic. By
\S\ref{short:loss} all additional defining relations
can be taken invariant.

\subsection{The small reduced strings}

Suppose first the restricted root system is reduced.
The simple lowerings commute and the pure powers
$X_u^i x$ span each level by polarisation. For unit
$u$ the vector $X_u^q x/q!$ is on the bottom unit
line by reflection. When $p\ge2$ it is constant on
the unit sphere by connectedness, so $q$ is even.

We begin with the three-chain needed for $q=1,2$. Write
$y_k(u)=(\ad x)^k X_u x$ and let $m$ be the last
index with $y_m\ne0$. All non-zero maps through
index $m$ are injective, since the $K_{uv}$ of
\eqref{mult:reduced} generate rotations on $U$
and fix $x$, or simply because $p=1$.

Here loss in degree $n$ denotes $(nq-H\text{-value})/2$.
We use the three-chain of Lemma~\ref{split:chain}.
Its proof only requires the highest-ray test and an Euler
test for fixed vectors of positive value in even layers.
Here Lemma~\ref{short:euler} supplies the latter. In particular
this use of the chain is independent of the classification
of faces in the first proof.

Suppose $q$ is odd, so $p=1$. The horizontal representation
is one $\mathfrak{sl}_2$ string $L_q$. If $q=1$, put $y=Fx$ for
a unit lowering $F$. In degree
three $[x,[x,y]]$ and its lowering span by Jacobi. In degree
four the string beginning with $[x,[x,[x,y]]]$ likewise spans
since the two mixed brackets agree. Thus $m=2$ in step three
and $m\ge3$ in higher step. Apply Lemma~\ref{split:chain}.

For odd $q\ge3$ each non-trivial summand of $\Lambda^2 L_q$
has highest weight $2q-2k$ with $k$ odd and $k\le q-2$.
Indeed the multiplicity at loss $k\le q$ counts pairs
$i<j$ with $i+j=k$, and increases only at odd $k$.
Lower once in any such summand surviving in $V_2$. The new
weight is positive and the loss $k+1$ is even. This gives a
$C$-fixed vector, since $C$ acts on the lowering line by signs.
Lemma~\ref{short:euler} leaves only the invariant alternating
line. Its form is non-degenerate by irreducibility. Given
$v\ne0$, its symplectic orthogonal contains a pair with non-zero
pairing since $q+1\ge4$. Hence $[v,V_2]=0$ by Jacobi, impossible.

\subsection{Orthogonal representations}

For $q=2d$ the complexified derived algebra is
$\mathfrak{so}_{p+2}(\C)$ and the horizontal module is
$U_d=L_{d\omega}$, where $\omega$ is the highest weight of
the standard module. To verify the identification use the
model $\R a\oplus U\oplus\R b$ with $H$ acting by $2,0,-2$,
\[
 X_u a=\sqrt2\,u,\quad X_u w=\sqrt2\ang{u,w} b,\quad X_u b=0 .
\]
Use ordinary transposes for the raisings. These matrices preserve
infinitesimally the form pairing $a,b$ by $-1$ with both null,
orthogonal to $U$ with its original metric. They have exactly
the brackets of Lemma~\ref{mult:root}. Indeed the neutral skew
algebra acts faithfully on the lowerings since it kills $x$
and their words span $V$. Its image is all of $\mathfrak{so}(U)$
by \eqref{mult:reduced}. The displayed operators, their transposes,
$H$ and these rotations have the full orthogonal dimension.
For a Cartan extending the split line by a compact Cartan,
the highest line has zero compact weight in both modules, and
its split value is $q$ on $V$ and two on the standard module.
This also covers $p=1,2$.

For $d=1$ the second layer is the full exterior square.
Indeed a bracket killing $a\wedge U$ would kill the entire
square by lowering, since lowering gives separately
$\Lambda^2 U$ and $a\wedge b$, then $U\wedge b$.
Otherwise it is injective on $a\wedge U$ by real rotations.
For any non-zero kernel, its decomposition by $H$ and reflection
would leave only weight zero. Such a kernel would be killed by
all raisings and lowerings, impossible as the exterior square
is the adjoint of a semisimple algebra. Lemma~\ref{split:chain}
now forces $m=1$. All simple losses first give relations in
degree three, as their lowerings are among the $X_u$ after
complexification. Every longer simple-loss word is an iterated bracket
with one of these cubics, hence zero modulo the brackets
of the free algebra with the defining ideal. By
Theorem~\ref{short:relation} a non-trivial generating module
of nonsimple loss would have to occur below degree three,
contrary to injectivity in degree two.
Embed the standard module off the diagonal in
$\mathfrak{so}(\C\oplus U_1)$. The maximal $H$-value is two,
below the cubic simple-loss value four. There are no invariant
vectors and the off-diagonal matrices together with their
brackets span the whole algebra. This contradicts
\S\ref{short:loss}.

\subsection{A common construction for higher powers}\label{short:powers}
\index{orthogonal representation}

Suppose the highest weight is $d\omega$ with $d\ge2$,
where $\omega(H)=h$ is two here and four in the next section.
The modules $U_j=L_{j\omega}$ admit real orthogonal compact
forms. Here this follows from the highest summand of the
symmetric power of the real standard compact module, which
is self-dual and occurs once, hence is preserved by conjugation.
The table gives the complex targets and the indicated submodules.
\[
\begin{array}{c|c|c}
 d&\text{target}&\text{location of }U_d\\ \hline
 2a &\mathfrak{sl}(U_a)&\sym^2 U_a\\
 2a+1 &\mathfrak{so}(U_a\oplus U_{a+1})& U_a\otimes U_{a+1}
\end{array}
\]
Take the highest summand in each case, using the invariant
forms to identify duals. It is traceless in the first case
and off-diagonal in the second. There are no invariant vectors
in the targets by Schur's lemma and inequivalence of the two
summands in the second case. Their maximal $H$-values are at
most $dh$ and $(d+1)h$ respectively, strictly below $2dh-2$
in the indicated parities. Thus all simple-loss quadratics
are killed. These are the only required non-trivial relations
by \eqref{short:quadratic} and \S\ref{short:loss}.

The generated algebra cannot be nilpotent. Indeed take the
real compact version of the submodule, multiplying its symmetric
matrices by $i$ in the first case. These skew-Hermitian matrices
would generate a compact nilpotent algebra, necessarily abelian
since its adjoints are skew and nilpotent. The connected compact
group normalising this commuting family would then act trivially
on it. Simultaneous diagonalisation gives a finite set of joint
weights separating its elements and the group fixes each weight
by connectedness. This contradicts the non-trivial module action
and finishes the reduced case.
\section{The non-reduced rank-one case}\label{short:double}
\index{root!non-reduced}\index{Casimir operator}

We finish by comparing the two reflections attached to proportional roots.
The remaining exceptional highest weight admits a compact Lie algebra
construction. Its Jacobi identity reduces to an equality of three traces.

Suppose the restricted positive roots are $\alpha,2\alpha$.
Extend $\alpha$ by zero on the compact part of a Cartan as
above, with the positive definite root metric. The involution
$A\mapsto-A^{\mathsf T}$ induces $\theta$ on complex roots,
negating the split coordinate and fixing the compact part.

\subsection{The highest weight}

We claim that $\nu=2\alpha$ is a complex root. Choose complex
roots $\gamma,\beta$ projecting to $2\alpha,\alpha$ in one
simple component. This is possible since the double space
is generated by brackets of simple restricted root vectors.
If $\nu$ were absent, then
\[
           |\gamma|^2>4|\alpha|^2,\qquad
           |\beta|^2\le2|\alpha|^2 .
\]
Indeed $\beta-\theta\beta=\nu$ is absent, so the root strings
give $(\beta,\theta\beta)\le0$. The squared length ratio
therefore exceeds two and must be three. The integer
$2(\beta,\theta\beta)/|\beta|^2=2-4|\alpha|^2/|\beta|^2$
lies in $(-1,0]$, so $|\beta|^2=2|\alpha|^2$. But then
$2(\gamma,\theta\gamma)/|\gamma|^2=2-16|\alpha|^2/|\gamma|^2
=-2/3$, impossible.

The horizontal highest weight equals $(q/4)\nu$ since the
neutral rotations kill the highest line. Only the simple
component containing $\nu$ can act, so by effectiveness the
algebra is simple. The representation is self-dual since
restricted reflection sends the highest line to the bottom
line, with opposite weight and again zero compact weight.
Its invariant bilinear form pairs the two lines non-trivially.
For either restricted Weyl operator $w$ the symmetry sign
of the form equals the scalar of $w^2$ on the top line, by
invariance applied to $x,wx$. The long string makes $q/2$
integral, so the short operator has square $(-1)^q=1$
there. The long operator must likewise have square
$(-1)^{q/2}=1$. Thus $q=4d$ with $d\ge1$.

The root $\nu$ is dominant. For every $j\ge1$ the module
$L_{j\nu}$ likewise has a unique top split line, since the
neutral simple roots have zero marking. The same reflection
and short string argument gives a symmetric invariant form,
hence a real orthogonal compact form as in \S\ref{short:split}.
For $d\ge2$ apply \S\ref{short:powers} with $\omega=\nu$.
It remains to consider $d=1$. The required simple-loss
brackets have $H$-value six by \eqref{short:quadratic}.
If $\nu$ is long the adjoint representation itself is a
contradictory target by \S\ref{short:loss}, since its maximal
value is four. If $\nu$ is short the root system is double-laced.
Indeed in a triple-laced system some long root pairs
non-trivially with $\nu$ by irreducibility. Its absolute pairing
with $\nu^\vee$ would be at least three, impossible since the
absolute split projection is at most $\nu$.

\subsection{A Lie algebra for the highest short root}

Write $\mathfrak k$ for the compact simple algebra and $U$
here for its real orthogonal module of highest weight $\nu$.
For an orthonormal basis acting as skew operators $A_i$ put
\[
    -\sum_i A_i^2=c_U I,\qquad
    -\operatorname{tr}(A_i A_j)=I_U\delta_{ij}.
\]
Denote the adjoint Casimir by $c_{\rm ad}$. Give
$\mathfrak k\oplus U$ the prescribed cross action and put
\[
             [u,v]=\sum_i\ang{A_i u,v} A_i .
\]
Equivariance leaves only Jacobi on triples from $U$.
For $T_{ab,cd}=\sum_i(A_i)_{ab}(A_i)_{cd}$ the squared
norm of its cyclic sum over $a,b,c$ is
\[
          3 I_U\dim\mathfrak k\,(I_U+c_{\rm ad}-2c_U).
\]
Indeed each square gives $I_U^2\dim\mathfrak k$ and each
cross product gives $-\sum_{ij}\operatorname{tr}(A_i A_j A_i A_j)$.
Expand the adjoint double commutator to obtain
$\sum_i A_i A_j A_i=(c_{\rm ad}/2-c_U)A_j$.
Thus $2c_U=c_{\rm ad}+I_U$ suffices for Jacobi.

Normalise long and short squared lengths to two and one.
The non-zero weights of $U_\C$ are the short roots, each once.
They belong to the root lattice and have length at most one
by the highest-weight bound. Write such a non-zero vector as
a sum of the least possible number of roots. Any two with
negative pairing could be combined or cancelled by root strings,
so two or more summands would give squared length at least two.
The Weyl orbit of $\nu$ now gives the assertion with multiplicities.

\Needspace{19\baselineskip}
Let $a$ count positive long roots pairing positively with
$\nu$ and $b$ positive short roots other than $\nu$ doing so.
Their pairings are respectively $1,1/2$ by integrality and
lengths. Taking traces on the Cartan unit vector dual to
$\nu$ and using the highest-weight Casimir formula gives
\[
 I_U=2+b/2,\qquad c_{\rm ad}=2+2a+b/2,\qquad
 c_U=(\nu,\nu+2\rho)=2+a+b/2 ,
\]
where $\rho$ is half the sum of positive roots. This proves
the required equality. The complexified Lie algebra just
constructed has no invariant vectors and maximal $H$-value
four. By faithfulness $[U,U]$ spans $\mathfrak k$, so the
horizontal copy generates a non-nilpotent algebra. This is
the last contradiction to \S\ref{short:loss}.

\begin{proof}[Conclusion of the second proof of Theorem~\ref{aff:main}]
In a minimal counterexample the restricted rank is positive by
Proposition~\ref{red:compact}, and Theorem~\ref{short:line} gives
an absolutely irreducible action with a highest line. In rank at
least two, Proposition~\ref{short:splitform} reduces us to the
split case excluded in \S\ref{short:split}. In rank one the only
possible positive roots are $\alpha$ and possibly $2\alpha$.
Section~\ref{short:rankone} excludes the reduced case and the
argument just completed excludes the other. Thus no such
counterexample exists for any step bound.
\end{proof}

  \par\Needspace{.56\textheight}
% \bib, bibdiv, biblist are defined by the amsrefs package.
%
  \par\smallskip
  {\footnotesize\noindent
   Theorem numbers refer to the linked editions.
   Bibliographic data adapted from
   \href{https://zbmath.org/}{zbMATH Open} (FIZ Karlsruhe)
   under \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.\par}%
  
\clearpage
\makeatletter
\@nameuse{imki@set@\jobname}
\def\imki@maybeaddtotoc{}
\makeatother
\renewcommand{\indexname}{Subject index}
\begin{theindex}

  \item adapted metric, \hyperpage{27}
  \item admissible set, \hyperpage{32}, \hyperpage{59}
  \item affine map, \hyperpage{2}

  \indexspace

  \item bracket string, \hyperpage{51}

  \indexspace

  \item Caccioppoli inequality, \hyperpage{14}
  \item Carnot group, \hyperpage{2}
  \item Casimir operator, \hyperpage{74}
  \item centre of mass, \hyperpage{12}
  \item character equations, \hyperpage{7}, \hyperpage{66}
  \item Chevalley--Eilenberg complex, \hyperpage{12}
  \item Clifford relations, \hyperpage{45}
  \item cofactor
    \subitem divergence, \hyperpage{36}
    \subitem signed, \hyperpage{13}
  \item cohomology
    \subitem loss, \hyperpage{66}
    \subitem restriction test, \hyperpage{66}
    \subitem second, \hyperpage{68}
  \item commuting plane, \hyperpage{25}, \hyperpage{37}, \hyperpage{60}
  \item commuting subspace, \hyperpage{52}
  \item compact subgroup, \hyperpage{16}, \hyperpage{23}
  \item contact rigidity, \hyperpage{3}
  \item cycle
    \subitem homogeneous, \hyperpage{12}
    \subitem three-chain, \hyperpage{51}

  \indexspace

  \item degree
    \subitem signed, \hyperpage{59}
  \item divergence
    \subitem in the source, \hyperpage{13}
    \subitem in the target, \hyperpage{12}

  \indexspace

  \item energy criterion, \hyperpage{13}
  \item Engel algebra, \hyperpage{2}
  \item Euler test, \hyperpage{20}, \hyperpage{50}, \hyperpage{71}

  \indexspace

  \item face
    \subitem exposed, \hyperpage{20}, \hyperpage{29}
    \subitem proper, \hyperpage{63}
    \subitem transverse chart, \hyperpage{29}
  \item finite differences, \hyperpage{61}
  \item finite type, \hyperpage{7}, \hyperpage{9}
  \item free nilpotent Lie algebra, \hyperpage{2}

  \indexspace

  \item Gauss map, \hyperpage{4}, \hyperpage{31}
    \subitem constant, \hyperpage{32}
  \item graded retraction, \hyperpage{21}
  \item gradient estimate, \hyperpage{8}

  \indexspace

  \item highest ray, \hyperpage{18}
  \item highest space, \hyperpage{4}, \hyperpage{17}, \hyperpage{26}, 
		\hyperpage{40}, \hyperpage{60}
  \item highest vector test, \hyperpage{20}
  \item homology
    \subitem detected factor, \hyperpage{18}
    \subitem matrix coefficients, \hyperpage{12}
    \subitem negative root spaces, \hyperpage{71}
    \subitem neutral part, \hyperpage{46}
    \subitem volume class, \hyperpage{57}
  \item horizontal derivative, \hyperpage{7}

  \indexspace

  \item interpolation, \hyperpage{5}, \hyperpage{61}
  \item invariant cosets, \hyperpage{9}
  \item irreducibility, \hyperpage{11}, \hyperpage{26}
    \subitem identity component, \hyperpage{35}

  \indexspace

  \item kernel
    \subitem common, \hyperpage{2}
    \subitem first slot, \hyperpage{2}

  \indexspace

  \item Liouville principle, \hyperpage{9}
  \item loss
    \subitem defining relation, \hyperpage{5}, \hyperpage{68}

  \indexspace

  \item marked diagram, \hyperpage{55}, \hyperpage{69}
  \item matrix model, \hyperpage{48}, \hyperpage{69}
  \item minimal counterexample, \hyperpage{3}, \hyperpage{11}
  \item moment
    \subitem holomorphic, \hyperpage{37}
    \subitem signed, \hyperpage{5}, \hyperpage{32}, \hyperpage{61}

  \indexspace

  \item normal closure, \hyperpage{9}
  \item null Lagrangian, \hyperpage{4}

  \indexspace

  \item orbit
    \subitem highest space, \hyperpage{17}
  \item orientation, \hyperpage{13}, \hyperpage{39}
  \item orthogonal representation, \hyperpage{73}

  \indexspace

  \item Pansu differential, \hyperpage{7}
  \item parallel leaves, \hyperpage{31}
  \item parity, \hyperpage{22}
  \item permuted summands, \hyperpage{21}
  \item polynomial branch, \hyperpage{32}
    \subitem extension, \hyperpage{33}
    \subitem separation, \hyperpage{33}
  \item projection
    \subitem commuting face, \hyperpage{41}
    \subitem generic, \hyperpage{34}
    \subitem rank loss, \hyperpage{59}
  \item pullback, \hyperpage{12, 13}

  \indexspace

  \item quartic string, \hyperpage{52}

  \indexspace

  \item rank-one matrix, \hyperpage{8, 9}, \hyperpage{13}
  \item root
    \subitem active, \hyperpage{29}
    \subitem multiplicity, \hyperpage{30}, \hyperpage{44}, 
		\hyperpage{65}
    \subitem non-reduced, \hyperpage{45}, \hyperpage{74}
    \subitem restricted, \hyperpage{28}
  \item Rumin complex, \hyperpage{66}

  \indexspace

  \item Serre relations, \hyperpage{48}
  \item signed count, \hyperpage{36}, \hyperpage{59}
  \item smoothing, \hyperpage{12}

  \indexspace

  \item translation
    \subitem conjugate, \hyperpage{58}
  \item translation comparison, \hyperpage{10}
  \item transpose stability, \hyperpage{16}, \hyperpage{27}
  \item triple bracket, \hyperpage{2}

  \indexspace

  \item universal enveloping algebra, \hyperpage{7}

\end{theindex}

\clearpage
\makeatletter
\@nameuse{imki@set@\jobname-symbols}
\def\imki@maybeaddtotoc{}
\makeatother
\renewcommand{\indexname}{Index of notation}
\begin{theindex}

  \item \ensuremath  {\mathcal  A}\enspace  horizontal automorphisms, 
		\hyperpage{3}
  \item \ensuremath  {\mathfrak  {a}}\enspace  infinitesimal action, 
		\hyperpage{16}
  \item \ensuremath  {\widehat {A}}\enspace  graded extension, 
		\hyperpage{7}
  \item \ensuremath  {\alpha }\enspace  highest covector, 
		\hyperpage{66}

  \indexspace

  \item \ensuremath  {B}\enspace  projected horizontal block, 
		\hyperpage{13}

  \indexspace

  \item \ensuremath  {C}\enspace  common kernel, \hyperpage{2}

  \indexspace

  \item \ensuremath  {D_E}\enspace  first kernel in E, \hyperpage{10}
  \item \ensuremath  {\Delta }\enspace  simple restricted roots, 
		\hyperpage{29}
  \item \ensuremath  {D_H}\enspace  horizontal derivative, 
		\hyperpage{7}

  \indexspace

  \item \ensuremath  {E}\enspace  highest horizontal space, 
		\hyperpage{4}

  \indexspace

  \item \ensuremath  {H}\enspace  coroot, \hyperpage{28}
  \item \ensuremath  {H_E}\enspace  subgroup generated by E, 
		\hyperpage{9}
  \item \ensuremath  {H^p_q}\enspace  cohomology in weight q, 
		\hyperpage{66}

  \indexspace

  \item \ensuremath  {I_E}\enspace  normal closure, \hyperpage{9}

  \indexspace

  \item \ensuremath  {J}\enspace  signed Jacobian, \hyperpage{13}

  \indexspace

  \item \ensuremath  {K}\enspace  compact subgroup, \hyperpage{16}
  \item \ensuremath  {K(E)}\enspace  comparison kernel, \hyperpage{10}

  \indexspace

  \item \ensuremath  {\mathfrak  {l}}\enspace  derived algebra, 
		\hyperpage{16}

  \indexspace

  \item \ensuremath  {m_{b,d}}\enspace  signed moment, \hyperpage{61}
  \item \ensuremath  {\mu }\enspace  highest weight, \hyperpage{66}

  \indexspace

  \item \ensuremath  {p}\enspace  first projection, \hyperpage{2}

  \indexspace

  \item \ensuremath  {Q}\enspace  homogeneous dimension, \hyperpage{12}

  \indexspace

  \item \ensuremath  {R_J}\enspace  face space, \hyperpage{29}

  \indexspace

  \item \ensuremath  {S}\enspace  first kernel, \hyperpage{2}

  \indexspace

  \item \ensuremath  {T}\enspace  triple bracket, \hyperpage{2}

  \indexspace

  \item \ensuremath  {V=V_1}\enspace  horizontal layer, \hyperpage{2}
  \item \ensuremath  {V_Y}\enspace  cofactor field, \hyperpage{13}

  \indexspace

  \item \ensuremath  {W=V_2}\enspace  second layer, \hyperpage{7}
  \item \ensuremath  {W_c}\enspace  central part of W, \hyperpage{7}

  \indexspace

  \item \ensuremath  {X_u}\enspace  lowering operator, \hyperpage{28}

\end{theindex}

\end{document}